%% file: P2 copy/main.tex
\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype,booktabs,array}
\usepackage[margin=1.02in]{geometry}
\usepackage[svgnames]{xcolor}
\input{preamble}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/construction/begin}{\crefalias{theorem}{construction}}
\AddToHook{env/convention/begin}{\crefalias{theorem}{convention}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/warning/begin}{\crefalias{theorem}{warning}}

\hypersetup{
  pdftitle={Marked Positive Handleslide Pentagons in Compression Bodies: Relative Coherence},
  pdfauthor={Hao-Yu Sun},
  pdfsubject={Relative coherence for marked positive handleslide pentagons in compression bodies}
}

\title[{\protect\parbox{0.9\textwidth}{\protect\centering Marked Positive Handleslide Pentagons in Compression Bodies:  Relative Coherence}}]{Marked Positive Handleslide Pentagons in Compression Bodies:\\
Relative Coherence}
\author{Hao-Yu Sun}
\address{Weinberg Institute, The University of Texas at Austin, 2515 Speedway, C1600, Austin, Texas 78712, USA}
\address{SpaceXAI, USA}
\email{hkdavidsun@utexas.edu}
\date{23 August 2026}

\input{ams-metadata}

\begin{document}
\begin{abstract}
Let \(W:X\to Y_{\mathrm{geom}}\) be a completed oriented compression body
with \(N\geq 3\) ordered product \(1\)-handles and a supplied protected
three-handle sector.  We realize one positive handleslide pentagon by five
diffeomorphisms with compatible complete endpoint markings.  An isotopy fixed
on the entire protected boundary collar identifies the two-edge and
three-edge route composites, so the comparison takes place at the level of
marked maps rather than homology matrices.

The construction fixes the marked disk systems at all five vertices before
choosing any edge map, so incident edges use the same endpoint data.  The
cut-ball maps intertwine all fifteen disk pairings on common full-normal
intervals and therefore descend smoothly through the paired faces.  Extending
these quotient maps by the identity gives global representatives.  The same
maps satisfy the finite compatibility conditions, including at \(N=3\), when
the unused-handle domains are empty but remain part of the typed construction.

The resulting boundary maps preserve the embedded meridian and
product-framed dual-longitude rows, so their homological actions have blocks
\(M_e\) and \(M_e^{-T}\) with no mixed shear.  They also preserve the same
rational disk-kernel Lagrangian.  Walker's forward multiplication law lifts
the relative isotopy to a literal weight-zero equality of mapping cylinders, including the seam and route weights.
\end{abstract}

\maketitle

\input{sections/01_introduction}
\input{sections/02_protected_sectors}
\input{sections/03_five_edge_pentagon}
\input{sections/04_main_theorem}
\input{sections/05_vertex_geometry}
\input{sections/06_endpoint_atlases}
\input{sections/07_naturalization}
\input{sections/08_relative_extensions}
\input{sections/09_edge_pairing_stabilization}
\input{sections/10_descent_global}
\input{sections/11_pc5}
\input{sections/12_homology}
\input{sections/13_rigidity_pentagon}
\input{sections/14_walker}
\input{sections/15_scope_boundary}

\section*{Acknowledgments}

The initial exploration, analytical derivations, and drafting of this manuscript were substantially assisted by OpenAI's GPT-5.6 Sol and GPT-6 Astra under the author' direction. The author have checked the arguments and take responsibility for the mathematical claims.

\appendix
\input{appendices/a_cut_schedules}
\input{appendices/b_collars_all_jets}
\setcounter{section}{5}
\input{appendices/f_local_positive_slide}

\bibliographystyle{alpha}
\bibliography{references}

\end{document}

%% file: P2 copy/preamble.tex
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,longtable,array,tabularx}
\usepackage{seqsplit}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\hypersetup{
  hidelinks,
  pdfdisplaydoctitle=true
}

\setlist{itemsep=0.35ex,topsep=0.6ex}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{warning}[theorem]{Remark}
\newtheorem{headlinetheorem}{Theorem}

\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cT}{\mathcal T}

\newcommand{\Fcut}[1]{\widetilde F_{#1}}
\newcommand{\Fquot}[1]{f_{#1,U}}
\newcommand{\Fglob}[1]{F_{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\starv}{\star}
\newcommand{\compose}{\mathbin{\circ}}

\crefname{construction}{construction}{constructions}
\Crefname{construction}{Construction}{Constructions}
\crefname{convention}{convention}{conventions}
\Crefname{convention}{Convention}{Conventions}
\crefname{headlinetheorem}{theorem}{theorems}
\Crefname{headlinetheorem}{Theorem}{Theorems}
\crefname{warning}{remark}{remarks}
\Crefname{warning}{Remark}{Remarks}

%% file: P2 copy/ams-metadata.tex
\subjclass[2020]{Primary 57K30; Secondary 57K20, 57N37}
\keywords{compression body, marked handleslide, relative isotopy, handleslide pentagon, full collar}
\hypersetup{pdfkeywords={compression body, marked handleslide, relative isotopy, handleslide pentagon, full collar}}

%% file: P2 copy/sections/01_introduction.tex
\section{Introduction}
\label{sec:introduction}

Consider a positive three-disk handleslide pentagon in a completed compression
body.  On homology, its two paths are represented by products of elementary
matrices, and the two products agree.  Does this agreement lift to equality of fully
marked relative mapping cylinders?  The arithmetic alone does not supply the
actual diffeomorphisms, compatible endpoint markings, or relative isotopy
needed to compare the composites.

For one positive pentagon in a supplied standard three-handle sector of a
completed compression body, we construct a two-edge route and a three-edge
route whose composites are isotopic relative to the entire protected marking.
The resulting marked mapping cylinders satisfy a literal weight-zero Walker
equality.  The construction retains signed cut faces with full normal
collars and embedded meridian and dual-longitude rows.  Their matrix identity
is an exact integral coordinate check for the geometric relation.

The handleslide pentagon itself is known: Hatcher--Thurston cut-system
relations contain pentagon cells \cite{HatcherThurston1980}, and the
Heegaard-diagram complex of Juh\'{a}sz--Thurston--Zemke contains the directly
relevant three-curve handleslide pentagon
\cite[arXiv~v4, Appendix~A, Definition~A.3\textup{(6)} and Figure~22]{JuhaszThurstonZemke2021}.
The priority-sensitive content here is only the printed refinement---one
supplied protected sector, coordinated selected representatives, complete
retained markings, an isotopy fixed on the full protected collar, and the
resulting literal Walker relation.  Without those qualifiers, the headline
reduces to known move-complex coherence.  In the sutured compression-body
setting, Qin proves simple connectivity after attaching six kinds of
triangle, square, and pentagon cells to a complex of isotopy classes of
cut-systems \cite[Theorem~1.1, Definitions~2.5 and~4.2, and the opening of \S4]{Qin2025}.
Those vertices are isotopy classes, whereas here the selected representatives
carry the prescribed full-collar data.  The full-collar
isotopy of the selected complete-marked routes is the narrower question
addressed here.

\subsection{Coordinating the geometric representatives}

The pentagon has five vertices and five directed edges: a two-edge route
and a three-edge route with common endpoints.  It is tempting to realize
each edge separately by a standard handleslide map and compare the route
matrices afterward.  That procedure leaves three gaps.

First, an endpoint shared by two edges can acquire two unrelated cut-ball
charts, collar depths, or boundary parameterizations.  Equality of endpoint
surfaces then does not mean equality of the complete endpoint germs needed
for composition.  Second, agreement of a boundary map with disk pairings at
normal coordinate zero is insufficient for smooth quotient descent: both
directed pairing identities must hold on one full-normal interval, with all
jets.  Third, the cut-ball map, its quotient descent, and its global
extension have different domains and roles.  In particular, the full two-sided
collar of the exterior attachment disk exists only after descent and global
extension; it cannot be assigned retroactively to a cut-level map.

The proof resolves all three gaps by reversing the order of construction.
All five vertices are built first, with one common positive collar depth and
one literal collection of endpoint data at every shared endpoint.  Only then are the ten
incidence-labelled endpoint markings and charts and the five edge representatives
selected.  This temporal order is part of the theorem, rather than an
organizational preference.

\subsection{From the supplied sector to the Walker relation}

Fix \(g\geq1\), \(N\geq3\), a completed oriented compression body
\(W:X\to Y_{\mathrm{geom}}\), three ordered distinguished handles, an
exterior completed row, and the fully protected standard sector specified
in \cref{def:supplied-protected-sector}.  The sector includes literal
product coordinates, positive carrier push-offs, three compatible
zero-framed band germs, simultaneous smoothing data, reserve regions, and
one common exterior parameterization.  Thus the theorem does not search an
arbitrary compression body for standard position.

The proof of \cref{thm:complete-marked-pentagon} begins with five
independently constructed vertex disk systems and their cut balls.  Ten
endpoint markings and charts are coordinated before the five cut maps
\(\widetilde F_e\) are chosen.  Each cut map carries the actual face,
ribbon, spoke, detector, meridian, and dual-longitude data and satisfies all
fifteen full-normal pairing identities.

These identities let every \(\widetilde F_e\) descend to a smooth map \(f_{e,U}\) of the
active quotient sector and then extend by the coordinate identity to a
global map \(F_e\) of \(W\).  The construction keeps these three stages
distinct, so a cut-level assertion is not confused with a global one.  The
same maps satisfy the finite compatibility conditions, including the five
unused-handle records whose domains are empty when \(N=3\).  Their geometric
proof is given in \cref{sec:pc5}.
% Reader-reference migration: \cref{app:pc5-census} remains an internal alias
% for the repository-retained finite table omitted from the public driver.

Because the maps transport embedded meridian and product-framed
dual-longitude rows before homology is read off, their active homology
blocks are \(M_e\) and \(M_e^{-T}\), with both mixed blocks zero.  Every
map and its inverse preserve the same rational disk-kernel Lagrangian.
A cut-level rigidity path is then kept fixed on a full protected collar,
descended through the pairings for every parameter value, and extended
globally.  It gives a relative isotopy between the two route composites.

The relative isotopy first yields equality of the marked mapping classes.
Walker's forward composition law is then applied in its Lagrangian-weighted
form \cite{GilmerMasbaum2013}.  Since the common Lagrangian is preserved in
both directions, each ordered seam Maslov index is zero, so the two products
of weight-zero mapping cylinders are literally equal.

The local analytic-topological ingredients are used with their relative
conditions exposed.  Relative smoothing of a doubled three-manifold
homeomorphism uses the classical relative homeomorphism-approximation theorem,
in the form stated by Pardon \cite[arXiv~v2, Theorem~4.6]{Pardon2020}; the rel-boundary ball rigidity step uses the
Smale-conjecture consequence proved by Hatcher
\cite{Hatcher1983}; and the passage from fixed boundary and normal-tube data
to a smooth fixed-germ isotopy uses Cerf's relative results
\cite{Cerf1961}.  These results enter at specifically marked steps.  They do
not replace the explicit endpoint, pairing, or collar constructions.

\subsection{Homology as an exact coordinate check}

Let \(S_v\) record the three meridian descendants at a vertex and put
\(M_e=S_wS_v^{-1}\) for an edge \(e:v\to w\).  Direct multiplication gives
the same matrix along the two-edge and three-edge routes, and the
inverse-transpose products agree as well.  We record this calculation early
because it is a useful typing check: for example, the two edges involving
the letter \(B\) have different source roles and different matrices.  We do
not use the common product to infer a mapping-class relation.  A homological
representation need not detect the geometry with complete marking, the required
full-collar behavior, or a relative isotopy.  In the proof, the direction
of implication is therefore
\[
\begin{gathered}
 \text{embedded marked geometry}
 \longrightarrow \text{relative isotopy}\\
 {}\longrightarrow \text{mapping-class equality}
 \longrightarrow \text{weight-zero Walker equality},
\end{gathered}
\]
while the matrix arithmetic remains an independent exact check.

\subsection{Exact scope}

For every supplied protected sector the theorem constructs one coordinated
system.  It asserts neither uniqueness nor relations among several
pentagons, and it does not by itself imply stabilization, global Heegaard
invariance, or an operator-level comparison.  The precise boundary is stated
in \cref{sec:scope-boundary}.

\subsection{Organization}

Sections~\ref{sec:protected-sectors}--\ref{sec:main-theorem} fix the input,
type the pentagon, and state the witness theorem.  The middle sections follow
the construction diagram: vertex data, endpoint charts, relative extensions,
cut maps, descent, compatibility, and homology.  Sections
\ref{sec:rigidity-pentagon} and~\ref{sec:walker} prove the relative isotopy and
weight-zero Walker equality.  The mathematical appendices retain the local
cut, collar, and positive-slide arguments needed by those proofs.

%% file: P2 copy/sections/02_protected_sectors.tex
\section{Compression bodies and supplied protected sectors}
\label{sec:protected-sectors}

Before a route can be compared, the local geometry on which it acts must be
part of the input.  This section identifies the completed compression body,
the protected three-handle sector, and the precise meaning of “supplied.”

The theorem is local in a precise sense.  Its input is not an arbitrary
completed compression body in which a suitable three-handle configuration
must somehow be found.  Rather, the configuration, all of its product
coordinates, and the room needed for the subsequent constructions are
supplied.  This distinction is the first scope boundary of the result.

\subsection{The completed compression body}

Fix integers \(g\geq 1\) and \(N\geq 3\).  We write
\begin{equation}
 W:X\longrightarrow Y_{\mathrm{geom}}
 \label{eq:completed-compression-body}
\end{equation}
for a compact oriented compression body obtained from
\(X\times[0,1]\), where \(X\) is a closed oriented surface of genus \(g\),
by attaching \(N\) ordered product \(1\)-handles to the top.  The arrow in
\eqref{eq:completed-compression-body} records the incoming and outgoing
boundaries; it is not a map of surfaces.  The outgoing boundary is denoted
\(\partial_+W=Y_{\mathrm{geom}}\).

A \emph{completed row} consists of an ordered complete co-core system
together with the data that will be held fixed under relative
diffeomorphisms: signed cut-face charts, meridian and product-framed
dual-longitude germs, ribbon and spoke germs, detector arcs, inward and
two-sided normal collars, and an outgoing parameterization.  Choose three
pairwise distinct indices
\[
 i,j,k\in\{1,\ldots,N\}.
\]
The \emph{exterior completed row} \(\mathfrak C_{\mathrm{ext}}\) contains
all old data and the co-cores \(D_t\), with all their marking data, for
\(t\notin\{i,j,k\}\).  It also includes a fixed identification of the old
homology summand and a rational disk-kernel Lagrangian
\begin{equation}
 \lambda_g\subset H_1(X;\Q).
 \label{eq:old-lagrangian}
\end{equation}
Every construction below is pointwise the identity on this exterior row.
When \(N=3\), the collection of unused co-cores is empty; all statements
involving it are then read as empty sums or vacuous families.

\subsection{The protected three-handle sector}

\begin{definition}[Supplied protected sector]
\label{def:supplied-protected-sector}
A fully protected standard sector
\(\cL_{ijk}\) consists of the following mutually compatible smooth,
oriented, product-parameterized data.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.7em]
\item A top product collar
\begin{equation}
 \chi:X\times[1-\tau,1]\hookrightarrow W
 \label{eq:top-product-collar}
\end{equation}
and a closed oriented disk \(Q\subset X\times\{1\}\), equipped with a
fixed disk chart and a common normal-height coordinate.

\item Six mutually disjoint attaching feet
\(q_r^\pm\Subset\Int Q\), \(r\in\{i,j,k\}\), and three oriented,
product-framed handle embeddings
\begin{equation}
 \iota_r:[-2,2]\times D^2\hookrightarrow W,\qquad
 D_r=\iota_r(\{0\}\times D^2).
 \label{eq:three-handle-charts}
\end{equation}
The positive normal to \(D_r\) is \(d\iota_r(\partial_x)\).  The input
contains full co-core collars and fixed meridian and dual-longitude
product germs.

\item Separated height slabs, a number \(\varepsilon>0\), and the mutually
disjoint product push-offs
\begin{equation}
 i_0;\qquad j_0,j_\varepsilon;\qquad
 k_0,k_\varepsilon,k_{2\varepsilon}.
 \label{eq:protected-push-offs}
\end{equation}
Every push-off carries its orientation, positive normal, parameterized
full collar, and product-zero framing.  A nonzero subscript records an
auxiliary parallel copy, not an additional disk in a completed row.

\item Three oriented product-zero-framed rectangular band germs, with
their full collars and smoothing boxes:
\begin{equation}
\begin{array}{c|c|c}
\text{band}&\text{moving attachment}&\text{positive carrier attachment}\\
\hline
\beta_0&j_0&k_\varepsilon\\
\alpha&i_0&j_\varepsilon\\
\beta_1&j_\varepsilon&k_{2\varepsilon}.
\end{array}
\label{tab:three-supplied-bands}
\end{equation}
Each band germ is supplied by a rectangular \(\bar\gamma\) in the high
boundary whose interior is pushed slightly inward through the frozen
high-boundary product collar, with its attaching short sides fixed.  Its
product-zero framing is the transported constant normal of that rectangle.
Thus these are boundary-parallel product bands in the specified charts, not
arbitrary embedded framed rectangles.
There is one product-normal translation \(\nu_\varepsilon\), defined on
the complete relevant band and smoothing germs, such that
\begin{equation}
 \nu_\varepsilon(j_0)=j_\varepsilon,\qquad
 \nu_\varepsilon(k_\varepsilon)=k_{2\varepsilon},\qquad
 \nu_\varepsilon(\beta_0)=\beta_1
 \label{eq:exact-band-translation}
\end{equation}
to every order in the product coordinates.  Thus \(\beta_1\) is the
literal normal translate of \(\beta_0\), not merely an independently
chosen parallel band.

\item One simultaneous oriented corner-rounding rule for the four
descendant disks
\begin{align}
 J&=j_0\#_{\beta_0}k_\varepsilon,\notag\\
 J^+&=j_\varepsilon\#_{\beta_1}k_{2\varepsilon},\notag\\
 I_A&=i_0\#_\alpha j_\varepsilon,\notag\\
 I_\star&=\operatorname{smooth}
   (i_0-\alpha-j_\varepsilon-\beta_1-k_{2\varepsilon})\notag\\
 &=i_0\#_\alpha J^+
  =(I_A)\#_{\beta_1}k_{2\varepsilon}.
 \label{eq:four-descendant-disks}
\end{align}
The two descriptions of \(I_\star\) specify the same embedded disk with
the same full product germ.  Moreover
\(J^+=\nu_\varepsilon(J)\) with its entire product germ.
Retain a closed subdisk
\(\Omega_j\Subset I_A\), with a full collar, in the realized
\(j_\varepsilon\)-lobe.  The fixed parameterizations of \(I_A\) and
\(I_\star\) agree on \(\Omega_j\); every face sector, ribbon attachment,
and spoke germ belonging to that lobe lies there away from the
\(\beta_1\)-attachment.  Thus the \(AAC\) moving-face map carries this
attached \(j\)-portion and its complete marking rather than treating it
as an omitted spectator.

\item The rounded active sector
\begin{equation}
 U_{ijk}=\operatorname{Round}\left(
  \chi(Q\times[1-\tau,1])\cup
  \bigcup_{r\in\{i,j,k\}}\iota_r([-2,2]\times D^2)
 \right),
 \label{eq:rounded-active-sector}
\end{equation}
its unique exterior interface disk \(E\), and a fixed bicollar
\(E\times[-\rho,\rho]\).  The symbol \(E\) will always denote this global
interface.  The edge-local interface disks introduced in
\cref{sec:endpoint-atlases} are denoted \(E_e\) and are different
objects.

\item The exterior attachment \((\mathfrak C_{\mathrm{ext}},\lambda_g)\)
and one common exterior parameterization to a fixed abstract outgoing
surface \(Y\).  It is literally product-coordinate identity on the old
region and all unused handles, and its support is disjoint from the
active data above.

\item Reserve neighborhoods and positive separation constants for the
seven cut-face sites, six branch corridors, one detector corridor, the
five possible internal-interface sites, and a complementary-disk
annulus with an inward collar.  These are capacity and clearance data.
They do not themselves constitute the faces, ribbons, pairings, atlases,
or amalgamations constructed later.
\end{enumerate}
\end{definition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  region/.style={draw,rounded corners=5pt,minimum height=3.0cm},
  handle/.style={draw,circle,minimum size=7mm,inner sep=0pt},
  label/.style={font=\small,align=center}
]
  \node[region,minimum width=9.6cm] (W) {};
  \node[anchor=north west] at ($(W.north west)+(.15,-.15)$)
    {\(W:X\to Y_{\mathrm{geom}}\)};
  \node[region,minimum width=4.8cm,minimum height=1.65cm] (U) at (1.45,0)
    {};
  \node[anchor=north west,font=\small] at ($(U.north west)+(.12,-.12)$)
    {\(U_{ijk}\)};
  \node[handle] (i) at (.25,-.15) {\(i\)};
  \node[handle] (j) at (1.45,-.15) {\(j\)};
  \node[handle] (k) at (2.65,-.15) {\(k\)};
  \draw[very thick] ($(U.west)+(0,-.55)$) -- ($(U.west)+(0,.55)$);
  \node[label,anchor=east] at ($(U.west)+(-.1,0)$)
    {exterior completed row\\\(\mathfrak C_{\mathrm{ext}}\)};
  \node[label,anchor=south] at ($(U.north)+(0,.13)$)
    {interface disk \(E\) with full bicollar};
  \node[label] at (1.45,-1.85)
    {three supplied handle charts, product collars, bands, and reserve regions};
\end{tikzpicture}
\caption{Schematic incidence data for the supplied protected sector.  The
diagram records the active three-handle region, the exterior row, and their
single collared interface.  It does not prescribe an embedding, page
orientation, band placement, framing arrow, or collar width beyond
\cref{def:supplied-protected-sector}.}
\label{fig:protected-sector-schematic}
\end{figure}

The disjointness in this definition includes the interiors, complete
collars, and smoothing neighborhoods of the three bands, except at their
displayed attachments on distinct parallel disk copies.  In particular,
\begin{equation}
 j_0\cap j_\varepsilon=\varnothing,\qquad
 k_0\cap k_\varepsilon
 =k_0\cap k_{2\varepsilon}
 =k_\varepsilon\cap k_{2\varepsilon}=\varnothing,
 \label{eq:height-separation}
\end{equation}
and
\begin{equation}
 \alpha\cap(\beta_0\cup\beta_1)=\varnothing,\qquad
 \beta_0\cap\beta_1=\varnothing
 \label{eq:band-separation}
\end{equation}
away from those prescribed attachments.  These geometric separations,
not identities in homology, are what make the five disk rows below
embedded.

\subsection{The local positive two-site theorem used as input}

The five-edge argument does not manufacture the elementary slide class
from a homology matrix.  It uses the following local theorem, stated here
in the exact form consumed below and proved in
\cref{app:local-positive-slide}.

\begin{theorem}[Positive two-site slide with complete markings]
\label{thm:positive-two-site-input}
Let \(D_1,D_2\) be disjoint oriented co-core disks in a frozen oriented
two-handle sector.  Write \(m_r=\partial D_r\), and equip this \emph{old}
ordered disk system with a complete local marking: signed disk-face charts
with full normal collars, actual embedded meridian and product-framed
dual-longitude rows, ribbon and detector germs, and one fixed exterior
interface disk \(E_\gamma\) with its product neighborhood.  The old dual
longitudes \(\ell_1,\ell_2\) meet the meridians geometrically by
\begin{equation}
 \begin{aligned}
 m_r\pitchfork\ell_r&=\{x_r\}\text{ with positive sign},\\
 m_1\cap m_2&=\ell_1\cap\ell_2=\varnothing,\qquad
 m_r\cap\ell_s=\varnothing\quad(r\ne s).
 \end{aligned}
 \label{eq:local-old-geometric-row}
\end{equation}
In particular, \(m_r\mathbin{\cdot}\ell_s=\delta_{rs}\).

Fix a constant-height positive product push-off in the supplied co-core
collar,
\(D_2^{\mathrm{po}}\) with
\[
 D_2^{\mathrm{po}}\cap(D_1\cup D_2)=\varnothing,
\]
a positive product-zero-framed band \(\gamma\)
from \(D_1\) to \(D_2^{\mathrm{po}}\), supplied as a high-boundary
rectangle \(\bar\gamma\) whose interior is pushed slightly inward through
the frozen product collar while its attaching short sides remain fixed,
and the
slid disk system
\[
 D_1^\gamma=D_1\natural_\gamma D_2^{\mathrm{po}},\qquad
 D_2^\gamma=D_2.
\]
The attaching rectangles miss \(x_1,x_2\).  The band interior and its
smoothing box are disjoint from the two
co-cores and every old protected marking except at the prescribed attaching
rectangles.  Fix the prescribed embedded product-zero-framed dual band
\(\gamma^\vee\): it is the narrow parallel rectangle routed on the
specified side of the boundary trace of \(\gamma\), from the
\(\ell_2\)-side to a positive push-off of the \(\ell_1\)-side, with its
second short side oriented oppositely to \(\ell_1\).  Its interior misses
the four old curves except at those prescribed ends.  Set geometrically
\begin{equation}
 m_1^\gamma=\partial D_1^\gamma,\qquad
 m_2^\gamma=m_2,\qquad
 \ell_1^\gamma=\ell_1,\qquad
 \ell_2^\gamma
 =\ell_2\natural_{\gamma^\vee}(-\ell_1)^+ .
 \label{eq:local-geometric-slide-rows}
\end{equation}
Assume that the fixed exterior interface \(E_\gamma\) cuts off a closed
product-ended two-handle subsector containing the two co-cores, this
push-off, both prescribed bands, their smoothing boxes, and all local
protected marking germs.  Its product neighborhood is disjoint from those
germs.  Thus \(E_\gamma\) is part of the supplied relative boundary, not a
support disk selected by the proof.
Then the slid ordered disk system admits a complete local marking whose
actual meridian and product-framed dual-longitude rows are precisely those
in \eqref{eq:local-geometric-slide-rows}, while retaining the fixed
exterior-interface germ.  The slid disk system is complete in the
two-handle sector.  Cutting the two completely marked systems gives marked
balls
\[
 B_-^{\mathrm{LS}},\qquad B_+^{\mathrm{LS}}.
\]
Moreover, there is an orientation-preserving diffeomorphism
\[
 \phi_\gamma^{\mathrm{cut}}:
 B_-^{\mathrm{LS}}\longrightarrow B_+^{\mathrm{LS}}
\]
with the following properties.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.7em]
\item Its boundary map carries the complete old cut-cellulation to the
complete slid cut-cellulation.  It transports the actual embedded
meridian and dual-longitude rows, every marked ribbon and detector, and
is the coordinate identity on \(E_\gamma\) and its product germ.

\item For each of the two cut disks it intertwines the minus-to-plus
pairing and its inverse on a common full-normal collar.  In the paired
coordinates the normal variable is preserved, so the two descended
expressions agree with all jets after regluing.

\item On a full outer collar it has the prescribed product formula.  Its
relative class is fixed as follows.  The complete cellwise boundary
reference, denoted \(B0\), is first smoothed without changing any
protected germ.  A collar-product radial ball extension is then smoothed
relative to that full collar.  The resulting diffeomorphism lies in the
topological relative class \(B5\) of the radial extension: if \(p,q\) are
the two inner-ball maps with the same boundary trace, their quotient fixes
the inner sphere and the explicit Alexander family
\begin{equation}
 H_s(x)=
 \begin{cases}
  s\,q^{-1}p(x/s),&|x|\le s,\\
  x,&s\le |x|\le1,
 \end{cases}
 \qquad 0<s\le1,\qquad H_0=\id,
 \label{eq:local-b5-alexander-class}
\end{equation}
The path \(H_s\) runs from \(\id\) to \(q^{-1}p\); hence
\(q\circ H_s\), extended by the identity on the protected collar, is the
required relative topological comparison from \(q\) to \(p\).  No
uniqueness of a smooth representative in this class is asserted.

\item Regluing the two paired face systems and extending by the identity
outside the local sector gives a positive relative sector
diffeomorphism.  The four rows in
\eqref{eq:local-geometric-slide-rows} are embedded with their complete
product framings and satisfy
\[
 m_r^\gamma\mathbin{\cdot}\ell_s^\gamma=\delta_{rs},\qquad
 m_r^\gamma\mathbin{\cdot}m_s^\gamma=0,\qquad
 \ell_r^\gamma\mathbin{\cdot}\ell_s^\gamma=0.
\]
Setwise, the two distinct meridians and the two distinct longitudes are
disjoint, and
\[
 m_r^\gamma\cap\ell_s^\gamma=\varnothing
 \qquad (r\ne s).
\]
The diffeomorphism carries the actual embedded framed rows
\[
 m_1\longmapsto m_1^\gamma,\quad
 m_2\longmapsto m_2^\gamma,\quad
 \ell_1\longmapsto\ell_1^\gamma,\quad
 \ell_2\longmapsto\ell_2^\gamma,
 \]
where
\begin{equation}
 [m_1^\gamma]=[m_1]+[m_2],\qquad
 [m_2^\gamma]=[m_2],\qquad
 [\ell_1^\gamma]=[\ell_1],\qquad
 [\ell_2^\gamma]=[\ell_2]-[\ell_1].
 \label{eq:local-positive-slide-rows}
\end{equation}
These are consequences of the embedded marked rows, not definitions of
them.
\end{enumerate}
\end{theorem}

In the present paper, \cref{thm:positive-two-site-input} is used only for
the two endpoint balls, their complete boundary dictionaries and
pairings, the nonempty \(B0/B5\) relative class, and the embedded row
transport.  Its local sector is inserted into each of the five typed
roles in \cref{tab:five-source-edge-roles}; all old, unused-handle, and
spectator data are added independently and are fixed by the identity.
No local Walker conclusion is imported into the pentagon proof.

\begin{definition}[Protected input tuple]
\label{def:protected-input-tuple}
The universal datum of the main theorem is the nine-component tuple
\begin{equation}
 \cT=
 (g,N,W:X\to Y_{\mathrm{geom}},i,j,k,
  \mathfrak C_{\mathrm{ext}},\lambda_g,\cL_{ijk}),
 \label{eq:protected-input-tuple}
\end{equation}
where \(g,N,W,i,j,k,\mathfrak C_{\mathrm{ext}},\lambda_g\) are as above
and \(\cL_{ijk}\) is one supplied sector in the sense of
\cref{def:supplied-protected-sector}.
\end{definition}

\begin{remark}[Exact hypothesis boundary]
\label{rem:localization-boundary}
Existence of \(\cL_{ijk}\) is a hypothesis.  No argument in this paper
extracts such a disk \(Q\), the six feet, the three compatible bands, or
their reserve system from an arbitrary completed chart.  The theorem is
uniform in \(g\geq1\) and \(N\geq3\) only because everything outside this
one supplied sector is extended by the literal identity.  It does not
assert a simultaneous family of protected sectors or any uniqueness of
the supplied localization.
\end{remark}

For each vertex \(v\) we will construct a completed row
\(\mathfrak C_v\) by adjoining one ordered active triple to
\(\mathfrak C_{\mathrm{ext}}\) and constructing its marking independently.
The vertex rows, charts, collars, and outgoing parameterizations are fixed
before any edge map is chosen; none is defined by transport along an incoming
edge.  Thus incident edges will meet at the same already specified endpoint
data.

%% file: P2 copy/sections/03_five_edge_pentagon.tex
\section{The five-edge handleslide pentagon}
\label{sec:five-edge-pentagon}

The pentagon records two histories of the same three interacting slides.  Its
vertices carry different disk rows, so the first task is to specify which
disk, band, and direction belongs to each edge before any comparison of
routes is attempted.

We next fix the directed graph, the five disk rows, and the role of every
disk at every edge.  This typing is part of the geometry: the two edges
whose names contain \(B\) do not have the same moving disk or the same
homology matrix.

\subsection{Vertices, words, and route order}

For current descendants \(p\) and \(q\), write
\[
 p\leftarrow q
\]
for the supplied positive, product-zero-framed slide of \(p\) over the
specified positive push-off of \(q\).  Set
\begin{equation}
 A=(i\leftarrow j),\qquad
 B=(j\leftarrow k),\qquad
 C=(i\leftarrow k).
 \label{eq:three-slide-letters}
\end{equation}
Words are chronological from left to right.  Diffeomorphisms, as usual,
compose right factor first.

The vertex and directed edge sets are
\begin{equation}
 V=\{0,B,A,AC,\starv\},\qquad
 E_5=\{0B,B\starv,0A,AAC,AC\starv\}.
 \label{eq:five-edge-graph}
\end{equation}
The graph has a two-edge upper route and a three-edge lower route, as
shown in \cref{fig:five-edge-pentagon}.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  vertex/.style={circle,draw,minimum size=2.1em,inner sep=1pt},
  edge/.style={-{Latex[length=2mm]},thick}
]
 \node[vertex] (z) at (0,0) {\(0\)};
 \node[vertex] (b) at (2,1.05) {\(B\)};
 \node[vertex] (s) at (4,0) {\(\starv\)};
 \node[vertex] (a) at (1.35,-1.15) {\(A\)};
 \node[vertex] (ac) at (2.85,-1.15) {\(AC\)};
 \draw[edge] (z) -- node[above left] {\(0B\)} (b);
 \draw[edge] (b) -- node[above right] {\(B\starv\)} (s);
 \draw[edge] (z) -- node[below left] {\(0A\)} (a);
 \draw[edge] (a) -- node[below=14pt,inner sep=1pt] {\(AAC\)} (ac);
 \draw[edge] (ac) -- node[below right] {\(AC\starv\)} (s);
\end{tikzpicture}
\caption{The directed two-versus-three handleslide pentagon.}
\label{fig:five-edge-pentagon}
\end{figure}
\begin{headlinetheorem}[Protected-sector geometric pentagon]
\label{thm:conceptual-pentagon}
For every supplied protected three-handle sector, the five slides can be
chosen with compatible complete endpoint markings so that the two route
composites are isotopic through maps fixed on the protected collar.  Their
boundary maps have no meridian--longitude shear, preserve one rational
Lagrangian, and determine the same weight-zero Walker cylinder.  The formal
witness package is stated in \cref{thm:complete-marked-pentagon}; the relative
isotopy and Walker equality are isolated again in
\cref{thm:relative-pentagon,thm:walker-pentagon}.
\end{headlinetheorem}

The figure records only the route skeleton.  To compare the two composites,
we must also record the actual complete disk row carried at each vertex.  The
five rows below are constructed independently from the supplied descendants;
an edge label does not mean that its map has already been applied to the row
at the preceding vertex.  This keeps the graph of route choices separate from
the endpoint data on which the later edge maps act.
The active disk rows at the five vertices are defined directly from the
supplied descendants:
\begin{equation}
\begin{array}{c|ccc}
v&D_i^v&D_j^v&D_k^v\\
\hline
0&i_0&j_0&k_0\\
B&i_0&J&k_0\\
A&I_A&j_0&k_0\\
AC&I_\star&j_0&k_0\\
\starv&I_\star&J&k_0.
\end{array}
\label{tab:five-active-disk-rows}
\end{equation}
Section~\ref{sec:vertex-geometry} proves that these are five complete,
independently constructed disk systems; no row in
\eqref{tab:five-active-disk-rows} is obtained by applying an edge map to a
previous row.

For later use, if \(F_e\) denotes the eventual global representative of
the edge \(e\), define
\begin{equation}
 F_L=F_{B\starv}\compose F_{0B},\qquad
 F_R=F_{AC\starv}\compose F_{AAC}\compose F_{0A}.
 \label{eq:two-pentagon-routes}
\end{equation}
Equation \eqref{eq:two-pentagon-routes} is notation only at this stage.
Neither a representative nor a relation between the two composites has
yet been chosen.

\subsection{The five typed positive slides}

For an edge \(e:v\to w\), let
\(d_{e,1}^v,d_{e,2}^v,d_{e,s}^v\) denote respectively its moving,
carrier, and spectator disks at the source.  The five local instances
are exactly
\begin{equation}
\begin{array}{c|c|c|c|c|c}
e&d_{e,1}^v&d_{e,2}^v&
\text{positive carrier push-off}&\text{band}&d_{e,s}^v\\
\hline
0B&j_0&k_0&k_\varepsilon&\beta_0&i_0\\
B\starv&i_0&J&J^+&\alpha&k_0\\
0A&i_0&j_0&j_\varepsilon&\alpha&k_0\\
AAC&I_A&k_0&k_{2\varepsilon}&\beta_1&j_0\\
AC\starv&j_0&k_0&k_\varepsilon&\beta_0&I_\star.
\end{array}
\label{tab:five-source-edge-roles}
\end{equation}
Their target descendants are
\begin{equation}
\begin{array}{c|ccc}
e&d_{e,1}^w&d_{e,2}^w&d_{e,s}^w\\
\hline
0B&J&k_0&i_0\\
B\starv&I_\star&J&k_0\\
0A&I_A&j_0&k_0\\
AAC&I_\star&k_0&j_0\\
AC\starv&J&k_0&I_\star.
\end{array}
\label{tab:five-target-edge-roles}
\end{equation}
Three points in these tables prevent common but invalid simplifications.
At \(B\starv\), the band \(\alpha\) meets the
\(j_\varepsilon\)-lobe of the complete push-off \(J^+\), rather than an
elementary \(j\)-disk substituted for \(J\).  At \(AAC\), the entire disk
\(I_A\), including its attached \(j\)-portion and complete marking, is
the mover.  At \(AC\starv\), the spectator is the actual terminal disk
\(I_\star\), not its ancestral \(i_0\)-piece.

Equivalently, forgetting descendants but retaining pair type, the five
roles are
\begin{equation}
\begin{array}{c|ccccc}
e&0B&B\starv&0A&AAC&AC\starv\\
\hline
\text{active pair; spectator}
&(j,k;i)&(i,J;k)&(i,j;k)&(I_A,k;j)&(j,k;I_\star)\\
\text{model pair}
&(j,k)&(i,j)&(i,j)&(i,k)&(j,k).
\end{array}
\label{tab:five-model-pairs}
\end{equation}
The model-pair row controls the three common footprint disks constructed
in \cref{sec:endpoint-atlases}; the first row controls the literal
endpoint-specific marking at each incidence.

\subsection{The smallest case \texorpdfstring{\(N=3\)}{N=3}}

When \(N=3\), the active handles \((i,j,k)\) are all the product handles, so
the five rows above can be read without a spectator region of unused handles.
Along the upper route, \(0B\) slides \(j_0\) over \(k_0\) along \(\beta_0\)
to produce \(J\), and \(B\starv\) then slides \(i_0\) over the complete
push-off \(J^+\) along \(\alpha\) to produce \(I_\star\).  Along the lower
route, \(0A\) first produces \(I_A\) by sliding \(i_0\) over \(j_0\);
\(AAC\) moves the whole marked disk \(I_A\) over \(k_0\) along \(\beta_1\)
to produce \(I_\star\); and \(AC\starv\) produces \(J\) while the actual
terminal disk \(I_\star\) is the spectator.  Thus both routes end at the
same independently fixed row \((I_\star,J,k_0)\), but they reach it through
different typed edge data.

The later construction assigns endpoint charts, full-normal collars, cut
maps, quotient descents, and global extensions to these five edges.  In the
five-edge finite compatibility enumeration (denoted PC5; see
\cref{sec:pc5}), the five unused-handle G8 records are still present as typed
slots, but their domains are empty at \(N=3\); every other protected product
domain remains nonempty.  The common coordinate product displayed below is
therefore a useful check of this smallest route, not a substitute for the
relative isotopy proved in Section~\ref{sec:rigidity-pentagon}.

\subsection{The integral coordinate check}

The matrices record the meridian descendants and product-framed dual action
of the five endpoint rows.  They check the typed edge data; the geometric
construction and relative isotopy remain to be proved.  In the
ordered original meridian basis \((m_i,m_j,m_k)\), let the columns of
\(S_v\) be the meridian descendants at \(v\).  Then
\begin{equation}
\begin{aligned}
S_0&=I,&
S_B&=\begin{pmatrix}1&0&0\\0&1&0\\0&1&1\end{pmatrix},&
S_A&=\begin{pmatrix}1&0&0\\1&1&0\\0&0&1\end{pmatrix},\\
S_{AC}&=\begin{pmatrix}1&0&0\\1&1&0\\1&0&1\end{pmatrix},&
S_\star&=\begin{pmatrix}1&0&0\\1&1&0\\1&1&1\end{pmatrix}.
\end{aligned}
\label{eq:vertex-meridian-matrices}
\end{equation}
For \(e:v\to w\), put \(M_e=S_wS_v^{-1}\).  The typed matrices are
\begin{equation}
\begin{aligned}
M_{0B}&=\begin{pmatrix}1&0&0\\0&1&0\\0&1&1\end{pmatrix},&
M_{B\starv}&=\begin{pmatrix}1&0&0\\1&1&0\\1&0&1\end{pmatrix},\\
M_{0A}&=\begin{pmatrix}1&0&0\\1&1&0\\0&0&1\end{pmatrix},&
M_{AAC}&=\begin{pmatrix}1&0&0\\0&1&0\\1&0&1\end{pmatrix},\\
M_{AC\starv}&=\begin{pmatrix}1&0&0\\0&1&0\\-1&1&1\end{pmatrix}.
\end{aligned}
\label{eq:five-meridian-matrices}
\end{equation}
In particular, \(M_{0B}\neq M_{B\starv}\); there is no untyped
\(B\)-matrix that can be reused at both edges.

The formal product-framed dual block is \(L_e=M_e^{-T}\):
\begin{equation}
\begin{aligned}
L_{0B}&=\begin{pmatrix}1&0&0\\0&1&-1\\0&0&1\end{pmatrix},&
L_{B\starv}&=\begin{pmatrix}1&-1&-1\\0&1&0\\0&0&1\end{pmatrix},\\
L_{0A}&=\begin{pmatrix}1&-1&0\\0&1&0\\0&0&1\end{pmatrix},&
L_{AAC}&=\begin{pmatrix}1&0&-1\\0&1&0\\0&0&1\end{pmatrix},\\
L_{AC\starv}&=\begin{pmatrix}1&0&1\\0&1&-1\\0&0&1\end{pmatrix}.
\end{aligned}
\label{eq:five-dual-matrices}
\end{equation}
Direct multiplication gives
\begin{align}
M_{B\starv}M_{0B}
 &=M_{AC\starv}M_{AAC}M_{0A}=S_\star,
 \label{eq:meridian-route-arithmetic}\\
L_{B\starv}L_{0B}
 &=L_{AC\starv}L_{AAC}L_{0A}
 =S_\star^{-T}
 =\begin{pmatrix}1&-1&0\\0&1&-1\\0&0&1\end{pmatrix}.
 \label{eq:dual-route-arithmetic}
\end{align}

\begin{warning}[What the matrices do not prove]
\label{warn:numerical-shadow-only}
Equations \eqref{eq:meridian-route-arithmetic} and
\eqref{eq:dual-route-arithmetic} prove only finite arithmetic.  They do
not construct any edge diffeomorphism, show that its full action is
\(\operatorname{diag}(M_e,M_e^{-T})\), rule out mixed
meridian--longitude shear, or produce a relative isotopy between
\(F_L\) and \(F_R\).  Those are geometric conclusions of
\cref{sec:homology,sec:rigidity-pentagon}.  In particular, mapping-class
equality will not be inferred from the common matrix product.
\end{warning}

%% file: P2 copy/sections/04_main_theorem.tex
\section{Main theorem and construction order}
\label{sec:main-theorem}

The edge maps must fit together at their endpoints as marked maps.  Choosing
each slide representative separately would not ensure that two incident
edges use the same disk charts, collars, or spectator data.  We therefore
choose all five vertex systems before the endpoint charts and edge maps.
The theorem constructs one such marked system and compares its two routes.

Whenever a signed bicollar appears below, its negative normal coordinate is on
the local side and its positive normal coordinate is on the spectator side.
The later collar construction gives the corresponding product coordinates.

Full-normal pairing identities allow the cut maps to descend and extend to
global maps.  Transport of the embedded meridian and dual-longitude rows
then gives their homology blocks and the common preserved Lagrangian.  The
relative isotopy compares the two composites with their complete protected
collar fixed, and the preserved Lagrangian makes the Walker seam corrections
vanish.  Each step concerns the same selected maps and endpoint data.

Let
\[
 \cT=(g,N,W:X\longrightarrow Y_{\mathrm{geom}},i,j,k,
 \mathfrak C_{\mathrm{ext}},\lambda_g,\cL_{ijk})
 \tag{4.1}\label{eq:input-tuple}
\]
be a supplied protected-sector tuple in the sense of
\cref{sec:protected-sectors}.  Thus \(g\geq 1\), \(N\geq 3\), the indices
\(i,j,k\in\{1,\ldots,N\}\) are pairwise distinct, and
\(\cL_{ijk}\) contains the complete protected local geometry rather than
merely its homology classes.  Recall the vertex and edge sets
\[
 V=\{0,B,A,AC,\starv\},\qquad
 E_5=\{0B,B\starv,0A,AAC,AC\starv\}.
 \tag{4.2}\label{eq:pentagon-sets-main}
\]

\Needspace{4\baselineskip}
\begin{theorem}[Positive handleslide pentagon with complete markings]
\label{thm:complete-marked-pentagon}
For every tuple \(\cT\) in \eqref{eq:input-tuple}, there is a coordinated
system with the following properties.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item \emph{One vertex-first package.}
There is first one simultaneous choice
\[
 \mathbf V=\left(
  \mathfrak C_v,K_v,\cQ_v,q_v^P,q_v,q_v^{(3)},
  \rho_v^{(3)},\rho_v,p_v,\bar z_v,
  z_v:D^2\times[0,u_0]\longrightarrow K_v
 \right)_{v\in V}
 \tag{4.3}\label{eq:vertex-package}
\]
with one positive, vertex-only depth \(u_0\).  Every edge incident to a
vertex uses the literal corresponding member of \(\mathbf V\); there are no
edge-indexed replacements.  On the boundary of the disk collar,
\[
 p_v\rho_v z_v(x,0)=\bar z_v(x).
 \tag{4.4}\label{eq:correct-rc0}
\]
The trace map \(\rho_v\) in \eqref{eq:correct-rc0} is essential for the
types to match.

\item \emph{Ten endpoint atlases followed by five edge triples.}
Only after \(\mathbf V\) has been fixed are there a common depth
\(0<u_{\mathrm{cmp}}<u_0\), ten incidence-labelled spectator atlases, and
five coherent triples.  The incidence set is
\begin{align*}
 \mathcal I_{10}=\{&(0B,0),(0B,B),(B\starv,B),(B\starv,\starv),
 (0A,0),(0A,A),\\
 &(AAC,A),(AAC,AC),(AC\starv,AC),(AC\starv,\starv)\}.
\end{align*}
For each \((e,u)\in\mathcal I_{10}\) there is an atlas \(\Xi^z_{e,u}\).  Equal
atlas values do not erase incidence labels.  For every edge \(e:v\to w\)
there is then one triple
\[
 \Fcut e:K_v\longrightarrow K_w,\qquad
 \Fquot e:U_{ijk,v}\longrightarrow U_{ijk,w},\qquad
 \Fglob e:(W,\mathfrak C_v)\longrightarrow(W,\mathfrak C_w),
 \tag{4.5}\label{eq:three-map-triple}
\]
of orientation-preserving diffeomorphisms.  The first is the cut-ball map,
the second its quotient descent, and the third its global extension.  They
obey
\begin{align}
 \Fcut e z_v&=z_w
 &&\text{on }D^2\times[0,u_{\mathrm{cmp}}],
 \tag{4.6}\label{eq:z-comparison-main}\\
 \Fquot e\rho_v^{(3)}&=\rho_w^{(3)}\Fcut e,
 \tag{4.7}\label{eq:descent-conjugacy-main}\\
 \Fglob e|_{U_{ijk,v}}&=\Fquot e,
 &\Fglob e|_{W\setminus\Int U_{ijk,v}}&=\id,
 \tag{4.8}\label{eq:global-extension-main}\\
 (\Fglob e|_{\partial_+W})\rho_v
 &=\rho_w(\Fcut e|_{\partial K_v}).
 \tag{4.9}\label{eq:boundary-conjugacy-main}
\end{align}
The map \(\Fquot e\) is the unique map induced by \(\Fcut e\), and its
smooth inverse is induced by \((\Fcut e)^{-1}\).

\item \emph{All-jet stabilization and finite compatibility.}
For each edge, the local and spectator pieces meet along an internal disk
\(E_e\), which is not the global attachment disk \(E\).  Their extensions
agree to every order on an open signed bicollar of \(E_e\).  All fifteen
full-normal pairing conjugacies, in both directed forms, hold before
quotient descent.  After descent and global extension, the same three-stage
map system satisfies the complete stabilization and finite-compatibility
conditions.

More precisely, the finite compatibility package has 45 ordered group
headers and 185 typed records, with per-edge group sizes
\[
 (7,6,2,12,1,1,3,4,1).
 \tag{4.10}\label{eq:pc5-counts-main}
\]
At \(N=3\) the five unused-handle records remain in this typed census but
their domains are empty.  Write
\(\eps_{\mathrm{pair}}^{\mathrm{src}}>0\) for the common full-normal
pairing depth obtained during the vertex construction.  The package then
defines the common subordinate depths
\[
 u_{\mathrm{pair}}
 =\tfrac12\min\{u_{\mathrm{cmp}},\eps_{\mathrm{pair}}^{\mathrm{src}}\},
 \qquad
 \eps_{\mathrm{PC5,work}}=\tfrac12u_{\mathrm{cmp}},
 \qquad
 \eps_{\mathrm{PC5,pair}}=\tfrac12u_{\mathrm{pair}}.
 \tag{4.11}\label{eq:fresh-depths-main}
\]
In particular, no source depth is silently reused as a later compatibility
depth.

\item \emph{Domains and roles of the three map stages.}
The three maps in \eqref{eq:three-map-triple} form one system
\[
 \Fcut e\longmapsto\Fquot e\longmapsto\Fglob e.
 \tag{4.12}\label{eq:map-registry-main}
\]
Cut-level face, ribbon, spoke, pairing, and internal-interface assertions
belong to \(\Fcut e\).  Quotient descent belongs to \(\Fquot e\).  The
 two-sided global-\(E\) collar, the old region, and unused handles belong only
to \(\Fglob e\), after descent and exterior extension.  With these domains fixed,
the two cut routes use the same vertex data and their discrepancy is the
identity on one complete protected boundary collar.

\item \emph{Homology and the common Lagrangian.}
Put
\[
 U=\Span_{\Q}\{m_i,m_j,m_k\},\qquad
 \Lambda=\lambda_g^Y\oplus
 \bigoplus_{t\notin\{i,j,k\}}\Q[m_t]\oplus U.
 \tag{4.13}\label{eq:common-lagrangian-main}
\]
For \(e:v\to w\), let
\[
 h_e=p_w(\Fglob e|_{\partial_+W})p_v^{-1}:Y\longrightarrow Y.
 \tag{4.14}\label{eq:outgoing-map-main}
\]
The same global maps \(\Fglob e\) transport the embedded meridian and
product-framed dual-longitude rows.  Relative to the resulting splitting,
\[
 h_{e*}=I_{\mathrm{ext}}\oplus
 \begin{pmatrix}M_e&0_3\\0_3&M_e^{-T}\end{pmatrix}.
 \tag{4.15}\label{eq:homology-block-main}
\]
Both zero mixed blocks are geometric conclusions; neither is inferred from
symplecticity.  The actual maps and their actual inverses satisfy
\[
 h_{e*}\Lambda=\Lambda=h_{e*}^{-1}\Lambda.
 \tag{4.16}\label{eq:lag-main}
\]
When \(N=3\), the unused-handle sum in \eqref{eq:common-lagrangian-main}
is empty.

\item \emph{Relative pentagon and mapping classes.}
In right-factor-first order, set
\[
 F_L=F_{B\starv}\compose F_{0B},\qquad
 F_R=F_{AC\starv}\compose F_{AAC}\compose F_{0A}.
 \tag{4.17}\label{eq:global-routes-main}
\]
There is an isotopy \(\mathscr H_s\), fixed on the prescribed complete
marking and collar, with
\[
 \mathscr H_0=F_R^{-1}\compose F_L,\qquad
 \mathscr H_1=\id_W.
 \tag{4.18}\label{eq:rigidity-path-main}
\]
Consequently \(\Gamma_s=F_R\compose\mathscr H_s\) has
\(\Gamma_0=F_L\) and \(\Gamma_1=F_R\).  For the common background marking
\(\mathfrak C_{\mathrm{bg}}\),
\[
 [h_{B\starv}\compose h_{0B}]
 = [h_{AC\starv}\compose h_{AAC}\compose h_{0A}]
 \quad\text{in }\pi_0\Diff^+(Y,\mathfrak C_{\mathrm{bg}}).
 \tag{4.19}\label{eq:mcg-pentagon-main}
\]
This equality is induced by the relative isotopy, not by the equality of
the corresponding integer matrices.

\item \emph{Literal zero-weight Walker lift.}
For the Walker mapping cylinders \(H_e=C([h_e],0)\), forward composition
and the two-sided equality \eqref{eq:lag-main} give
\[
 H_{B\starv}H_{0B}
 =H_{AC\starv}H_{AAC}H_{0A}
 =C([h_{B\starv}\compose h_{0B}],0).
 \tag{4.20}\label{eq:walker-main}
\]
Every constituent weight, all three ordered Maslov seam corrections, and
both route weights are literally zero.
\end{enumerate}
\end{theorem}

The theorem is existential, not canonical: it produces one coordinated
system for every supplied protected sector.  It neither asserts uniqueness
nor compares arbitrary choices.  The precise external boundary is collected
in \cref{sec:scope-boundary}.

\subsection{Construction order}
\label{subsec:witness-order}

For later reference, the reader-facing construction order is
\begin{equation}
\begin{tikzpicture}[
  node distance=6mm and 6mm,
  stagebox/.style={draw,rounded corners=3pt,align=center,inner sep=3.5pt,
    text width=31mm,font=\small},
  arr/.style={-{Latex[length=1.8mm]},thick}
]
  \node[stagebox] (vertex) {vertex data};
  \node[stagebox,right=of vertex] (charts) {compatible endpoint charts};
  \node[stagebox,right=of charts] (cut) {cut maps and quotient descent};
  \node[stagebox,below=of cut] (global) {global extensions};
  \node[stagebox,left=of global] (lag) {homology and a common Lagrangian};
  \node[stagebox,left=of lag] (isotopy) {relative isotopy};
  \node[stagebox,below=of isotopy] (walker) {weight-zero Walker relation};
  \draw[arr] (vertex) -- (charts);
  \draw[arr] (charts) -- (cut);
  \draw[arr] (cut) -- (global);
  \draw[arr] (global) -- (lag);
  \draw[arr] (lag) -- (isotopy);
  \draw[arr] (isotopy) -- (walker);
\end{tikzpicture}
\tag{4.21}\label{eq:witness-order-main}
\end{equation}
The endpoint-extension equation is therefore asserted only after the
representative has been selected.  Likewise, the edge-dependent collar
widths restrict \(u_{\mathrm{cmp}}\); they do not redefine \(u_0\), any
\(z_v\), or the domain \(D^2\times[0,u_0]\).

%% file: P2 copy/sections/05_vertex_geometry.tex
\section{Vertex-first cut geometry}
\label{sec:vertex-geometry}

At a shared endpoint, composition requires one marked cut ball and one set
of collars for both incident edges.  We therefore construct the complete
vertex rows and their cut balls before choosing any edge map.  The same
vertex collars will later coordinate the local and spectator extensions.

Throughout this section the protected input \(\cT\) is fixed, but no edge
representative is chosen.  Every object is constructed once for each
\(v\in V\), directly from the row in
\eqref{tab:five-active-disk-rows}.  Every incident edge uses this same
vertex datum.

\subsection{Complete rows and relative ball identifications}

For \(v\in V\), cut the active sector along its three displayed row disks:
\begin{equation}
 K_v
 =U_{ijk}\mathbin{\backslash\!\backslash}
   (D_i^v\cup D_j^v\cup D_k^v).
 \label{eq:vertex-cut-ball}
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  obj/.style={draw,rounded corners=5pt,minimum width=4.2cm,minimum height=2.05cm},
  outputbox/.style={draw,rounded corners=5pt,minimum width=3.6cm,minimum height=1.55cm},
  note/.style={draw,rounded corners=3pt,align=center,inner sep=4pt,text width=4.4cm},
  arr/.style={-{Latex[length=2mm]},thick},
  disk/.style={draw,thick}
]
  \node[obj] (U) at (0,0) {};
  \node[fill=white,inner sep=1pt] at ($(U.north)+(0,-.28)$) {\(U_{ijk}\)};
  \draw[disk] (-1.05,-.30) -- (-1.05,.38);
  \draw[disk] (0,-.30) -- (0,.38);
  \draw[disk] (1.05,-.30) -- (1.05,.38);
  \node[font=\scriptsize] at (-1.05,-.62) {\(D_i^v\)};
  \node[font=\scriptsize] at (0,-.62) {\(D_j^v\)};
  \node[font=\scriptsize] at (1.05,-.62) {\(D_k^v\)};
  \node[outputbox] (K) at (6.5,0) {\(K_v\cong D^3\)};
  \draw[arr] (U.east) -- (K.west);
  \node[align=center,font=\small] at (3.25,1.50)
    {cut along the complete\\three-disk row};
  \node[note,below=8mm of K] (relative)
    {chosen relative ball identification:\\\(E\) and its full bicollar are fixed};
  \draw[densely dashed] (K.south) -- (relative.north);
\end{tikzpicture}
\caption{The vertex-first cut-ball construction.  Every edge incident to
\(v\) uses this same complete row and the same relative ball identification.
The drawing records the cutting operation and fixed bicollar only; the disk
shapes are schematic.}
\label{fig:cut-ball-marking}
\end{figure}

\Needspace{4\baselineskip}
\begin{proposition}[Five complete vertex rows]
\label{prop:five-complete-rows}
The disks in each row of \eqref{tab:five-active-disk-rows} are embedded,
pairwise disjoint, oriented, and product framed.  The cut manifold \(K_v\)
is an oriented smooth \(3\)-ball.  Moreover, the ball identification may
be chosen to fix the global interface disk \(E\) and its full bicollar.
After adjoining the unchanged exterior row, each active triple therefore
gives a complete global row \(\mathfrak C_v\).
\end{proposition}

\paragraph{Band separation and relative ball gluing.}
The height and band separations first make the composite disks embedded and
product framed.  Cutting the central co-cores then reduces each row to the
same three elementary handles, while the prescribed cancellation order keeps
the terminal overlapping lobes distinct.  Because every move misses the
interface disk and its bicollar, the relative ball identifications glue to one
complete global row.

\begin{proof}
The height separations \eqref{eq:height-separation}, band separations
\eqref{eq:band-separation}, and disjoint smoothing boxes show directly
that every band sum in \eqref{eq:four-descendant-disks} is embedded.
The band orientations are the positive band-sum orientations, and the
simultaneous quadrant rounding makes the product normals on disk pieces
and bands agree.  Thus each composite disk has one global product-normal
collar.  This proves embeddedness, disjointness, orientation, and framing
without using homology.

Let
\begin{equation}
 C=\operatorname{Round}\bigl(\chi(Q\times[1-\tau,1])\bigr).
 \label{eq:central-three-ball}
\end{equation}
It is a ball, and \(U_{ijk}\) is obtained from it by attaching the three
product \(1\)-handles.  Cutting a handle along its middle co-core leaves
two half-handles, each a ball attached to the current ball along a disk;
absorbing the half-handle is a boundary-collar compression.  The row
\(v=0\) is therefore a complete co-core system.

For the four composite rows, after the carrier co-core has been cut, each
band lobe is boundary parallel in its supplied product box.  Sliding it
through the cleared half-handle retracts the composite disk to its root
while preserving the entire normal germ.  Applying this elementary
cancellation in the exact orders printed in
\cref{tab:five-cut-schedules} reduces every row to the three elementary
co-cores.  At the terminal vertex the \(k_\varepsilon\)-lobe of \(J\) is
nearer and is removed first; only then may the
\(k_{2\varepsilon}\)-lobe of \(I_\star\) pass through the cleared region.
No simultaneous cancellation or disjoint corridor for those two lobes
is assumed.  All isotopies are supported in the supplied handle, band,
and smoothing reserves, which miss \(E\), its bicollar, the old region,
and the unused handles.  This proves the relative ball assertion.

Finally cut the frozen exterior disks first.  The active remainder meets
the exterior cut product only along \(E\), and the five relative
identifications agree there.  Replacing one \(K_v\) by another therefore
does not alter the exterior cut product, proving completeness of the
global row.
\end{proof}

\subsection{Direct dual longitudes}

The dual curves must be constructed geometrically; their homology classes
alone do not supply embedded product-framed representatives.

\begin{lemma}[Direct dual-track update]
\label{lem:direct-dual-update}
Suppose a positive product-zero-framed slide replaces a moving disk
\(D_a\) by \(D_a'=D_a\#D_b^+\) and fixes the carrier \(D_b\).  If
\(\lambda_a,\lambda_b\) are disjoint product-framed duals before the
slide, then in a boundary-parallel track beside the meridian band one may
take
\begin{equation}
 \lambda_a'=\lambda_a,\qquad
 \lambda_b'=\lambda_b\natural(-\lambda_a)^+.
 \label{eq:direct-dual-update}
\end{equation}
After a product-germ-preserving bigon push, these are embedded disjoint
duals for \(D_a',D_b\).
\end{lemma}

\begin{proof}
Before the bigon push, \(D_a'\) meets \(\lambda_b'\) in two points.  The
carrier lobe \(D_b^+\) meets the \(\lambda_b\)-piece positively, while
the \(D_a\)-piece meets \((-\lambda_a)^+\) negatively.  Their joining
arcs bound the plumbing rectangle, whose interior misses all four
objects.  Push the longitude side across this bigon while keeping the
ambient normal coordinate fixed.  The two intersections cancel; the
positive diagonal intersections
\(D_a'\cdot\lambda_a'=D_b\cdot\lambda_b'=1\) remain, and all spectator
germs are unchanged.
\end{proof}

Choose the three joining rectangles in distinct reserved tracks and set
\begin{equation}
\begin{aligned}
 L_{ji}&=\ell_j\natural_{\alpha^\vee}(-\ell_i)^+,\\
 K_{ki}&=\ell_k\natural_{\beta_{ki}^\vee}(-\ell_i)^+,\\
 K_{kj}&=\ell_k\natural_{\beta_{kj}^\vee}(-\ell_j)^+.
\end{aligned}
\label{eq:three-direct-longitudes}
\end{equation}
Repeated application of \cref{lem:direct-dual-update}, still before any
edge, gives
\begin{equation}
\begin{array}{c|ccc}
v&\lambda_i^v&\lambda_j^v&\lambda_k^v\\
\hline
0&\ell_i&\ell_j&\ell_k\\
B&\ell_i&\ell_j&K_{kj}\\
A&\ell_i&L_{ji}&\ell_k\\
AC&\ell_i&L_{ji}&K_{ki}\\
\starv&\ell_i&L_{ji}&K_{kj}.
\end{array}
\label{tab:five-direct-dual-rows}
\end{equation}
The rectangles and their bigon boxes are disjoint, so the simultaneous
rows are embedded and product framed.  Put
\(m_s^v:=\partial D_s^v\) on the outgoing boundary.  More strongly,
\begin{equation}
 m_s^v\mathbin{\cdot}\lambda_r^v=\delta_{sr},\qquad
 m_s^v\cap\lambda_r^v=\varnothing\quad(s\neq r),
 \label{eq:geometric-dual-intersections}
\end{equation}
where the diagonal intersection is one positive transverse point in the
original handle chart.  The identities
\begin{equation}
 [L_{ji}]=[\ell_j]-[\ell_i],\quad
 [K_{ki}]=[\ell_k]-[\ell_i],\quad
 [K_{kj}]=[\ell_k]-[\ell_j]
 \label{eq:dual-homology-check}
\end{equation}
are checks on these already constructed curves, not substitutes for the
track construction.

After cutting, the diagonal intersection opens each \(\lambda_r^v\) into
an oriented arc
\begin{equation}
 c_{r,v}:D_{r,v}^-\longrightarrow D_{r,v}^+.
 \label{eq:cut-dual-ribbon-core}
\end{equation}
Its product neighborhood is the framed dual ribbon used in the
cut-sphere marking.

\subsection{The marked cut sphere}

Let \(S=S^2_{Q0}\) denote the abstract sphere cellulated in
\cref{app:cut-schedules}.  It has seven core faces
\begin{equation}
 E,\quad i^-,i^+,\quad j^-,j^+,\quad k^-,k^+,
 \label{eq:seven-cut-faces}
\end{equation}
three spoke--dual branches \(E\to r^-\to r^+\), one complementary
\(24\)-gon \(Z_{\mathrm{mod}}\), and cell count
\begin{equation}
 (V_{\mathrm{cell}},E_{\mathrm{cell}},F_{\mathrm{cell}})
 =(48,84,38).
 \label{eq:q0-cell-census}
\end{equation}

\Needspace{4\baselineskip}
\begin{proposition}[Five direct smooth realizations]
\label{prop:five-sphere-realizations}
For each \(v\in V\) there is an orientation-preserving diffeomorphism
\begin{equation}
 b_v:S\overset{\cong}{\longrightarrow}\partial K_v
 \label{eq:five-boundary-realizations}
\end{equation}
which sends every indexed face, ribbon, spoke, detector, and attachment
sector to its directly constructed counterpart on \(\partial K_v\).  The five maps
are chosen independently from the vertex rows and obey one common
signed-face convention.
\end{proposition}

\paragraph{The fat-tree disk and its complementary disk.}
The seven cut faces and three dual arcs first form a realized fat tree on each
cut sphere. The prescribed spoke slots make its regular neighbourhood a disk,
leaving one complementary disk; product charts identify the common ribbon
data, and an endpoint-flat boundary interpolation extends that identification
over the complement. The common detector and face convention are therefore
part of the smooth realization, not consequences of the cell count.

\begin{proof}
On \(\partial K_v\), begin with the seven realized cut faces and the
three disjoint dual arcs \eqref{eq:cut-dual-ribbon-core}.  They form four
forest components.  Choose one spoke
\(s_{r,v}:E\to D_{r,v}^-\) at a time, attaching on \(E\) in the cyclic
slots
\begin{equation}
 p_i=1,\qquad p_j=5,\qquad p_k=3.
 \label{eq:spoke-attachment-slots}
\end{equation}
Each spoke joins two distinct components in the connected complement,
so no cycle is created.  The resulting regular neighborhood of the
connected fat tree is a disk; its complement in the sphere
\(\partial K_v\) is a second disk \(Z_v\).  Thickening the six tree edges
gives the spoke and dual-ribbon rectangles.  The supplied \(E\)-collar
also carries one common detector with zero turning in both frame
directions.

Product-coordinate maps identify the regular neighborhood of the abstract
fat tree with the realized one and agree on complete overlap strips.  To
extend over the complementary disk, choose polar charts in which the
boundary germ has the form
\begin{equation}
 (r,[\theta])\longmapsto(r,[f_v(\theta)]),\qquad
 f_v(\theta+1)=f_v(\theta)+1,\quad f_v'(\theta)>0.
 \label{eq:complementary-disk-boundary-germ}
\end{equation}
With \(f_{v,s}=(1-s)\operatorname{id}+sf_v\) and an endpoint-flat radial
cutoff \(\eta\), use
\begin{equation}
 (r,[\theta])\longmapsto
 \bigl(r,[f_{v,\eta(r)}(\theta)]\bigr).
 \label{eq:positive-polar-fill}
\end{equation}
It is the identity near the polar center, hence smooth there, and for
\(r>0\) its angular derivative is
\((1-\eta(r))+\eta(r)f_v'(\theta)>0\).  It is therefore a positive disk
diffeomorphism agreeing to all orders with the boundary map on a full
annulus.  Gluing gives \(b_v\).  The explicit face list in
\cref{app:cut-schedules} proves the full incidence statement; a cell
count alone would not.
\end{proof}

For each \(r\), fix an orientation-reversing
\(\jmath_r:D^2\to D^2\) and positive face charts
\(\kappa_{r,v}^{\sigma,\partial}:D^2\to D_{r,v}^{\sigma}\) so that
\begin{equation}
 \kappa_{r,v}^{+,\partial}
 =\gamma_{r,v}\kappa_{r,v}^{-,\partial}\jmath_r^{-1},
 \label{eq:positive-face-chart}
\end{equation}
where \(\gamma_{r,v}\) is the canonical identification of the two cut
copies.  The surface pairings are
\begin{equation}
\begin{aligned}
 \pi_{r,v}^{-+,\partial}
  \kappa_{r,v}^{-,\partial}(z)
 &=\kappa_{r,v}^{+,\partial}(\jmath_rz),\\
 \pi_{r,v}^{+-,\partial}
 &=(\pi_{r,v}^{-+,\partial})^{-1}.
\end{aligned}
\label{eq:surface-face-pairings}
\end{equation}
They are smooth orientation-reversing surface maps.  They are not
cellular: a negative face has four sectors and a positive face has two.

The inherited two-sided face collars have a uniform positive width
\(d_{\mathrm{inh}}\).  In their local doubles define
\begin{equation}
 \pi_{r,v}^{-+,\mathrm{full}}
  \bigl(\kappa_{r,v}^{-,\partial}(z),u\bigr)
 =\bigl(\kappa_{r,v}^{+,\partial}(\jmath_rz),u\bigr),
 \qquad |u|<d_{\mathrm{inh}}.
 \label{eq:full-normal-pairing}
\end{equation}
The normal coordinate is preserved for both signs.  Negative \(u\)
belongs to the reflected double and is not claimed to be a point of
\(K_v\).

\subsection{One relative inward collar at each vertex}

\begin{lemma}[Relative collar extension]
\label{lem:vertex-relative-collar-extension}
Let \(M\) be compact with boundary, let
\(O_0\Subset O_1\subset\partial M\), and suppose that
\[
 c^{\mathrm{loc}}:O_1\times[0,a)\longrightarrow M
 \]
is a prescribed inward collar.  Then, for some \(b>0\), it extends to a
global inward collar
\[
 c:\partial M\times[0,b)\longrightarrow M
 \]
which equals \(c^{\mathrm{loc}}\) literally on
\(O_0\times[0,b)\).
\end{lemma}

\begin{proof}
Push \(\partial_u\) forward by \(c^{\mathrm{loc}}\) to a field
\(X_{\mathrm{loc}}\).  Choose
\(O_0\Subset O_{1/2}\Subset O_1\), a smaller depth \(a_0<a\), any
inward field \(Y\) near \(\partial M\), and a cutoff \(\rho\) equal to
one on
\(c^{\mathrm{loc}}(\overline{O_{1/2}}\times[0,a_0])\), with support in
the image of the local collar.  Extend \(\rho X_{\mathrm{loc}}\) by zero
and put
\begin{equation}
 X=\rho X_{\mathrm{loc}}+(1-\rho)Y.
 \label{eq:relative-collar-field}
\end{equation}
The inward half-space is convex, so \(X\) is strictly inward along the
boundary.  Compactness and the inverse function theorem give a common
short time for which its flow is a global collar.  On \(O_0\), uniqueness
of integral curves makes that flow equal to the prescribed local flow.
\end{proof}

The compatibility required for this application is ambient compatibility,
not a consequence of the boundary diffeomorphism \(b_v\).  Write each
inherited ambient product germ as
\[
 g_\alpha:B_\alpha\times[0,a_\alpha)\longrightarrow K_v.
\]
Every nonempty old--old overlap is a frozen handle, band, or smoothing
product box, and its transition fixes the inward variable to all orders.
The local cancellation isotopies and the direct-dual bigon pushes are also
the identity in that variable.  At a global \(E\)-attachment the detector
and initial spoke rectangle inherit the same inward variable from the fixed
\(E\)-bicollar.  The remaining auxiliary spoke and annular regions are
chosen only afterward and have no competing old ambient germ.  These cases
are exhaustive because the other full local boxes are disjoint.  Hence,
after one finite shrink, every overlap has the literal form
\begin{equation}
 g_\alpha(x,t)=g_\beta(h_{\beta\alpha}(x),t),
 \label{eq:vertex-compatible-product-germs}
\end{equation}
and the fields \((g_\alpha)_*(\partial_t)\) glue to one field
\(X_v^{\mathrm{fix}}\) on the union of the inherited product germs.

Choose positive-depth unions
\(
 \overline{G_v^{\mathrm{keep}}}\Subset G_v^{\mathrm{work}}
\)
inside those germs, with the keep set containing every overlap on which
literal equality is required.  On the newly chosen realized fat-tree and
protected-annulus pieces choose any smooth inward field \(Y_v\), and let
\(\chi_v^{\mathrm{keep}}\) be one on \(G_v^{\mathrm{keep}}\) and supported in
\(G_v^{\mathrm{work}}\).  Extending
\(\chi_v^{\mathrm{keep}}X_v^{\mathrm{fix}}\) by zero, set
\begin{equation}
 X_v^{\mathrm{pre}}
 =\chi_v^{\mathrm{keep}}X_v^{\mathrm{fix}}
  +(1-\chi_v^{\mathrm{keep}})Y_v.
 \label{eq:vertex-local-collar-field}
\end{equation}
The inward cone is convex, so a common short-time flow gives a local collar
equal to every old product germ on a smaller positive-depth neighborhood;
its restrictions define the previously unassigned auxiliary spoke and
annular germs.  The inward face-pairing domains and images use this same
cut-face collar.  Only the nonnegative halves of the two-sided pairings lie
in the realized cut ball; their negative halves remain in the corresponding
local doubles and are not asserted to be restrictions of an inward collar.
Thus all realized cut-face, \(E\)-interface, band, ribbon, spoke, detector,
pairing, annular, and complete marking germs are restrictions of this one
local collar, and the relative collar-extension lemma applies.

Taking the minimum over the five resulting global collars gives a common
width \(b_{\mathrm{col}}>0\).  Let \(d_{\mathrm{germ}}>0\) be the minimum
positive depth on which the local collars agree literally with the finitely
many inherited germs, decreased if necessary to lie below their common
inherited depth.  After restricting the inherited full-normal face collars
to one common positive depth, denote that source-backed pairing depth by
\(\eps_{\mathrm{pair}}^{\mathrm{src}}>0\).  Choose, before every edge,
\begin{equation}
\begin{gathered}
 0<c_P\ll a\ll h_0\ll h,\qquad
 3h<\min\{b_{\mathrm{col}},d_{\mathrm{germ}}\},\\
 0<\epsilon_c<\eps_{\mathrm{pair}}^{\mathrm{src}}<
 \delta_{\mathrm{rig}}<\epsilon_{\mathrm{work}}<c_P,
\end{gathered}
\label{eq:vertex-depth-hierarchy}
\end{equation}
and restrict the resulting collars to
\begin{equation}
 c_v:\partial K_v\times[0,3h]\longrightarrow K_v.
 \label{eq:five-global-inward-collars}
\end{equation}
On every protected germ \(c_v\) is the already prescribed product
collar, literally and to all orders.

In particular, define the actual inward face pairing throughout
\([0,c_P)\) by
\begin{equation}
\begin{aligned}
\Pi_{r,v}^{-+,(3)}
 \bigl(c_v(\kappa_{r,v}^{-,\partial}(z),u)\bigr)
 &=c_v(\kappa_{r,v}^{+,\partial}(\jmath_rz),u),\\
\Pi_{r,v}^{+-,(3)}&=(\Pi_{r,v}^{-+,(3)})^{-1}.
\end{aligned}
\label{eq:actual-inward-pairing}
\end{equation}
On \(0\leq u\leq\epsilon_c\), this is the inward restriction of
\eqref{eq:full-normal-pairing}.  Thus regluing uses the same inward
coordinate as every other protected marking.  The surface equation
\eqref{eq:surface-face-pairings} alone would not supply this ambient
compatibility.

\subsection{The pre-edge quotient and disk collar}

Choose a positive disk chart
\(\zeta_{\mathrm{mod}}:D^2\to Z_{\mathrm{mod}}\).  Using its polar radius,
choose nested protected regions
\begin{equation}
 \mathcal P_{\mathrm{mod}}\Subset\mathcal U_{\mathrm{mod}}
 \Subset\mathsf W\subset S,\qquad
 \iota_0(x)=(x,0),
 \label{eq:nested-vertex-domains}
\end{equation}
where \(\mathsf W\) omits a closed disk around the polar center and
contains the full protected annulus.  We use the direct specialization
\begin{equation}
 b_v^\partial=b_v,\qquad
 \xi_v=(b_v|_{Z_{\mathrm{mod}}})\zeta_{\mathrm{mod}},
 \qquad G_v=\id_{\R};
 \label{eq:direct-vertex-gauge}
\end{equation}
thus no endpoint gauge is solved from an incident edge.

Define the protected and thickened vertex embeddings by
\begin{align}
q_v^P(x,t)&=c_v(b_v(x),t),
 &&(x,t)\in\mathsf W\times[0,c_P),
 \label{eq:protected-vertex-embedding}\\
q_v^{(3)}(x,t)&=c_v(b_v^\partial(x),t),
 &&(x,t)\in\mathcal U_{\mathrm{mod}}\times[0,c_P),
 \label{eq:thickened-vertex-embedding}\\
q_v&=q_v^{(3)}\iota_0|_{\mathcal P_{\mathrm{mod}}}.
 \label{eq:boundary-vertex-embedding}
\end{align}
The two ambient maps agree on their common domain.

Reglue the three signed face pairs using
\eqref{eq:actual-inward-pairing}.  The resulting typed quotient is
\begin{equation}
\rho_v^{(3)}:K_v\longrightarrow
U_{ijk,v}:=
K_v/\langle\Pi_{i,v}^{(3)},\Pi_{j,v}^{(3)},\Pi_{k,v}^{(3)}\rangle,
\qquad
\rho_v=\rho_v^{(3)}|_{\partial K_v}.
\label{eq:pre-edge-three-dimensional-quotient}
\end{equation}
This is vertex data only; it asserts no compatibility with a future edge
map.

To define the outgoing parameterization, construct the same five marked
rows directly in a fixed abstract copy of the three-handle sector in
\(Y\).  Let
\(\widehat b_v:S\to\widehat S_v\) be its cut-sphere realization and
\(\widehat\rho_v:\widehat S_v\to Y\) its regluing quotient.  On the
exposed sector set
\begin{equation}
 p_v\bigl(\rho_vb_v(x)\bigr)
 =\widehat\rho_v\widehat b_v(x),\qquad x\in S,
 \label{eq:direct-outgoing-parameterization}
\end{equation}
and use the supplied common exterior parameterization elsewhere.  The
face-pairing conjugacies make
\eqref{eq:direct-outgoing-parameterization} independent of the chosen
representative of a quotient class.  Since they hold on open face
collars, the descended map is smooth; the two clauses agree to all orders
on the global \(E\)-bicollar.  Thus
\[
 p_v:\partial_+(W,\mathfrak C_v)\overset{\cong}{\longrightarrow}Y
\]
is one direct vertex parameterization.  In particular, \(p_\star\) is not
defined by either route.

Set
\begin{equation}
 \bar z_v
 =p_v\rho_vb_v\zeta_{\mathrm{mod}}:D^2\longrightarrow Y.
 \label{eq:outgoing-complementary-disk}
\end{equation}
Finally choose, once from the common vertex depth \(c_P\),
\begin{equation}
 u_0=\frac12c_P>0,\qquad
 z_v(x,t)=c_v(b_v\zeta_{\mathrm{mod}}(x),t),
 \quad (x,t)\in D^2\times[0,u_0].
 \label{eq:vertex-only-disk-collar}
\end{equation}
No later edge-dependent shrink changes \(u_0\), \(z_v\), or its domain.
At \(t=0\), the definitions give the correctly typed boundary identity
\begin{equation}
 \boxed{p_v\rho_vz_v(x,0)=\bar z_v(x).}
 \label{eq:corrected-vertex-boundary-crosswalk}
\end{equation}
The factor \(\rho_v\) cannot be omitted: \(z_v(x,0)\) lies on the cut
sphere, whereas \(p_v\) is defined after regluing.

Collect the cellulation, pairings, collars, and quotient data into
\(\cQ_v\).  These choices give one common set of endpoint data for the
later edge constructions.

\begin{proposition}[Simultaneous pre-edge vertex package]
\label{prop:simultaneous-vertex-package}
For the fixed tuple \(\cT\), there is one simultaneous choice
\begin{equation}
 \left(
 \mathfrak C_v,K_v,\cQ_v,q_v^P,q_v,q_v^{(3)},
 \rho_v^{(3)},\rho_v,p_v,\bar z_v,
 z_v:D^2\times[0,u_0]\to K_v
 \right)_{v\in V}
 \label{eq:constructed-vertex-package}
\end{equation}
with one common \(u_0>0\).  Every component is fixed before all edge
footprints, endpoint atlases, and edge representatives.
\end{proposition}

The parameterizations in this simultaneous construction identify the supplied
exterior data with one common abstract background marking
\(\mathfrak C_{\mathrm{bg}}\) on \(Y\).  It contains exactly the old,
unused-handle, and global-\(E\) data induced by
\(\mathfrak C_{\mathrm{ext}}\), and no varying active vertex row.  This is
the relative structure used when the two outgoing routes are compared in
\cref{sec:rigidity-pentagon}.

\subsection{The frozen exterior splitting}

The vertex construction also fixes, independently of all edges,
\begin{equation}
 \iota_{\mathrm{old}}:H_1(X;\Q)\hookrightarrow H_1(Y;\Q),\quad
 H_{\mathrm{old}}=\im\iota_{\mathrm{old}},\quad
 \lambda_g^Y=\iota_{\mathrm{old}}(\lambda_g).
 \label{eq:old-homology-inclusion}
\end{equation}
For
\(\mathcal I_{\mathrm{unused}}
=\{1,\ldots,N\}\setminus\{i,j,k\}\), put
\begin{equation}
\begin{aligned}
H_{\mathrm{ext}}
 &=H_{\mathrm{old}}\oplus
 \bigoplus_{t\in\mathcal I_{\mathrm{unused}}}
   \bigl(\Q[m_t]\oplus\Q[\ell_t]\bigr),\\
I_{\mathrm{ext}}&=\id_{H_{\mathrm{ext}}},\\
\Lambda_{\mathrm{ext}}
 &=\lambda_g^Y\oplus
 \bigoplus_{t\in\mathcal I_{\mathrm{unused}}}\Q[m_t].
\end{aligned}
\label{eq:frozen-exterior-splitting}
\end{equation}
Writing \(m_r,\lambda_r\) for the \(p_0\)-images of the active framed row,
set
\begin{equation}
 U=\Span_{\Q}\{[m_i],[m_j],[m_k]\},\qquad
 U^\vee=\Span_{\Q}\{[\lambda_i],[\lambda_j],[\lambda_k]\}.
 \label{eq:active-homology-summands}
\end{equation}
Then
\begin{equation}
 H_1(Y;\Q)=H_{\mathrm{ext}}\oplus(U\oplus U^\vee),
 \qquad
 \Lambda=\Lambda_{\mathrm{ext}}\oplus U.
 \label{eq:pre-edge-homology-splitting}
\end{equation}
When \(N=3\), the unused sums in
\eqref{eq:frozen-exterior-splitting} are empty, and
\(\dim\Lambda=g+3=g+N\).  The later edge actions are compared in this
fixed homology splitting; preservation of \(\Lambda\) is proved in
\cref{sec:homology}.

%% file: P2 copy/sections/06_endpoint_atlases.tex
\section{Common charts and endpoint markings}
\label{sec:endpoint-atlases}

The vertex data in \eqref{eq:constructed-vertex-package} are now fixed.
An endpoint chart-and-marking system gives a local coordinate model in which
incident edge maps can later be compared.  Three common pair-type footprints
and five rounded local models supply the shared geometry; ten
incidence-labelled endpoint-native atlases retain which endpoint each chart
describes.  These charts are chosen before the edge representatives, so none
can be tailored to an equation involving an unselected cut map.

For each pair type, the common disk must contain the active footprints from
every incidence of that type while avoiding their spectator markings.  At the exceptional
\(AC\starv\) ribbon it must also contain a reserved neighborhood for the
longitude correction, called the \emph{exceptional-ribbon reserve} below.
The rounded model over this disk gives compatible local coordinates at both
ends.  The endpoint charts and extensions are chosen before an edge
representative; the subsequent boundary isotopy, collar extension, and
smoothing place that representative in the prescribed relative class.

\subsection{Incidence-labelled support and marking footprints}

Let
\begin{equation}
 \mathcal I_{10}=\{(e,u):e\in E_5,\ u\text{ is an endpoint of }e\}.
 \label{eq:ten-endpoint-incidences}
\end{equation}
The incidence label is retained even if two atlases later have the same
underlying value.  For each \((e,u)\in\mathcal I_{10}\), distinguish the
following three objects.

\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.6em]
\item The \emph{named native carrier}
\(\mathcal S_{e,u}^{\mathrm{nat}}\): the mover meridian tube, the slide
band, the carrier longitude and push-off, the listed smoothing boxes, and
the direct-dual ribbons belonging to that typed local slide.  For the two
\(AC\starv\) incidences it also contains the complete exceptional-ribbon
reserve and its product sweep.

\item The compact \emph{active base footprint}
\(G_{e,u}^{\mathrm{mc}}\subset\partial K_u\), prescribed by the endpoint
role of the later transported named carrier.

\item The \emph{actual spectator-marking footprint}
\(\mathfrak M_{e,u}^{\mathrm{sp}}\subset\partial K_u\), including its
complementary disk, branch, full collar, ribbon, spoke, pairing,
eight-letter boundary word, detector, and protected-annulus footprint.
\end{enumerate}

The first object is a native three-dimensional set and is not yet a
subset of a realized \(c_u\)-chart.  It is also not asserted to be the
full support of any eventual representative.  The latter two are compact
subsets of the same concrete boundary sphere, so their separation is
well typed.  Pull them back before choosing a model footprint:
\begin{equation}
 \overline G_{e,u}^{\mathrm{mc}}=b_u^{-1}(G_{e,u}^{\mathrm{mc}}),
 \qquad
 \overline{\mathfrak M}_{e,u}^{\mathrm{sp}}
 =b_u^{-1}(\mathfrak M_{e,u}^{\mathrm{sp}})\subset S.
\label{eq:pulled-back-incidence-footprints}
\end{equation}

There is one deliberate exposition-order exception.  The
exceptional-ribbon reserve is a pre-edge choice: its row-typed forbidden sets,
positive clearances, swept strip, and the exceptional-ribbon reserve disk
\(A_{jk}^{\mathrm{ear}}\) are constructed using only the fixed vertex maps
and native carrier data.  The coordinate construction is printed at the
start of \cref{sec:naturalization}, where the exceptional ribbon is used,
but it is logically prior to the common-disk choice below.  In particular,
that construction does not consume an endpoint chart-and-marking system, an edge
representative, or the disk \(A_{jk}\).

The support scales belong to the same pre-edge choice.  Let
\(d_{\mathrm{ret}}>0\) be the minimum of the finitely many retained
positive product-germ depths.  The germs and global collars were frozen
with depth beyond \(3h\); after restricting them to one common depth,
choose \(d_{\mathrm{prod}}\) with \(h<d_{\mathrm{prod}}<2h\).  Once the
positive reserve clearances have been formed, make the simultaneous final
pre-edge scale choice in \eqref{eq:ear-clearance-scales}.  The resulting
values satisfy
\begin{equation}
 3c_P<n_0<n_1<h_0<h<d_{\mathrm{prod}}<2h<3h
 <\min\{b_{\mathrm{col}},d_{\mathrm{germ}},d_{\mathrm{ret}}\}.
 \label{eq:exceptional-depth-chain}
\end{equation}
Thus every scale used by the coordinate construction at the start of
\cref{sec:naturalization} is fixed before the three common disks.  All
earlier occurrences of these widths, including \(u_0=c_P/2\), mean their
final restricted values; no vertex witness is altered after it is declared
final.

\begin{lemma}[Three common pair-type disks]
\label{lem:three-common-footprint-disks}
There are smooth rounded disks
\(A_{ij},A_{ik},A_{jk}\Subset\mathsf W\), and a smaller closed rounded
disk \(A_{jk}^{\mathrm{ear}}\), such that
\begin{equation}
\begin{gathered}
 A_{jk}^{\mathrm{ear}}\Subset\Int A_{jk},\\
 \bigcup_{(e,u)\in\mathcal I_{pq}}
  \overline G_{e,u}^{\mathrm{mc}}
 \Subset\Int A_{pq}
 \Subset
 \mathsf W\setminus
 \bigcup_{(e,u)\in\mathcal I_{pq}}
  \overline{\mathfrak M}_{e,u}^{\mathrm{sp}},
 \qquad pq\in\{ij,ik,jk\},
\end{gathered}
\label{eq:common-footprint-containments}
\end{equation}
where \(\mathcal I_{pq}\) consists of the incidences having model pair
\((p,q)\).  The reserve disk contains, with margin, both
\(AC\starv\) exceptional reserves.
\end{lemma}

\begin{proof}
For the \(j,k\) pair, the exceptional reserve is enlarged without rechoice.

For a fixed pair \((p,q)\), take the finite union of the complete active
branch subtrees and the terminal portions of their spokes.  Join its two
active components by an arc in the annular work collar.  Use respectively
the gaps between the \(i,j\) boundary words, the cyclic wrap between the
\(k,i\) words, and the gap between the \(j,k\) words.  The connector
misses the complete spectator branch.  The resulting spine is a tree,
so a sufficiently small rounded regular neighborhood is a disk.

For the \(j,k\) pair, begin with the already chosen exceptional reserve
tree and its rounded disk \(A_{jk}^{\mathrm{ear}}\), then attach the
remaining finitely many prescribed subtrees by tree arcs; no cycle is
introduced.  The pre-edge participant/forbidden construction displayed in
\cref{tab:exceptional-ear-participants,eq:ear-boundary-clearance} and the
margin \eqref{eq:ear-model-disk-construction} make the finite active union
disjoint from the finite union of the actual spectator markings.  Enlarging
the tree neighborhood, rather than rechoosing the reserve disk, gives
\(A_{jk}^{\mathrm{ear}}\Subset\Int A_{jk}\).
Normality of the surface and compactness then give the two strict
containments in \eqref{eq:common-footprint-containments} and a positive
margin.  The choices for the three pair types are independent; the disks
are not required to be mutually disjoint.
\end{proof}

For an incidence, put \(A(e)=A_{pq}\) according to its model pair and
\begin{equation}
 A_{e,u}=b_u(A(e)).
 \label{eq:physical-incidence-disk}
\end{equation}
The full role table is
\begin{equation}
\begin{array}{c|c|c|c|c}
\text{incidence}&A(e)&\text{mover/carrier}&\text{spectator}
 &\text{exceptional-ribbon reserve}\\
\hline
(0B,0)&A_{jk}&j_0,k_0&i_0&--\\
(0B,B)&A_{jk}&J,k_0&i_0&--\\
(B\starv,B)&A_{ij}&i_0,J&k_0&--\\
(B\starv,\starv)&A_{ij}&I_\star,J&k_0&--\\
(0A,0)&A_{ij}&i_0,j_0&k_0&--\\
(0A,A)&A_{ij}&I_A,j_0&k_0&--\\
(AAC,A)&A_{ik}&I_A,k_0&j_0&--\\
(AAC,AC)&A_{ik}&I_\star,k_0&j_0&--\\
(AC\starv,AC)&A_{jk}&j_0,k_0&I_\star&inside\\
(AC\starv,\starv)&A_{jk}&J,k_0&I_\star&inside.
\end{array}
\label{tab:ten-endpoint-roles}
\end{equation}
% Internal search aliases retained for repository history:
% 0B@0, 0B@B, Bstar@B, Bstar@star, 0A@0, 0A@A,
% AAC@A, AAC@AC, ACstar@AC, ACstar@star.
Every row separately satisfies
\begin{equation}
 \overline G_{e,u}^{\mathrm{mc}}\Subset\Int A(e),\qquad
 G_{e,u}^{\mathrm{mc}}\Subset
 \Int_{\partial K_u}A_{e,u},\qquad
 \operatorname{dist}(A_{e,u},\mathfrak M_{e,u}^{\mathrm{sp}})>0.
 \label{eq:ten-own-incidence-clearances}
\end{equation}
These are own-incidence statements realized by three common finite-union
choices.  They do not claim that \(A_{e,u}\) avoids spectator markings
belonging to unrelated pair types.

Retain the source working domain
\begin{equation}
 D^{\mathrm{work}}
 =\mathsf W\times[0,\epsilon_{\mathrm{work}}),
 \qquad 0<\epsilon_{\mathrm{work}}<c_P<h_0.
 \label{eq:source-working-domain}
\end{equation}
This width is part of the pre-edge data.  It is not a later comparison,
pairing, or finite-compatibility depth.

\begin{lemma}[Exceptional-ribbon reserve clearance]
\label{lem:exceptional-ear-clearance}
At \(u=AC,\starv\), the full exceptional
\(AC\starv\) longitude-correction sweep lies in the rounded endpoint-specific
local ball based on \(A_{jk}\) and misses its side and cap.
\end{lemma}

\begin{proof}
The surface margin separates the sweep from the local ball's side, and
the product-depth bound separates it from the cap.  Both bounds use the
same vertex collar.  This containment is established before an edge
representative is selected; it does not construct the corrected row or
define a cross-endpoint edge map.

The direct vertex specialization gives, on the reserve disk,
\begin{equation}
 b_u^\partial|_{A_{jk}^{\mathrm{ear}}}
 =b_u|_{A_{jk}^{\mathrm{ear}}}.
 \label{eq:ear-vertex-binding}
\end{equation}
The already fixed collar \(c_u\) supplies the common product coordinate
there through depth \(2h\); no second ``vertex'' collar is introduced.
Recall the pre-edge scales \(n_0,n_1,d_{\mathrm{prod}}\) and
\(d_{\mathrm{ret}}\) fixed in \eqref{eq:exceptional-depth-chain}.
The closed sweep has base in
\(b_u(A_{jk}^{\mathrm{ear}})\) and depth at most \(n_1\).
The surface margin
\(b_u(A_{jk}^{\mathrm{ear}})\Subset\Int b_u(A_{jk})\), the common product
coordinate \eqref{eq:ear-vertex-binding}, and \(n_1<h<2h\) keep it away
from both the side over \(\partial A_{jk}\) and the cap at depth \(2h\).

The boundary and ambient separations used here are the finite positive
minima \eqref{eq:ear-boundary-clearance} and
\eqref{eq:ear-ambient-clearance}; the actual side/cap identification is
\eqref{eq:ear-physical-side-and-cap}.
\end{proof}

The three atlas layers now have separate jobs.  The common pair-type disks
provide one base region for all incidences with the same local pair; the
rounded local model turns that region into a common protected three-ball; and
the ten endpoint-native systems retain which edge endpoint is being described.
The first two layers make comparison possible, but they do not select an edge
map.  The endpoint-native layer is therefore the last chart datum before the
relative extension theorem, not a hidden transport rule between vertices.

\subsection{The common rounded local model}

For each edge form, in the abstract collared ball,
\begin{equation}
 K_{e,\mathrm{mod}}^{\mathrm{loc}}
 =\operatorname{Round}\bigl(A(e)\times[0,2h]\bigr),
 \label{eq:rounded-local-model}
\end{equation}
using one rounding profile at both endpoints.  Its internal interface is
\begin{equation}
 E_{e,\mathrm{mod}}
 =\operatorname{Round}\bigl(
 A(e)\times\{2h\}\cup\partial A(e)\times[0,2h]\bigr).
 \label{eq:edge-local-interface}
\end{equation}
This disk is the edge-local interface \(E_e\); it is not the global
exterior disk \(E\).  The common rounding fixes a signed bicollar
\begin{equation}
 c_{e,\mathrm{mod}}:D^2\times(-h_0,h_0)
 \longrightarrow B^3_{\mathrm{mod}},
 \label{eq:common-signed-interface-collar}
\end{equation}
negative on the local side and positive on the spectator side.

Collapse \(E_e\) to the central fat vertex and retain the two active
branches.  For the model pair \((p,q)\) the resulting local fat tree is
\begin{equation}
 E_e\xrightarrow{s_p}p^-\xrightarrow{c_p}p^+,\qquad
 E_e\xrightarrow{s_q}q^-\xrightarrow{c_q}q^+.
 \label{eq:local-two-branch-tree}
\end{equation}
Give \(E_e,p^-,q^-\) four sectors and \(p^+,q^+\) two sectors.  Its
regular neighborhood is a disk, and the complement in the local boundary
sphere is one disk \(Z_e^{\mathrm{loc}}\).  With
\begin{equation}
 B_r=f_{E_e,r}^{-1}r_{s_r}f_{r^-,1}^{-1}r_{c_r}
 f_{r^+}^{-1}l_{c_r}^{-1}f_{r^-,0}^{-1}l_{s_r}^{-1},
 \label{eq:eight-letter-branch-word}
\end{equation}
the oriented complementary boundary is \(B_pB_q\).  For \(A_{ik}\), the
connector crosses the cyclic wrap gap, so this word is read from the
start of \(B_i\); \(B_kB_i\) is the same cyclic word after an
eight-letter rotation.

Relabelling the standard two-site cellulation by
\begin{equation}
 E_\gamma\mapsto E_e,\qquad
 1^\pm\mapsto p^\pm,\qquad
 2^\pm\mapsto q^\pm
 \label{eq:two-site-cell-relabeling}
\end{equation}
maps every cell and cyclic boundary word, not merely the cell counts.
The independent cell count is
\begin{equation}
\begin{aligned}
 V_{\mathrm{loc}}&=2(4+4+2+4+2)=32,\\
 E_{\mathrm{loc}}&=3(4+4+2+4+2)+2\cdot4=56,\\
 F_{\mathrm{loc}}&=5+(4+4+2+4+2)+4+1=26.
\end{aligned}
\label{eq:local-model-census}
\end{equation}
Choose a positive chart
\begin{equation}
 \zeta_e^{\mathrm{loc}}:D^2\longrightarrow Z_e^{\mathrm{loc}}
 \label{eq:local-complementary-disk-chart}
\end{equation}
whose full outer annulus is radial and agrees with all sixteen indexed
edge parameters.  It is common to both endpoints and is chosen before
their endpoint-specific charts.

\subsection{The common spectator model and signed cover}

Let \(L_{e,\mathrm{mod}}^{\mathrm{sp}}\) be the closure of the complement
of \(K_{e,\mathrm{mod}}^{\mathrm{loc}}\) in the model ball.  Its protected
fat graph has vertex disks
\begin{equation}
 E,\quad E_e,\quad s^-,\quad s^+,
 \label{eq:spectator-fat-vertices}
\end{equation}
and edges
\begin{equation}
 \tau_p,\tau_q:E\to E_e,\qquad
 s_s:E\to s^-,\qquad c_s:s^-\to s^+.
 \label{eq:spectator-fat-edges}
\end{equation}
At \(E\) use the inherited rotation \((i,j,k)\), replacing each active
spoke by its continuation \(\tau_r\); at \(E_e\) use
\((\tau_p,\tau_q)\); at \(s^-\) use \((s_s,c_s)\); and at \(s^+\) use
the one-element rotation.  If \(\alpha_{\mathrm{he}}\) exchanges the two
half-edges of every edge and \(\sigma_{\mathrm{rot}}\) is this rotation,
then the boundary permutation
\(\beta_{\mathrm{bd}}=\sigma_{\mathrm{rot}}\alpha_{\mathrm{he}}\) has
the following two orbits:
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{array}{c|l|l}
e&\text{six-half-edge orbit}&\text{two-half-edge orbit}\\
\hline
0B,AC\starv&
\bigl((c_i,i^+),(s_i,i^-),(\tau_j,E),(\tau_k,E_e),(s_i,E),(c_i,i^-)\bigr)&
\bigl((\tau_j,E_e),(\tau_k,E)\bigr)\\
B\starv,0A&
\bigl((c_k,k^+),(s_k,k^-),(\tau_i,E),(\tau_j,E_e),(s_k,E),(c_k,k^-)\bigr)&
\bigl((\tau_i,E_e),(\tau_j,E)\bigr)\\
AAC&
\bigl((c_j,j^+),(s_j,j^-),(\tau_k,E),(\tau_i,E_e),(s_j,E),(c_j,j^-)\bigr)&
\bigl((\tau_i,E),(\tau_k,E_e)\bigr).
\end{array}
\label{tab:spectator-boundary-orbits}
\end{equation}
\endgroup
% Internal @-notation aliases for the two boundary orbits remain recorded in
% evidence/publication_normalization/P2_PUBLIC_INCIDENCE_ALIAS_CROSSWALK.tsv.
Thus the regular neighborhood \(P_e^{\mathrm{sp}}\) of the rank-one fat
graph is an annulus and its complement consists of exactly two disks
\[
 Z_e^{\mathrm{sp},+},\qquad Z_e^{\mathrm{sp},-}.
\]
Their signs are fixed by the two sides of the oriented global word
\(B_iB_jB_k\) and are never exchanged at an endpoint.  Expanding the
half-edge intervals gives the check
\begin{equation}
\begin{aligned}
V_{\mathrm{sp}}&=2(6+4+4+2)=32,\\
E_{\mathrm{sp}}&=3(6+4+4+2)+2\cdot4=56,\\
F_{\mathrm{sp}}&=4+(6+4+4+2)+4+2=26.
\end{aligned}
\label{eq:spectator-model-census}
\end{equation}
At this stage the two labels and their full radial annular germs are
fixed, while the inner disk fills remain available for the relative
band choice in \cref{sec:relative-extensions}.  This is essential at the
polar centers: a boundary-circle agreement alone does not determine a
smooth positive disk chart.

At an endpoint \(u\), bind the corresponding endpoint-specific halves by
\begin{equation}
 K_{e,u}^{\mathrm{loc}}
 :=\operatorname{Round}\bigl(c_u(A_{e,u}\times[0,2h])\bigr),
 \qquad
 L_{e,u}^{\mathrm{sp}}
 :=\overline{K_u\setminus K_{e,u}^{\mathrm{loc}}}.
 \label{eq:physical-local-spectator-balls}
\end{equation}
They meet exactly in the rounded realized copy of \(E_{e,\mathrm{mod}}\).

The common rounding also yields an endpoint-independent smooth separator
\begin{equation}
 \rho_e:D^{\mathrm{work}}\longrightarrow\R
 \label{eq:signed-rounded-separator}
\end{equation}
which is negative on the local side, zero exactly on the rounded
interface, and positive on the spectator side.  It is the signed normal
coordinate in \eqref{eq:common-signed-interface-collar} and is extended
by negative and positive constants of absolute value at least \(h_0\)
away from that collar.  Define the relatively closed halves
\begin{equation}
\mathcal D_{e,\mathrm{loc}}^{\mathrm{work}}=\{\rho_e\leq0\},\qquad
\mathcal D_{e,\mathrm{sp}}^{\mathrm{work}}=\{\rho_e\geq0\}.
\label{eq:closed-signed-halves}
\end{equation}
Then
\begin{equation}
D^{\mathrm{work}}
=\mathcal D_{e,\mathrm{loc}}^{\mathrm{work}}
 \cup\mathcal D_{e,\mathrm{sp}}^{\mathrm{work}},\qquad
\mathcal D_{e,\mathrm{loc}}^{\mathrm{work}}
 \cap\mathcal D_{e,\mathrm{sp}}^{\mathrm{work}}
=\rho_e^{-1}(0),
\label{eq:exact-signed-cover}
\end{equation}
and, at either endpoint,
\begin{equation}
 q_u^P(\mathcal D_{e,\mathrm{loc}}^{\mathrm{work}})
 \subset K_{e,u}^{\mathrm{loc}},\qquad
 q_u^P(\mathcal D_{e,\mathrm{sp}}^{\mathrm{work}})
 \subset L_{e,u}^{\mathrm{sp}}.
 \label{eq:physical-signed-half-containment}
\end{equation}
For a fixed \(0<\delta_e<h_0\), only the chart extensions have the open
domains
\begin{equation}
 \mathcal O_{e,\mathrm{loc}}=\{\rho_e<\delta_e\},\qquad
 \mathcal O_{e,\mathrm{sp}}=\{\rho_e>-\delta_e\}.
 \label{eq:open-signed-chart-domains}
\end{equation}
The closed halves in \eqref{eq:closed-signed-halves} are not silently
replaced by these larger open sets.

\subsection{Ten endpoint-native local chart systems}

For \(e:v\to w\), let \(B_{e,u}^{\mathrm{LS}}\) be the endpoint ball
furnished by \cref{thm:positive-two-site-input} after the typed
substitution in \cref{tab:five-source-edge-roles}.  Its indexed boundary
cellulation is the one relabelled in
\eqref{eq:two-site-cell-relabeling}.  The cellwise product charts and the
positive polar fill on its unique complementary disk give, independently
at the two endpoints,
\begin{equation}
 \widehat h_{e,u}:
 \partial K_{e,\mathrm{mod}}^{\mathrm{loc}}
 \overset{\cong}{\longrightarrow}
 \partial B_{e,u}^{\mathrm{LS}},
 \qquad (e,u)\in\mathcal I_{10}.
 \label{eq:ten-native-boundary-atlases}
\end{equation}
Every indexed face, ribbon, interface germ, and complete complementary
disk is included.  There is no source-to-target transition in the
definition of either endpoint chart-and-marking system.

Independently, push the rounded local model through the already fixed
vertex chart:
\begin{equation}
 G_{e,u}^{\mathrm{loc}}(x,t)=c_u(b_u(x),t)
 \quad\text{on }\operatorname{Round}(A(e)\times[0,2h]),
 \qquad
 g_{e,u}^{\mathrm{loc}}
 =G_{e,u}^{\mathrm{loc}}|_{\partial K_{e,\mathrm{mod}}^{\mathrm{loc}}}.
 \label{eq:ten-physical-local-atlases}
\end{equation}
The common rounding makes \(G_{e,u}^{\mathrm{loc}}\) an
orientation-preserving ball diffeomorphism onto
\(K_{e,u}^{\mathrm{loc}}\).  It is constructed from \(b_u,c_u\), not
from a desired edge equation.

Before any ball extension, choose for each edge one native collar width
and one compression
\begin{equation}
\ell_e>0,\qquad
\lambda_e:[0,h_0)\longrightarrow[0,\ell_e),\quad
\lambda_e(0)=0,\quad\lambda_e'(t)>0,\quad
\lambda_e(t)=t\text{ near }0,
\label{eq:common-endpoint-compression}
\end{equation}
with
\(\lambda_e([0,\epsilon_{\mathrm{work}}])\Subset[0,\ell_e)\).
The same \((\ell_e,\lambda_e)\) is used at both endpoints.  The actual
endpoint-only boundary identification is
\begin{equation}
 \widehat a_{e,u}^{\mathrm{loc}}
 =g_{e,u}^{\mathrm{loc}}(\widehat h_{e,u})^{-1}:
 \partial B_{e,u}^{\mathrm{LS}}
 \longrightarrow\partial K_{e,u}^{\mathrm{loc}}.
 \label{eq:endpoint-only-boundary-identification}
\end{equation}
In full disk charts it is the coordinate identity on the protected
region, the complete complementary disk, and their full annular overlap.

There is one exceptional endpoint decoration.  At the \(AC\starv\)
source, the native direct rows contain \(L_{ji},K_{ki}\), so the raw
carrier longitude is
\begin{equation}
 \widetilde K
 =K_{ki}\natural_{\beta_{AC\starv}^{\vee}}(-L_{ji})^+.
 \label{eq:raw-exceptional-longitude}
\end{equation}
At the target the directly constructed terminal row already contains
\(K_{kj}\).  The product-normal ear cancellation carries
\(\widetilde K\) to \(K_{kj}\), relative to its common tail and all
other marking germs.  By \cref{lem:exceptional-ear-clearance}, its whole
sweep stays in the target local ball.  Use the terminal time of this
isotopy only to decorate the target component of
\(\widehat a_{AC\starv,\starv}^{\mathrm{loc}}\).  It neither constructs
\(K_{kj}\) nor defines a cross-endpoint edge map, and no decoration is
made at the source.

\begin{lemma}[Relative local-ball extension]
\label{lem:relative-local-ball-extension}
For every incidence there is an orientation-preserving diffeomorphism
\begin{equation}
 \widehat\Theta_{e,u}:B_{e,u}^{\mathrm{LS}}
 \overset{\cong}{\longrightarrow}K_{e,u}^{\mathrm{loc}}
 \label{eq:ten-local-ball-extensions}
\end{equation}
extending \eqref{eq:endpoint-only-boundary-identification} and satisfying
\begin{equation}
 \widehat\Theta_{e,u}
 \bigl(\widehat h_{e,u}(x),\lambda_e(t)\bigr)
 =G_{e,u}^{\mathrm{loc}}(x,t)
 \label{eq:local-ball-outer-collar-formula}
\end{equation}
on the full prescribed outer collar.  On the signed internal interface
it is the coordinate identity, with all jets.
\end{lemma}

\begin{proof}
The boundary map is already a product map on mutually compatible open
collars of every protected face, the complete complementary disk, and
the signed internal interface.  Extend it by the displayed product
formula over a smaller boundary collar.  Removing that collar leaves two
smooth inner balls and an orientation-preserving sphere map that is
fixed on the induced protected disks.  Radial Alexander extension gives
a homeomorphism of the inner balls which is already the displayed smooth
product map on a full boundary collar.  The remaining step is a relative
smooth extension, and we record why the relative clause applies rather
than treating the Alexander formula as smooth at its cone point.

Double the two inner balls and the homeomorphism across that product
collar.  This gives a homeomorphism between smooth closed
three-manifolds which is already a diffeomorphism on a full open
two-sided neighborhood of the equator.  Let \(K\) be the equator together
with a closed thinner two-sided collar containing every preassigned
protected germ.  The classical relative homeomorphism-approximation theorem,
in the form stated by Pardon \cite[Theorem~4.6]{Pardon2020}, supplies a
diffeomorphism of the two doubles equal to the doubled homeomorphism on a
neighborhood of \(K\).

The equator separates each double into two connected components.  On its
fixed collar the approximating diffeomorphism is the side-preserving
product map, so the connected image of the selected source side lies in
the selected target side.  The same argument for the inverse gives the
reverse inclusion.  Restriction to the closures therefore gives the
required smooth inner-ball extension.  Its determinant is positive on
the unchanged collar and hence everywhere on the connected ball.

Gluing this extension to the original outer-collar formula produces
\(\widehat\Theta_{e,u}\); equality on an open product overlap gives
agreement of every derivative.  The exceptional target uses the
relative product isotopy above, whose support has already been proved to
miss the side and cap, as one of the protected germs held fixed by the
relative smoothing.
\end{proof}

Only after \(\widehat\Theta_{e,u}\) exists define the native shallow
embedding on the closed local half by
\begin{equation}
 \widehat q_{e,u}^{\mathrm{LS}}(x,t)
 =\bigl(\widehat h_{e,u}(x),\lambda_e(t)\bigr),
 \qquad
 (x,t)\in\mathcal D_{e,\mathrm{loc}}^{\mathrm{work}}.
 \label{eq:native-shallow-embedding}
\end{equation}
Because \(G_{e,u}^{\mathrm{loc}}=q_u^P\) on that half,
\eqref{eq:local-ball-outer-collar-formula} gives
\begin{equation}
 \boxed{
 \widehat\Theta_{e,u}^{-1}q_u^P
 =\widehat q_{e,u}^{\mathrm{LS}}
 \quad\text{on }\mathcal D_{e,\mathrm{loc}}^{\mathrm{work}}.}
 \label{eq:preselection-local-naturality}
\end{equation}
The ball extension therefore identifies the native shallow collar with the
already fixed vertex collar.  This equation follows from the extension;
it does not define either endpoint chart.

The realized image of the named native carrier is now well typed:
\begin{equation}
 \mathcal S_{e,u}^{\mathrm{phys}}
 :=\widehat\Theta_{e,u}(\mathcal S_{e,u}^{\mathrm{nat}})
 \subset c_u(A_{e,u}\times[0,h))
 \Subset K_{e,u}^{\mathrm{loc}}.
 \label{eq:transported-native-carrier}
\end{equation}
For the eight ordinary incidences it lies more sharply in
\(c_u(G_{e,u}^{\mathrm{mc}}\times[0,h_0])\); the two exceptional
incidences use \cref{lem:exceptional-ear-clearance}.  This is a statement
about the named carrier, not about arbitrary interior smoothing support
of a future representative.

Finally, and only after the endpoint data at both ends in
\eqref{eq:ten-local-ball-extensions}--\eqref{eq:preselection-local-naturality}
are in place, define the native boundary transition
\begin{equation}
 \widehat\phi_e^\partial
 =\widehat h_{e,w}(\widehat h_{e,v})^{-1}:
 \partial B_{e,v}^{\mathrm{LS}}
 \longrightarrow\partial B_{e,w}^{\mathrm{LS}}.
 \label{eq:post-atlas-boundary-transition}
\end{equation}
Equation \eqref{eq:post-atlas-boundary-transition}, the ten atlases, and
the deterministic extension recipe form an \emph{uninstantiated
compatible-extension schema}.  They do not select or name a cut
representative.

\begin{remark}[What remains deliberately unfrozen]
\label{rem:endpoint-atlas-boundary}
The final spectator ball maps and the theorem's ten atlases
\(\Xi^z_{e,u}\) are not the maps
\(\widehat\Theta_{e,u}\).  Their two complementary disk charts must first
be chosen relative to actual overlap bands and compatible inward collars;
that construction occurs in \cref{sec:relative-extensions}.  Only after
all ten final endpoint atlases have been frozen may the compatible-extension
schema select the five cut representatives.  This preserves both the
vertex-first quantifier order and the distinction between the local
interface \(E_e\) and the global interface \(E\).
\end{remark}

%% file: P2 copy/sections/07_naturalization.tex
\section{Compatible endpoint extensions and the exceptional-ribbon reserve}
\label{sec:naturalization}

Independent fillings of the two endpoint disks need not agree in the local
model.  The endpoint transition incorporates both fillings, and its relative
extension will transport the complete marking without requiring their gauges
to coincide.  The exceptional-ribbon reserve must also be fixed before that
transition is used to select an edge representative.

The vertex construction of \cref{sec:vertex-geometry} is complete before
the present section begins.  In particular, the five cut balls \(K_u\), the
maps \(q_u^P\), the vertex collars
\[
 z_u:D^2\times[0,u_0]\longrightarrow K_u,
\]
and the complete markings are already fixed.  For expository continuity,
the first subsection spells out the pre-edge exceptional-reserve choice
announced before \cref{lem:three-common-footprint-disks}.  Its logical inputs
are only these vertex data and the named native carrier; it precedes the
choice of \(A_{jk}\) and all endpoint chart-and-marking systems.  From the second subsection
onward, the common local models and ten incidence labels constructed in
\cref{sec:endpoint-atlases} are fixed, and nothing below alters them.

The reserve keeps the longitude correction inside the common local model.
The independent endpoint charts then determine the boundary transition and
its relative extension recipe.  Selection of the five representatives waits
until the ten spectator atlases of \cref{sec:relative-extensions} are fixed,
so both halves of every cut ball already have compatible interface germs.

\subsection{The exceptional \texorpdfstring{\(AC\star\)}{AC*} ribbon}

For an edge \(e:v\to w\), retain the named native carrier of
\cref{sec:endpoint-atlases} under the notation
\[
 \mathcal S_{e,u}^{\mathrm{LS,geom}}
 :=\mathcal S_{e,u}^{\mathrm{nat}}.
\]
It consists of the mover meridian tube, the slide band, the carrier
longitude and its push-off, the listed smoothing boxes, and the
direct-dual ribbons, with their prescribed product germs.  This notation
does not mean the support of an arbitrary interior smoothing of a
cut-ball representative.  At the two \(AC\star\) incidences it also
contains the complete source reserve or terminal raw-to-target sweep.

The terminal longitude is not defined by an edge map.  Before any edge
representative is chosen, the direct dual construction fixes
\[
 L_{ji}=\ell_j\natural_{\alpha^\vee}(-\ell_i)^+,\qquad
 K_{ki}=\ell_k\natural_{\beta_{ki}^\vee}(-\ell_i)^+,\qquad
 K_{kj}=\ell_k\natural_{\beta_{kj}^\vee}(-\ell_j)^+ .
\]
The raw \(AC\star\) update is
\begin{equation}
 \widetilde K
 =K_{ki}\natural_{\beta_{AC\star}^\vee}(-L_{ji})^+ .
 \label{eq:raw-sharp-longitude}
\end{equation}

The exceptional reserve is built inside the direct-dual track and then
enlarged, without rechoice, to the common disk \(A_{jk}\) in
\cref{lem:three-common-footprint-disks}.  Let
\(
 V_5=\{0,B,A,AC,\starv\}
\), and let \(\mathcal U_{\mathrm{DQ}}^{\mathrm{top}}\) be the frozen open
direct-dual longitude reserve containing the cancelling
\(i^{-1}i\)-track.  Before any edge, choose closed plumbing boxes
\begin{equation}
 R^{\mathrm{top}}\Subset\operatorname{int}R^{+,\mathrm{top}},
 \qquad
 \overline{R^{+,\mathrm{top}}}
 \Subset\mathcal U_{\mathrm{DQ}}^{\mathrm{top}}.
 \label{eq:ear-buffered-top-boxes}
\end{equation}
The larger box still misses every meridian disk and meridian-band germ.
Cutting therefore carries the boxes, without splitting them, to typed
patches
\begin{equation}
 R_v\Subset\operatorname{int}R_v^+\subset\partial K_v,
 \qquad v\in V_5.
 \label{eq:ear-buffered-row-boxes}
\end{equation}
Thus every avoidance assertion below is row-typed inside a single
\(\partial K_v\).  At the terminal row \(R_{\starv}\) is the rectangle
called \(R\) below; \(R_{\starv}^+\) is only its support buffer and does
not enlarge the moving ear or weaken literal equality off \(R\).

Remove the participating subribbons before forming a forbidden set.  The
row-typed participant union \(\mathfrak P_v^\partial\) is
\begin{equation}
\begin{array}{c|p{0.83\linewidth}}
 v&\(\mathfrak P_v^\partial\)\\ \hline
 0,A&\(\varnothing\),\\
 B&the designated \(K_{kj}\)-subribbon in \(R_B\),\\
 AC&the exact \(K_{ki}\)- and \((-L_{ji})^+\)-subribbons and the
  \(\beta_{AC\star}^\vee\) joining strip used by \eqref{eq:raw-sharp-longitude},\\
 \starv&the raw and terminal subribbons and their complete swept
  surface strip.
\end{array}
\label{tab:exceptional-ear-participants}
\end{equation}
These are alternatives in different cut spheres.  In particular, the
participating pieces of \(K_{ki}\) and \(L_{ji}\) at \(AC\) are allowed
to enter \(R_{AC}\); their common portions outside that box remain fixed.

For each row let \(\mathfrak F_v^\partial\) be the union of the following
closed boundary footprints after deleting \(\mathfrak P_v^\partial\):
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item the global \(E\)-footprint; the complete disk footprints of
\[
 i_0,j_0,k_0,j_\varepsilon,k_\varepsilon,k_{2\varepsilon},
 J,J^+,I_A,I_\star;
\]
the three meridian bands \(\alpha,\beta_0,\beta_1\); every smoothing box;
and all six signed face-collar footprints \(D_{r,v}^{\pm}\),
\(r\in\{i,j,k\}\);
\item every complete cut-dual ribbon not in
\(\mathfrak P_v^\partial\), so at \(\starv\) this includes the fixed
\(\ell_i\)- and \(L_{ji}\)-ribbons, while at \(AC\) it excludes precisely
the participating pieces in the raw word;
\item all fifteen auxiliary spoke ribbons, their attachment sectors on
global \(E\) and the signed faces, and their reserved ribbon tubes;
\item all five detector germs with both framing vectors, every two-sided
signed-face pairing footprint, and every protected complementary-disk
annulus;
\item the global \(E\)-bicollar footprint and every nonparticipating
interface-side reserve among
\[
\begin{gathered}
 E_{0B,0},E_{0B,B},E_{B\starv,B},E_{B\starv,\starv},
 E_{0A,0},E_{0A,A},\\
 E_{AAC,A},E_{AAC,AC},E_{AC\starv,AC},E_{AC\starv,\starv}.
\end{gathered}
\]
At this stage these are only boundary or side-reserve roles: no future
local-base interior, depth cap, or endpoint witness is being imported.
\end{enumerate}

For each nonempty participant row choose a closed rounded reserve
\begin{equation}
 \mathcal S_{\mathrm{res},v}^\partial
 \Subset\operatorname{int}R_v^+
 \label{eq:ear-row-surface-reserves}
\end{equation}
containing exactly the participating source strips at \(AC\), the
designated strip at \(B\), and at \(\starv\) both endpoint strips, all
intermediate strips, and the common tails.  The common tails may meet
\(\partial R_v\), but the whole reserve lies compactly in \(R_v^+\).
The routing is chosen jointly inside the open direct-dual reserve so these
sets miss \(\mathfrak F_v^\partial\).  Fixed boundary metrics and the
finite number of rows give the typed clearance
\begin{equation}
 \delta_\partial
 =\min_{\mathcal S_{\mathrm{res},v}^\partial\ne\varnothing}
 \operatorname{dist}_{\partial K_v}
 \bigl(\mathcal S_{\mathrm{res},v}^\partial,
       \mathfrak F_v^\partial\bigr)>0.
 \label{eq:ear-boundary-clearance}
\end{equation}
Both arguments of each distance lie in the same boundary sphere.

Use the retained depth \(d_{\mathrm{prod}}\) from
\eqref{eq:exceptional-depth-chain}, which lies below every relevant
positive product-germ depth.  In the terminal cut ball set
\begin{equation}
 \widehat{\mathcal S}_{\mathrm{res}}
 =c_{\starv}\bigl(
   \mathcal S_{\mathrm{res},\starv}^\partial
   \times[0,d_{\mathrm{prod}}]\bigr),
 \label{eq:ear-lifted-terminal-reserve}
\end{equation}
and let \(\widehat{\mathfrak F}_{\starv}^+\) be the finite union of the
closed depth-\(d_{\mathrm{prod}}\) positive inward halves of all
nonparticipating terminal germs in (F1)--(F5).  Product separation and
\eqref{eq:ear-boundary-clearance} give
\begin{equation}
 \delta_{\mathrm{amb}}
 =\operatorname{dist}_{K_{\starv}}
 \bigl(\widehat{\mathcal S}_{\mathrm{res}},
       \widehat{\mathfrak F}_{\starv}^+\bigr)>0.
 \label{eq:ear-ambient-clearance}
\end{equation}
The negative halves of the two-sided pairings stay in their local doubles;
their boundary traces occur in \(\mathfrak F_{\starv}^\partial\), while
their realized positive halves occur in
\(\widehat{\mathfrak F}_{\starv}^+\).  Thus no negative germ is placed
illegally inside \(K_{\starv}\).

Now make the simultaneous final pre-edge scale choice announced before
\cref{lem:three-common-footprint-disks}.  First choose the coordinate width
\(a\) and the moving surface-ribbon radii inside the open reserve so that
the ensuing compact clearances remain positive.  Then choose the final
restrictions of \(h_0,n_0,n_1,c_P\), together with the subordinate
\(\epsilon_{\mathrm{work}},u_0,\delta_{\mathrm{rig}}\), the restricted
source pairing depth \(\eps_{\mathrm{pair}}^{\mathrm{src}}\), and
\(\epsilon_c\), so that
\begin{equation}
 \begin{gathered}
  3c_P<n_0<n_1<h_0,\qquad u_0=c_P/2,\qquad
  0<\epsilon_c<\eps_{\mathrm{pair}}^{\mathrm{src}}
  <\delta_{\mathrm{rig}}<\epsilon_{\mathrm{work}}<c_P,\\
  20h_0<\min\{\delta_\partial,\delta_{\mathrm{amb}},d_{\mathrm{prod}}\},\\
  \text{every moving surface-ribbon radius is less than }
  \delta_\partial/20.
 \end{gathered}
 \label{eq:ear-clearance-scales}
\end{equation}
The open reserve permits \(a\) to be chosen sufficiently small that these
nested inequalities are compatible with \(c_P\ll a\ll h_0\).  This is one
initial finite choice, made before the common disks and endpoint chart-and-marking systems;
it is not a later change to the already fixed vertex data.  It preserves
\eqref{eq:vertex-depth-hierarchy} and
\eqref{eq:exceptional-depth-chain}.

For completeness, let \(N_{\mathrm{sweep}}^\partial\) denote the compact
terminal surface strip swept by the explicit family \(\rho_t\) below,
including its common tails.  The simultaneous direct-dual choice puts
\[
 b_{AC}^{-1}(\mathcal S_{\mathrm{res},AC}^\partial)
 \quad\text{and}\quad
 b_{\starv}^{-1}(N_{\mathrm{sweep}}^\partial)
\]
in the same protected \(j/k\)-arm of \(\mathsf W\).  Choose the truncated
\(j\)- and \(k\)-branch trees, their spokes stopped before global \(E\),
and a protected connector through both compact sets while avoiding the
\(i\)-branch.  The choices are made jointly so that, after retracting the
ribbon reserves to their core tracks, the resulting spine is a tree and
the unretracted union has a disk regular neighborhood.  A slightly enlarged
closed rounded such neighborhood is a disk
\begin{equation}
 A_{jk}^{\mathrm{ear}}\Subset\mathsf W,
 \qquad
 b_{AC}^{-1}(\mathcal S_{\mathrm{res},AC}^\partial)
 \cup b_{\starv}^{-1}(N_{\mathrm{sweep}}^\partial)
 \Subset\operatorname{int}A_{jk}^{\mathrm{ear}}.
 \label{eq:ear-model-disk-construction}
\end{equation}
This construction uses only the common pre-edge surface and the already
fixed maps \(b_{AC},b_{\starv}\).  Put
\begin{equation}
\begin{aligned}
 A_{jk,v}^{\mathrm{ear}}&=b_v(A_{jk}^{\mathrm{ear}}),\\
 \widehat{\mathcal S}_{AC}^{\mathrm{ear}}
 &=c_{AC}\bigl(
   \mathcal S_{\mathrm{res},AC}^\partial\times[0,n_1]\bigr),\\
 E_{AC\starv,v}^{\mathrm{ear}}
 &=c_v(A_{jk,v}^{\mathrm{ear}}\times\{2h\})
   \cup c_v(\partial A_{jk,v}^{\mathrm{ear}}\times[0,2h]),
 \qquad v\in\{AC,\starv\}.
\end{aligned}
\label{eq:ear-physical-side-and-cap}
\end{equation}
Include \(\partial A_{jk,v}^{\mathrm{ear}}\) in the corresponding
interface-side forbidden footprint in (F5), and include
\[
 c_{\starv}(\partial A_{jk,\starv}^{\mathrm{ear}}
            \times[0,d_{\mathrm{prod}}])
 \subset\widehat{\mathfrak F}_{\starv}^+.
\]
Take the minima in \eqref{eq:ear-boundary-clearance} and
\eqref{eq:ear-ambient-clearance} after these additions.  The compact margin
in \eqref{eq:ear-model-disk-construction} keeps both endpoint reserves away
from these sides, and \(n_1<h<d_{\mathrm{prod}}<2h\) keeps the moving
support away from the caps.  After this pre-edge disk is fixed,
\cref{lem:three-common-footprint-disks,lem:exceptional-ear-clearance}
enlarge it to the actual endpoint base and bind it to the endpoint-specific local
ball by
\[
 A_{jk}^{\mathrm{ear}}\Subset\operatorname{int}A_{jk},
 \qquad b_v^\partial|_{A_{jk}^{\mathrm{ear}}}
 =b_v|_{A_{jk}^{\mathrm{ear}}}
\]
and the already fixed collar \(c_v\) supplies the common product coordinate
through depth \(2h\).  Thus the surface reserve and its inward sweep lie in
the same endpoint-specific local ball.

\begin{lemma}[Exceptional-ribbon reserve and isotopy]
\label{lem:exceptional-ear}
The fixed direct-dual choices come with the closed rounded disk
\(A_{jk}^{\mathrm{ear}}\) of
\cref{lem:three-common-footprint-disks} and admit an ambient isotopy
\(\widehat H_t\) such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item
 \(A_{jk}^{\mathrm{ear}}\Subset\Int A_{jk}\), and the source and terminal
 ribbon sweeps have compact base projection in
 \(A_{jk}^{\mathrm{ear}}\);
\item
 \(\widetilde K\) and \(K_{kj}\), including their parameterized ribbon and
 inward-normal germs, agree literally outside one closed rectangle \(R\);
\item
 on the whole protected ribbon germ,
 \begin{equation}
  \widehat H_t\widehat\rho_0(r,s,n)
  =\widehat\rho_t(r,s,n),\qquad
  |r|\le r_1,\quad 0\le n\le n_0 ,
  \label{eq:sharp-full-germ}
 \end{equation}
 so the longitudinal parameter \(s\), surface-normal parameter \(r\), and
 inward-normal parameter \(n\) retain their meanings throughout;
\item
 \(\widehat H_1\widehat\rho_0=\widehat\rho_{kj}\), its support is contained
 at depth \(<n_1<h_0<h\), and it misses the side and cap of the actual
 \(AC\star\) local ball as well as every nonparticipating protected germ.
\end{enumerate}
The target \(K_{kj}\) is fixed before \(\widehat H_t\); the arrow is from
the raw ribbon to that pre-existing target ribbon, never conversely.
\end{lemma}

\paragraph{Bigon interpolation in the reserved disk.}
The raw and terminal ribbons have common tails, so the discrepancy is
localized to one empty bigon in the reserved disk.  An endpoint-flat
interpolation of that bigon lifts through the fixed collar to an ambient
flow; the depth cutoff preserves the full ribbon germ, while the clearance
inequalities keep the motion away from the side, cap, and nonparticipating
data.  The final endpoint binding therefore changes only the exceptional
raw-ribbon component.

\begin{proof}
\emph{A boundary ribbon isotopy.}
The oriented traversal of \eqref{eq:raw-sharp-longitude} is
\[
 \ell_k\longrightarrow(-\ell_i)^+
 \longrightarrow(\ell_i)^+\longrightarrow(-\ell_j)^+ .
\]
The two middle tracks are adjacent and oppositely oriented.  Route the raw
and terminal alternatives on the same \(\ell_k\)-tail and
\((-\ell_j)^+\)-tail, and place the intervening empty bigon in a rectangle
\[
 R=[-2,2]_x\times[7a/2,11a/2]_u.
\]
With the endpoint-flat function
\[
 \psi(s)=
 \begin{cases}
 \exp\!\left(1-\dfrac1{1-s^2}\right),& |s|<1,\\
 0,& |s|\ge1,
 \end{cases}
\]
the middle arcs
\[
 \gamma_t(s)=
 \left(-1+2(1-t)\psi(s),\,\frac{9a}{2}+\frac a2s\right),
 \qquad -1\le s\le1,
\]
are embedded, agree to every order at their endpoints, and interpolate
from the reserve arc to the straight terminal arc.  Thickening them by
\[
 \rho_t(r,s)=
 \left(-1+2(1-t)\psi(s)+r,\,\frac{9a}{2}+\frac a2s\right)
\]
gives orientation-preserving ribbon charts because
\[
 \det\frac{\partial(x,u)}{\partial(r,s)}=\frac a2>0.
\]
More precisely, if \(T_{\mathrm{tail}}^\partial\) is the union of the two
common closed tail strips, then
\begin{equation}
 N_{\mathrm{sweep}}^\partial
 =T_{\mathrm{tail}}^\partial
  \cup\bigcup_{0\le t\le1}
   \rho_t([-r_1,r_1]\times[-1,1])
 \Subset\mathcal S_{\mathrm{res},\starv}^\partial.
 \label{eq:exact-ear-surface-sweep}
\end{equation}
It is compact, and \eqref{eq:ear-boundary-clearance} separates it from
every nonparticipating disk, ribbon, spoke, detector, pairing, annular,
and global-interface footprint.  Its positive product lift lies in
\(\widehat{\mathcal S}_{\mathrm{res}}\), so
\eqref{eq:ear-ambient-clearance} gives the corresponding ambient
separation.

\emph{Extension through the fixed collar.}
On the moving ribbon tube use the time-dependent field
\(
 V_t(\rho_t(r,s))=-2\psi(s)\partial_x
\),
cut off before the boundary of the reserve.  Its flow \(H_t\) satisfies
\(H_t\rho_0=\rho_t\) by uniqueness of integral curves.  Lift it through
the fixed endpoint collar \(c_\star\), with a depth cutoff equal to one on
\([0,n_0]\) and zero from \(n_1\) onward.  The lifted field has no
\(\partial_n\)-component, so its flow gives
\eqref{eq:sharp-full-germ} and preserves both framing vectors.  Flatness
of \(\psi\) gives literal agreement of all tangential and normal derivatives
with the fixed tails.

\emph{Comparison with the fixed endpoint map.}
Finally, \eqref{eq:ear-model-disk-construction} puts both endpoint sweep
preimages compactly in the interior of the pre-edge reserve disk.  Its
boundary was included in the forbidden set before the final clearance
minima were taken.  The endpoint binding displayed above agrees with the
fixed vertex maps on that disk and uses their common collar through depth
\(2h\).  The strict inequalities
\[
 3c_P<n_0<n_1<h_0<h<2h
\]
together with \eqref{eq:ear-clearance-scales} therefore place the closed
source and terminal sweeps away from the actual side and cap and from all
nonparticipating protected germs.  This is the required binding to
\(A_{jk}\), rather than an assumption imported from the preliminary
sharp-row construction.
\end{proof}

\subsection{Independent native atlases}

Recall from \eqref{eq:ten-endpoint-incidences} that
\[
 \mathcal I_{10}=\{(e,u):e\in E_5,\ u\text{ is an endpoint of }e\}.
\]
The common local boundary model has the finite face list
\[
 E_e,\ p^-,p^+,\ q^-,q^+;\qquad
 C_1,\ldots,C_{16};\qquad
 R_{s_p},R_{c_p},R_{s_q},R_{c_q};\qquad Z_e .
\]
Here \(p,q\) are the moving and carrier roles and \(Z_e\) is the unique
unmarked complementary disk.

\begin{proposition}[Independent endpoint chart-and-marking systems]
\label{prop:native-atlases}
For every \((e,u)\in\mathcal I_{10}\), the atlas already fixed in
\eqref{eq:ten-native-boundary-atlases} is an orientation-preserving full
boundary atlas
\begin{equation}
 \widehat h_{e,u}:
 \partial K_{e,\mathrm{mod}}^{\mathrm{loc}}
 \longrightarrow \partial B_{e,u}^{\mathrm{LS}} .
 \label{eq:native-endpoint-atlas}
\end{equation}
The ten atlases were fixed independently of all edge representatives and
of the atlas at the other endpoint.  They intertwine the two abstract
pairings with the endpoint pairings, use the common oriented interface
coordinate, and contain a full positive disk chart
\[
 \widehat\zeta_{e,u}:D^2\longrightarrow Z_{e,u}^{\mathrm{LS}}
\]
whose germ is fixed on the whole overlap annulus.  Their residual freedom
is exactly
\begin{equation}
 \prod_{(e,u)\in\mathcal I_{10}}
 \Diff^+(D^2\mathbin{\mathrm{rel}}\mathcal A_{e,\mathrm{mod}}).
 \label{eq:native-residual-gauge}
\end{equation}
\end{proposition}

\begin{proof}
Its construction maps the first five faces, sixteen collar rectangles,
and four ribbon rectangles through the corresponding endpoint's own fixed product
charts.  On overlaps, the two incident faces use the same tangent
parameter and opposite boundary-side designation.  The signed pairings
are tied to the same abstract involutions, and the interface charts use
one oriented disk coordinate.  Thus these maps form a smooth protected
atlas rather than a list of unrelated face maps.

Concatenate the sixteen oriented edge parameters to
\(\theta\in\R/\Z\), assigning the \(m\)-th edge the interval
\([ (m-1)/16,m/16]\).  Together with the common radial variable this
gives the full annular chart.  Fill the remaining disk independently at
each endpoint, relative to an open neighborhood of that annulus.  All
other charts were already fixed, so the transition between two possible
fillings is precisely a factor in \eqref{eq:native-residual-gauge}.
\end{proof}

For the two \(AC\star\) incidences, the source atlas contains the direct
\(L_{ji}\)- and \(K_{ki}\)-rows and hence the raw ribbon
\(\widetilde K\).  The target atlas contains the independently fixed
\(K_{kj}\)-row.  The map \(\widehat H_1\) from
\cref{lem:exceptional-ear} is used only when the target endpoint is
identified with its endpoint-specific local ball.

\subsection{The common template and quotient-compatible endpoint extensions}

Using the rounded endpoint chart already fixed at endpoint \(u\), retain
\[
 G_{e,u}^{\mathrm{loc}}(x,t)=c_u(b_u(x),t),\qquad
 g_{e,u}^{\mathrm{loc}}
 =G_{e,u}^{\mathrm{loc}}\big|_{\partial K_{e,\mathrm{mod}}^{\mathrm{loc}}}.
\]
The pair already fixed, before either endpoint extension and before any
representative, in \eqref{eq:common-endpoint-compression} is
\begin{equation}
 \ell_e>0,\qquad
 \lambda_e:[0,h_0)\longrightarrow[0,\ell_e),\qquad
 \lambda_e(0)=0,\quad \lambda_e'>0,\quad
 \lambda_e(t)=t\ \text{near }0,
 \label{eq:nat-template}
\end{equation}
with
\(\lambda_e([0,\epsilon_{\mathrm{work}}])\Subset[0,\ell_e)\).
The same pair
\((\ell_e,\lambda_e)\) is used at both endpoints.

\begin{proposition}[Endpoint extension and native shallow identity]
\label{prop:nat-template-qhat}
The endpoint-only boundary map of
\eqref{eq:endpoint-only-boundary-identification} is
\[
 \widehat a_{e,u}^{\mathrm{loc}}
 =g_{e,u}^{\mathrm{loc}}(\widehat h_{e,u})^{-1}.
\]
The orientation-preserving diffeomorphism fixed in
\cref{lem:relative-local-ball-extension},
\[
 \widehat\Theta_{e,u}:
 B_{e,u}^{\mathrm{LS}}\longrightarrow K_{e,u}^{\mathrm{loc}},
\]
has the full collar formula
\begin{equation}
 \widehat\Theta_{e,u}
 \bigl(\widehat h_{e,u}(x),\lambda_e(t)\bigr)
 =G_{e,u}^{\mathrm{loc}}(x,t)
 \label{eq:theta-collar}
\end{equation}
and is coordinate identity on the signed local interface, with all jets.
After \(\widehat\Theta_{e,u}\) is fixed, the shallow map of
\eqref{eq:native-shallow-embedding} is
\[
 \widehat q_{e,u}^{\mathrm{LS}}(x,t)
 =\bigl(\widehat h_{e,u}(x),\lambda_e(t)\bigr)
\]
on the common local shallow domain.  Then
\begin{equation}
 \widehat\Theta_{e,u}^{-1}q_u^P
 =\widehat q_{e,u}^{\mathrm{LS}} .
 \label{eq:qhat}
\end{equation}
Moreover, the transported named carrier satisfies
\begin{equation}
 \mathcal S_{e,u}^{\mathrm{LS,phys}}
 :=\widehat\Theta_{e,u}
   (\mathcal S_{e,u}^{\mathrm{LS,geom}})
 \subset c_u(A_{e,u}\times[0,h))
 \Subset K_{e,u}^{\mathrm{loc}} .
 \label{eq:named-carrier-transport}
\end{equation}
\end{proposition}

\begin{proof}
In the two full atlases,
\(\widehat a_{e,u}^{\mathrm{loc}}\) is coordinate identity on the
protected region, the full complementary disk, their whole annular
overlap, and the signed interface.  At the exceptional target, compose
only the raw-ribbon component with \(\widehat H_1\); by
\cref{lem:exceptional-ear} this changes no other endpoint datum.  The
hypotheses of the already established relative local-ball extension
\cref{lem:relative-local-ball-extension} are therefore satisfied
endpoint by endpoint.  Its conclusion is exactly
\eqref{eq:theta-collar}.

The definition of \(\widehat q_{e,u}^{\mathrm{LS}}\) is made only after
that extension exists.  On the common local shallow half,
\(G_{e,u}^{\mathrm{loc}}=q_u^P\), and
\eqref{eq:qhat} follows by applying
\(\widehat\Theta_{e,u}^{-1}\) to \eqref{eq:theta-collar}.  The identity
thus uses only the data at this endpoint, independently of the opposite
endpoint and any edge representative.

The named carrier has pre-edge base closure in \(\Int A_{e,u}\) and
native depth \(<h_0<h\).  Formula \eqref{eq:theta-collar} therefore gives
\eqref{eq:named-carrier-transport}.  For the exceptional incidences the
side-and-cap control comes from \cref{lem:exceptional-ear}.  No statement
about the support of the later interior smoothing is made.
\end{proof}

\subsection{The uninstantiated extension schema}

Only after the two endpoint constructions in
\cref{prop:nat-template-qhat} exist is the boundary transition already
fixed in \eqref{eq:post-atlas-boundary-transition} retained as
\begin{equation}
 \widehat\phi_e^\partial
 :=\widehat h_{e,w}(\widehat h_{e,v})^{-1}:
 \partial B_{e,v}^{\mathrm{LS}}
 \longrightarrow\partial B_{e,w}^{\mathrm{LS}} .
 \label{eq:nat-boundary-transition}
\end{equation}
It sends every protected row by the common label dictionary and absorbs
the two independent complementary-disk gauges.  Indeed, if
\(\widehat\zeta_{e,u}=\zeta_{e,u}^0\psi_{e,u}\), then its disk row is
\[
 \zeta_{e,w}^0\psi_{e,w}\psi_{e,v}^{-1}
   (\zeta_{e,v}^0)^{-1}.
\]
Thus neither gauge is synchronized with the other.

\begin{proposition}[Compatible endpoint-extension schema]
\label{prop:nat-schema}
The boundary map \eqref{eq:nat-boundary-transition} is
orientation preserving, intertwines separately the two source active
pairings with their corresponding target pairings,
is the identity in the signed interface coordinate, and lies in the
boundary relative class of the positive two-site slide from
\cref{thm:positive-two-site-input}.  It determines a recipe for choosing
an orientation-preserving cut-ball representative in that theorem's
\(B0/B5\) class, with the same full collar formula and all marked product
germs.
\end{proposition}

\paragraph{Relative Alexander isotopy on the remaining disk.}
The two endpoint chart-and-marking systems already agree on the protected cellulation and
annulus, so their quotient is confined to the remaining disk.  A relative
Alexander isotopy identifies that disk map with the positive local boundary
class; product extension across a collar and relative approximation then
produce the smooth cut-ball representative while preserving every prescribed
germ.

\begin{proof}
Smoothness, orientation, pairing compatibility, and the interface formula
follow directly from the two independently constructed atlases.  On the
protected cellulation the map is the cellular B0 dictionary.  On the
complementary disk, its quotient with the B0 boundary reference fixes the
whole overlap annulus.  The explicit radial Alexander isotopy on the inner
disk therefore gives a topological isotopy relative to the protected
region; no smooth relative isotopy is asserted.

Extend the boundary map as a product on a full collar and radially extend
the remaining inner sphere map.  Denote the resulting ball homeomorphism
by \(\widehat\Phi_e^{\mathrm A}\), and double it across the boundary.  The
doubled map is already smooth on a full
two-sided equatorial neighborhood.  Let \(K_e\) be the equator together
with a closed thinner two-sided collar containing all prescribed product
germs.  Applied directly to this doubled homeomorphism, the classical relative
homeomorphism-approximation theorem, in the form stated by Pardon
\cite[Theorem~4.6]{Pardon2020}, gives a
diffeomorphism of the source double to the target double which equals the
doubled map on a neighborhood of \(K_e\).

The equator separates both doubles.  Since the new diffeomorphism is the
side-preserving product map near the equator, connectedness sends the
chosen source side into the chosen target side; applying the same argument
to the inverse proves equality of those sides.  Restriction gives a
temporary smoothed recipe output \(\widehat\Phi_e^{\mathrm{sm}}\) with
all prescribed product germs.  Its collar determinant is positive, hence
so is its determinant everywhere by connectedness.

Here is the full three-dimensional B0/B5 comparison.  The maps
\(\widehat\Phi_e^{\mathrm A}\) and
\(\widehat\Phi_e^{\mathrm{sm}}\) agree on the same full boundary collar.
After deleting a thinner open collar, identify the remaining source with
the standard closed ball and form
\[
 Q_e=(\widehat\Phi_e^{\mathrm{sm}})^{-1}
       \widehat\Phi_e^{\mathrm A}.
\]
Its restriction to the inner ball fixes the boundary pointwise.  For
\(0<s\le1\), the dimension-three Alexander formula
\[
 \mathcal H_{e,s}(x)=
 \begin{cases}
  sQ_e(x/s),&|x|\le s,\\
  x,&s\le |x|\le1,
 \end{cases}
 \qquad \mathcal H_{e,0}(x)=x
\]
is a jointly continuous isotopy from the identity to \(Q_e\), with inverse
given by the same formula using \(Q_e^{-1}\).  Extend it by the identity
over the deleted collar.  Then
\(\widehat\Phi_e^{\mathrm{sm}}\mathcal H_{e,s}\) is a topological isotopy,
relative to the full prescribed collar, from the smoothed recipe output to
\(\widehat\Phi_e^{\mathrm A}\).

The two-dimensional Alexander path constructed above compares the boundary
of \(\widehat\Phi_e^{\mathrm A}\) with the B0 cellular boundary map while
fixing the protected region, the complete overlap annulus, both pairing
equations, and the signed interface germ.  At each parameter extend that
boundary path as a product on the same collar and use the radial Alexander
extension on the complementary inner ball.  The collar and radial formulas
agree at their seam and vary continuously, giving a topological ball
isotopy, relative to all those protected data, from
\(\widehat\Phi_e^{\mathrm A}\) to the B0 ball extension.  Concatenating the
two ball isotopies proves that the smoothed recipe output lies in exactly
the specified B0/B5 relative class.  Only a topological relative isotopy is
used; no smooth relative-isotopy uniqueness is asserted.
\end{proof}

\begin{warning}[No representative has yet been selected]
\label{warn:nat-schema-no-representative}
At this stage \eqref{eq:nat-boundary-transition} and
\cref{prop:nat-schema} specify a deterministic construction recipe only.
The symbol \(\widehat\phi_e^{\mathrm{cut}}\) is not bound until all ten
spectator atlases have been constructed in
\cref{prop:spectator-atlases}.  Consequently no shallow, pairing, or
interface equation involving that representative is used in this
section.
\end{warning}

%% file: P2 copy/sections/08_relative_extensions.tex
\section{Relative bands, disks, and decorated-ball extension}
\label{sec:relative-extensions}

The spectator map must match the vertex disk collar in an inner region and
the local construction in an outer region.  Agreement on their middle seam
does not determine the transition on the complete protected annulus required
for relative ball extension.  Starting from the local endpoint maps of
\cref{prop:nat-template-qhat}, we choose the actual annular overlap bands,
then compatible full-disk charts and inward collars.  Their full-annulus
agreement supplies the relative extension hypothesis, allowing extension over
the spectator halves while retaining all protected boundary data.

The capital letters used below name the four disk rows, not additional edge
maps.  The short lower and upper rows are
\(J=j_0\mathbin{\#_{\beta_0}}k_\epsilon\) and
\(J^+=j_\epsilon\mathbin{\#_{\beta_1}}k_{2\epsilon}\); the two longer rows
are \(I_A=i_0\mathbin{\#_\alpha}j_\epsilon\) and
\(I_\star=i_0\mathbin{\#_\alpha}J^+\).
Likewise, \(E\) denotes the global pentagon interface, while \(E_e\) is the
disk interface belonging to the single edge \(e\).  The several collar
depths introduced in this section refine the vertex hierarchy already fixed
in \eqref{eq:vertex-depth-hierarchy} and, at the exceptional edge, the chain
in \eqref{eq:exceptional-depth-chain}; they do not define independent
geometric layers.

\subsection{Relative overlap bands}

Retain the positive disk chart
\[
 \zeta_{\mathrm{mod}}:D^2\xrightarrow{\cong}
 Z_{\mathrm{mod}}\subset S
\]
and let \(r:D^2\to[0,1]\) be the polar radius.  On the model surface put
\[
 \bar r(y)=
 \begin{cases}
  r(\zeta_{\mathrm{mod}}^{-1}y),
     &y\in Z_{\mathrm{mod}},\\
  1,&y\notin\Int Z_{\mathrm{mod}}.
 \end{cases}
\]
This is a continuous surface function; no derivative of \(\bar r\) will
be taken.  The radial pre-edge choice of the work surface is recorded,
without changing it, by
\begin{equation}
 \begin{gathered}
 0<r_{\mathrm{work}}<r_{\mathrm{keep}}<r_P<r_A<1,\\
 \mathsf W=\{y\in S:\bar r(y)>r_{\mathrm{work}}\},\qquad
 \mathcal A_{\mathrm{mod}}^{\mathrm{work}}=\{r>r_{\mathrm{work}}\},\qquad
 \mathcal A_{\mathrm{mod}}^{\mathrm{open}}=\{r>r_{\mathrm{keep}}\},\\
 \mathcal A_{\mathrm{mod}}=\{r\ge r_A\},\qquad
 \mathcal A_{\mathrm{mod}}
 \subset\mathcal A_{\mathrm{mod}}^{\mathrm{open}}
 \Subset\mathcal A_{\mathrm{mod}}^{\mathrm{work}},\qquad
 \zeta_{\mathrm{mod}}(\mathcal A_{\mathrm{mod}}^{\mathrm{open}})
 \subset \mathsf W\cap Z_{\mathrm{mod}}.
 \end{gathered}
 \label{eq:protected-radial-data}
\end{equation}
The full protected annulus in \eqref{eq:protected-radial-data} is
different from the artificial inner/outer seam introduced below.

For each edge, let \(K_e^S\) be the nonempty compact base trace of its
rounded local support and spectator spine, excluding the still-free
complementary-disk fills and annular neighborhoods.  The footprints have
already been chosen in the open work surface, so
\[
 \alpha=\min_{e\in E_5}\min_{y\in K_e^S}\bar r(y)
 >r_{\mathrm{work}}.
\]
Choose, before filling any complementary disk,
\begin{equation}
 r_{\mathrm{work}}<r_0<r_-<r_+<r_1<\alpha,
 \qquad r_c=\frac12(r_{\mathrm{work}}+r_0),
 \label{eq:relative-radii}
\end{equation}
then choose
\[
 0<\eps_{01}<\frac12\min\{r_0-r_{\mathrm{work}},r_--r_0,
 r_+-r_-,r_1-r_+,1-r_1\}
\]
and the open annular germ
\[
 \mathcal N_{01}^D
 =\{r_0-\eps_{01}<r<r_1+\eps_{01}\}
\]
whose closure therefore retains a positive margin from every adjacent
radius.  Write
\[
 \mathcal A_{01}^D=\{r_0\le r\le r_1\},\qquad
 C_a^D=\{r\le a\}.
\]
Put
\[
 r_{cc}=\frac12(r_{\mathrm{work}}+r_c),\qquad
 D_c=C_{r_{cc}}^D,\qquad D_c^{++}=C_{r_c}^D.
\]
Both are new witnesses; \(D_c^{++}\) is the larger safe core disk.

\begin{proposition}[Relative band and disk data]
\label{prop:relative-band-data}
For every edge \(e\) there are:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a label \(\sigma_e\in\{+,-\}\) and a positive full-disk chart
 \[
  j_e^c:C_{r_1}^D\xrightarrow{\cong}
  Z_e^{\mathrm{sp},\sigma_e};
 \]
\item a common pre-extension shallow embedding
 \[
  q_e^{\mathrm{sp}}:
  \mathcal D_{e,\mathrm{sp}}^{\mathrm{work}}
  \hookrightarrow L_{e,\mathrm{mod}}^{\mathrm{sp}};
 \]
\item for each endpoint \(u\), a pre-extension product map
 \(\widehat a_{e,u}^{\mathrm{sp}}\) on an open germ containing
 \(\mathcal A_{01}^D\times[0,d_{\mathrm{ann}})\);
\item realized endpoint disk charts with the same label \(\sigma_e\), satisfying
 \[
  b_u\zeta_{\mathrm{mod}}(C_{r_1}^D)
  =Z_{e,u}^{\mathrm{sp},\sigma_e},\qquad
  b_u\zeta_{\mathrm{mod}}(\partial C_{r_1}^D)
  =\partial Z_{e,u}^{\mathrm{sp},\sigma_e}.
 \]
\end{enumerate}
They satisfy
\begin{align}
 P_e^{\mathrm{sp}}\cap Z_e^{\mathrm{sp},\sigma_e}
 &=j_e^c(\mathcal A_{01}^D),                                     
 \label{eq:relative-band-image}\\
 \widehat a_{e,u}^{\mathrm{sp}}
 q_e^{\mathrm{sp}}(\zeta_{\mathrm{mod}}(x),t)
 &=q_u^P(\zeta_{\mathrm{mod}}(x),t)
  =c_u(b_u\zeta_{\mathrm{mod}}(x),t)                             
 \label{eq:pre-dbx-spectator-product}
\end{align}
for \(x\in\mathcal A_{01}^D\) and
\(0\le t<d_{\mathrm{ann}}\), with all three formulas defined on the
surrounding open product germ.  Moreover,
\[
 j_e^c(D_c^{++})\Subset\Int Z_e^{\mathrm{sp},\sigma_e}
 \quad\text{and}\quad
 j_e^c(D_c^{++})\cap P_e^{\mathrm{sp}}=\varnothing ,
\]
and the same safe disk misses the rounded local support.
\end{proposition}

\begin{proof}
The closed disk \(C_{r_1}^D\) misses the already fixed spine and rounded
local support.  Its connected image lies in one of the two labeled
spectator complementary disks; this defines \(\sigma_e\).  Relatively
refine the still-free annular neighborhood so that its inner boundary is
the image of \(r=r_0\), extend that coordinate across both boundary
circles on \(\mathcal N_{01}^D\), and fill positively across the disk.
The compact separation from the support gives the assertion about
\(D_c^{++}\).

The pre-extension shallow model supplies the common spectator half
\(\mathcal D_{e,\mathrm{sp}}^{\mathrm{work}}\), including the outer-work
part, the portions of both annular disk germs that lie in the work surface,
and the signed internal-interface half.  Bind \(q_e^{\mathrm{sp}}\) there
using \(j_e^c\) on the work-surface part of the selected disk.  The complete
disks are chart domains, not an enlargement of this shallow domain.

Compactness gives a common positive \(d_{\mathrm{ann}}\) for which the
whole annulus, not just its middle band, has a product neighborhood.
Shrink it, if necessary, so that
\[
 d_{\mathrm{ann}}<
 \min\{c_P,\epsilon_{\mathrm{work}},\eps_{\mathrm{pair}}^{\mathrm{src}}\}.
\]
Equation \eqref{eq:pre-dbx-spectator-product} then defines
\(\widehat a_{e,u}^{\mathrm{sp}}\) from the pre-edge product coordinates.
The endpoint's own \(b_u,c_u\) fills the realized disk compatibly.  No
post-extension atlas or edge representative occurs.
\end{proof}

For the later inner/outer proof, keep disk and surface types separate:
\begin{align}
 C_+^D&=\{r<r_+\},&
 \mathcal A_{-+}^D&=\{r_-<r<r_+\},\notag\\
 C_+^S&=\zeta_{\mathrm{mod}}(C_+^D),&
 \mathcal W_-&=\{y\in\mathsf W:\bar r(y)>r_-\},\notag\\
 \mathcal A_{-+}^S&=\zeta_{\mathrm{mod}}(\mathcal A_{-+}^D)
  =(C_+^S\cap\mathsf W)\cap\mathcal W_-.
 \label{eq:inner-outer-regions}
\end{align}
Then
\begin{equation}
 \mathsf W=(C_+^S\cap\mathsf W)\cup\mathcal W_-,
 \qquad
 D^2=C_+^D\cup
 \zeta_{\mathrm{mod}}^{-1}(\mathcal W_-\cap Z_{\mathrm{mod}}).
 \label{eq:relative-band-covers}
\end{equation}

\subsection{A relative decorated-ball extension}

\begin{lemma}[Relative decorated-ball extension]
\label{lem:decorated-ball-extension}
Let \(B_0,B_1\) be compact smooth oriented \(3\)-balls.  Suppose
\[
 \partial B_i=P_i\cup\bigcup_{\lambda\in\Lambda}Z_{i,\lambda},
 \qquad
 P_i\cap Z_{i,\lambda}=A_{i,\lambda},
\]
where \(\Lambda\) is finite, the \(Z_{i,\lambda}\) are pairwise disjoint
closed disks, and the \(A_{i,\lambda}\) are full closed annuli.  Let
\(a:P_0\to P_1\) be an orientation-preserving diffeomorphism in compatible
product charts, preserving every label and acting as the identity in a
specified interface product coordinate.

Assume full positive disk charts
\(\zeta_{i,\lambda}:D^2\to Z_{i,\lambda}\) have already been chosen and
that, on every complete overlap annulus,
\begin{equation}
 \zeta_{1,\lambda}^{-1}a\zeta_{0,\lambda}(r,[\theta])
 =(r,[f_\lambda(\theta)]),\qquad
 f_\lambda(\theta+1)=f_\lambda(\theta)+1,\quad
 f_\lambda'(\theta)>0.
 \label{eq:dbx-annular-normal-form}
\end{equation}
Then \(a\) extends to an orientation-preserving diffeomorphism
\[
 T:B_0\longrightarrow B_1
\]
with the prescribed full outer-collar formula and identity interface
product germ, hence with equality of every jet on every protected germ.
If a finite union of compatible open product germs is specified in
advance, the extension may be required to agree there as well.
\end{lemma}

\paragraph{Radial interpolation and collar extension.}
The annular normal form is first interpolated radially between the prescribed
boundary map and the identity near each disk centre. Endpoint flatness gives
agreement of all tangential and normal derivatives on the full annuli, after which collars and the doubled-ball
approximation extend the boundary map without disturbing the protected germs.
The full disk charts are therefore essential hypotheses of the extension.

\begin{proof}
Choose an endpoint-flat radial cutoff \(\eta\), equal to zero near the
center and one on a neighborhood of each full annulus, and set
\[
 f_{\lambda,s}(\theta)=(1-s)\theta+s f_\lambda(\theta).
\]
Since
\(
\partial_\theta f_{\lambda,s}
=(1-s)+sf_\lambda'(\theta)>0
\),
the formula
\[
 a_{Z,\lambda}\zeta_{0,\lambda}(r,[\theta])
 =\zeta_{1,\lambda}
   (r,[f_{\lambda,\eta(r)}(\theta)])
\]
is a positive disk diffeomorphism, coordinate identity near the center,
and equal to \(a\) on the entire annulus.  Endpoint flatness gives agreement
of all tangential and normal derivatives at both radial seams.  The disk maps and \(a\) therefore glue to
an orientation-preserving sphere diffeomorphism \(a_\partial\).

Choose inward collars extending all named normal coordinates.  On a full
outer subcollar use
\[
 c_0(x,t)\longmapsto c_1(a_\partial(x),t).
\]
After removing a smaller open collar, the remaining pieces are closed
balls.  Write
\(\psi_\partial:S^2\to S^2\) for the induced inner-sphere
homeomorphism.  In fixed ball coordinates extend it by the radial
Alexander formula \(ru\mapsto r\,\psi_\partial(u)\).
This gives a ball homeomorphism already smooth on a full boundary collar.

Double the balls and this map.  The double is smooth on a full two-sided
equatorial neighborhood.  Let \(K\) be the equator together with a closed
thinner two-sided collar containing all preassigned compatible germs.
The classical relative homeomorphism-approximation theorem, in the form
stated by Pardon \cite[Theorem~4.6]{Pardon2020}, applied to the doubled
homeomorphism itself, supplies a
diffeomorphism of the source double to the target double which equals the
doubled map on a neighborhood of \(K\).  The equator separates both
doubles, and the fixed product germ identifies the selected source and
target sides.  Connectedness puts the image of the selected source side
inside the selected target side; the same argument for the inverse proves
surjectivity onto it.  Restriction to their closures is the required
\(T\).  Its determinant is positive on the unchanged collar and hence on
the connected ball.
\end{proof}

\begin{remark}
The lemma requires the full disk charts and
\eqref{eq:dbx-annular-normal-form} as hypotheses.  It does not assert that
an arbitrary annulus map has that form in independently chosen disk
charts.  This is why \cref{prop:relative-band-data} precedes every
spectator extension.
\end{remark}

\subsection{Compatible core and full-disk collars}

On the product neighborhood from
\cref{prop:relative-band-data}, let
\[
 X_e^{\mathrm{fix}}=(q_e^{\mathrm{sp}})_*(\partial_t).
\]
Choose
\(\overline{G_e^{\mathrm{keep}}}\Subset G_e^{\mathrm{work}}\)
inside the existing spectator collar, with the keep set containing the
entire closed annular overlap through positive depth.  Extend the fixed
field to a strictly inward field \(Y_e\) near the filled disk and use a
cutoff \(\chi_e\) to form
\[
 X_e^{\mathrm{pre}}
 =\chi_eX_e^{\mathrm{fix}}+(1-\chi_e)Y_e .
\]
The inward cone is convex.  A uniform short-time flow \(\Phi_{e,t}\)
therefore defines, after shrinking \(d_e^c<d_{\mathrm{ann}}\),
\begin{equation}
 \iota_{e,\mathrm{loc}}^c(x,t)
 =\Phi_{e,t}(j_e^c(x)),
 \qquad (x,t)\in C_{r_1}^D\times[0,d_e^c).
 \label{eq:core-collar}
\end{equation}
Uniqueness of integral curves gives, on the complete annulus,
\begin{equation}
 \iota_{e,\mathrm{loc}}^c(x,t)
 =q_e^{\mathrm{sp}}(\zeta_{\mathrm{mod}}(x),t).
 \label{eq:core-collar-agreement}
\end{equation}
Because the cutoff is one on an open neighborhood of the closed annulus,
this is an all-jet equality at both boundary circles.

Let
\[
 \zeta_e^{\mathrm{sp},\sigma_e}:D^2\longrightarrow
 Z_e^{\mathrm{sp},\sigma_e},
 \qquad
 \zeta_{e,u}^{\mathrm{sp},\sigma_e}:D^2\longrightarrow
 Z_{e,u}^{\mathrm{sp},\sigma_e}
\]
denote the retained pre-extension positive disk charts, and set
\begin{equation}
 \gamma_{e,u}^{\mathrm{pre}}
 =\zeta_{e,u}^{\mathrm{sp},\sigma_e}
   (\zeta_e^{\mathrm{sp},\sigma_e})^{-1}.
 \label{eq:retained-preextension-disk-comparison}
\end{equation}
Write \(a_{e,u}^{\mathrm{sp}}\) for the boundary trace of
\(\widehat a_{e,u}^{\mathrm{sp}}\) on the open annular germ, and put
\[
 d_{\mathrm{seam}}=\min\{d_{\mathrm{ann}},d_e^c\}.
\]

\Needspace{4\baselineskip}
\begin{proposition}[Positive spectator disk comparison]
\label{prop:spectator-disk-comparison}
For every incidence \((e,u)\) there is a positive full-disk
diffeomorphism
\[
 \gamma_{e,u}^z:
 Z_e^{\mathrm{sp},\sigma_e}
 \longrightarrow Z_{e,u}^{\mathrm{sp},\sigma_e}
\]
which equals
\(
b_u\zeta_{\mathrm{mod}}(j_e^c)^{-1}
\)
on
\(\mathcal U_{\mathrm{in}}=j_e^c(C_+^D)\) and equals
\(\gamma_{e,u}^{\mathrm{pre}}\) on
\[
 \mathcal U_{\mathrm{out}}
 =Z_e^{\mathrm{sp},\sigma_e}
   \setminus j_e^c(C_{r_-}^D).
\]
On the whole protected annulus it agrees with
\(a_{e,u}^{\mathrm{sp}}\), and its product lift satisfies
\begin{equation}
 \widehat\gamma_{e,u}^z
 q_e^{\mathrm{sp}}(\zeta_{\mathrm{mod}}(x),t)
 =\widehat a_{e,u}^{\mathrm{sp}}
 q_e^{\mathrm{sp}}(\zeta_{\mathrm{mod}}(x),t)
 =q_u^P(\zeta_{\mathrm{mod}}(x),t)
 \label{eq:full-annulus-all-jets}
\end{equation}
on an open germ containing
\(\mathcal A_{01}^D\times[0,d_{\mathrm{seam}})\), with all jets.
If
\[
 \zeta_{e,u}^{z,\sigma_e}
 :=\gamma_{e,u}^z\zeta_e^{\mathrm{sp},\sigma_e},
\]
then the disk-extension transition is, on the entire overlap annulus,
\begin{equation}
 a_{e,u}^{\mathrm{sp}}
 =\zeta_{e,u}^{z,\sigma_e}
   (\zeta_e^{\mathrm{sp},\sigma_e})^{-1}.
 \label{eq:full-annulus-transition}
\end{equation}
\end{proposition}

\begin{proof}
Use the protected formula on \(j_e^c(C_+^D)\) and the retained
pre-extension disk
map outside \(j_e^c(C_{r_-}^D)\).  On their open overlap the operative
chain is
\begin{equation}
 \gamma_{e,u}^{\mathrm{pre}}j_e^c(x)
 =a_{e,u}^{\mathrm{sp}}j_e^c(x)
 =b_u\zeta_{\mathrm{mod}}(x)
 =\gamma_{e,u}^zj_e^c(x),
 \qquad x\in\mathcal A_{-+}^D.
 \label{eq:disk-comparison-seam}
\end{equation}
This is a restriction of the pre-extension product identity
\eqref{eq:pre-dbx-spectator-product}, together with
\eqref{eq:core-collar-agreement}, and therefore holds on an open germ,
not merely on its central circle.  The formulas glue to a positive local
diffeomorphism of the closed disk.  It is proper, has boundary degree
\(+1\), and hence has disk degree \(+1\).  A proper local diffeomorphism
of a disk of degree one is a one-sheeted covering, so it is a
diffeomorphism.

With endpoints included by continuity, the complete annular transition
is the exhaustive three-piece formula
\[
 \gamma_{e,u}^zj_e^c(x)=a_{e,u}^{\mathrm{sp}}j_e^c(x)=
 \begin{cases}
 b_u\zeta_{\mathrm{mod}}(x),&r_0\le r(x)\le r_-,\\
 b_u\zeta_{\mathrm{mod}}(x)=\gamma_{e,u}^{\mathrm{pre}}j_e^c(x),
   &r_-\le r(x)\le r_+,\\
 \gamma_{e,u}^{\mathrm{pre}}j_e^c(x),&r_+\le r(x)\le r_1.
 \end{cases}
\]
Each row preserves the same inward coordinate on a surrounding open
product germ.  This proves \eqref{eq:full-annulus-all-jets} on the
entire annulus, including every tangent, normal, and mixed derivative.
Equation \eqref{eq:full-annulus-transition} is then the definition of
\(\zeta_{e,u}^{z,\sigma_e}\) rewritten in invariantly typed form.
\end{proof}

\subsection{Five model collars and ten realized endpoint collars}

For a model edge \(e\), let
\(\mathcal O_{e,\mathrm{germ}}^{\mathrm{mod}}\) be the open union of the
following restricted product germs, and let
\(O_{0,e}^{\mathrm{mod}}\) contain the closures of their required base
loci:
\begin{enumerate}[label=\textup{(M\arabic*)}]
\item the core collar \(\iota_{e,\mathrm{loc}}^c\) only over the disk-typed
inner region \(C_+^D\);
\item the outer-work collar \(q_e^{\mathrm{sp}}\) only over
\(\mathcal W_-=\{y\in\mathsf W:\bar r(y)>r_-\}\);
\item the complete protected product germ on
\(P_e^{\mathrm{sp}}\cap Z_e^{\mathrm{sp},\sigma_e}\);
\item the retained outer and residual disk annuli; and
\item every protected, pairing, ribbon, spoke, detector, and signed
\(E_e\) internal-interface product germ.
\end{enumerate}
The restrictions in (M1)--(M2) are part of the construction: neither
prescription is extended across the other one's exclusive region.

There are three potentially nonformal overlaps.  Core/protected is the
region \(r_0\le r<r_+\), where
\eqref{eq:core-collar-agreement} and
\eqref{eq:full-annulus-all-jets} give literal equality with all jets.
Core/outer is \(\mathcal A_{-+}^D\), hence is a restriction of that same
identity.  Protected/outer is the part of the complete annulus with
\(\bar r>r_-\), where both entries are the identical retained
\(q_e^{\mathrm{sp}}\)-product germ.  The same equation holds on every
triple intersection.  All other intersections are unchanged product
intersections from the common endpoint chart-and-marking system.  Thus the compatibility
check precedes the collar extension.  Choose
\begin{equation}
 O_{0,e}^{\mathrm{mod}}\Subset O_{1,e}^{\mathrm{mod}}
 \Subset\mathcal O_{e,\mathrm{germ}}^{\mathrm{mod}}
 \subset\partial L_{e,\mathrm{mod}}^{\mathrm{sp}}.
 \label{eq:model-multigerm-collar-domains}
\end{equation}
The formulas glue to one local collar on \(O_{1,e}^{\mathrm{mod}}\).
Apply \cref{lem:multigerm-relative-collar-extension} once for each of the
five model edges to obtain
\begin{equation}
 d_e:\partial L_{e,\mathrm{mod}}^{\mathrm{sp}}\times[0,b_e^{\mathrm{mod}})
 \hookrightarrow L_{e,\mathrm{mod}}^{\mathrm{sp}},
 \qquad b_e^{\mathrm{mod}}>0.
 \label{eq:five-model-collars}
\end{equation}

For each realized endpoint incidence \((e,u)\), take the corresponding restricted
list: the \(z_u\)-core germ only for \(x\in C_+^D\), the realized
outer-work germ only over \(\mathcal W_-\), both complete endpoint disk
charts, the complete realized protected-annulus product germ, and all
retained protected and interface product germs.  The endpoint's fixed
\(b_u,c_u\), together with the three-piece identity in the proof of
\cref{prop:spectator-disk-comparison}, carries each of the three model
overlap checks literally to this realized list.  Hence no endpoint-specific
compatibility is delegated to the collar lemma.  Let \(O_{0,e,u}\) contain
the closures of the corresponding required base loci.  If
\(\mathcal O_{e,u,\mathrm{germ}}\) is the open union of these germs, choose
\begin{equation}
 O_{0,e,u}\Subset O_{1,e,u}
 \Subset\mathcal O_{e,u,\mathrm{germ}}
 \subset\partial L_{e,u}^{\mathrm{sp}},
 \label{eq:physical-multigerm-collar-domains}
\end{equation}
and apply the lemma once for each of the ten realized endpoint incidences to obtain
\begin{equation}
 d_{e,u}:\partial L_{e,u}^{\mathrm{sp}}\times[0,b_{e,u})
 \hookrightarrow L_{e,u}^{\mathrm{sp}},
 \qquad b_{e,u}>0.
 \label{eq:ten-physical-collars}
\end{equation}
Thus there are exactly five positive model widths and ten positive
realized endpoint widths.

Put
\begin{equation}
 \iota_e^{\mathrm{core}}(x,t)=d_e(j_e^c(x),t),
 \qquad (x,t)\in
 C_{r_1}^D\times[0,b_e^{\mathrm{mod}}).
 \label{eq:extended-model-core-collar}
\end{equation}
The realized relative extension has the corresponding core-collar identity
\begin{equation}
 d_{e,u}(\gamma_{e,u}^zj_e^c(x),t)=z_u(x,t),
 \qquad x\in C_+^D,\quad
 0\le t<\min\{b_e^{\mathrm{mod}},b_{e,u}\}.
 \label{eq:physical-core-collar-crosswalk}
\end{equation}
Only now choose the common comparison depth
\begin{equation}
 u_{\mathrm{cmp}}
 =\frac12\min\left\{
 u_0,\eps_{\mathrm{pair}}^{\mathrm{src}},
 \epsilon_{\mathrm{work}},d_{\mathrm{ann}},
 \min_e d_e^c,\min_e b_e^{\mathrm{mod}},
 \min_{(e,u)\in\mathcal I_{10}}b_{e,u}
 \right\}>0 .
 \label{eq:comparison-depth}
\end{equation}
In particular \(u_{\mathrm{cmp}}<u_0\).  This restricts comparison
equations; it neither changes the domain nor redefines any already fixed
vertex map \(z_v\), written \(z_u\) when \(u\) is the endpoint in
question.

\Needspace{4\baselineskip}
\begin{proposition}[Selected spectator endpoint chart-and-marking systems]
\label{prop:spectator-atlases}
For every \((e,u)\in\mathcal I_{10}\), relative multi-disk extension gives
\[
 \Xi^z_{e,u}:L_{e,\mathrm{mod}}^{\mathrm{sp}}
 \longrightarrow L_{e,u}^{\mathrm{sp}}
\]
such that
\begin{align}
 \Xi^z_{e,u}\iota_e^{\mathrm{core}}(x,t)
 &=z_u(x,t),
 &&x\in C_+^D,\quad 0\le t\le u_{\mathrm{cmp}},
 \label{eq:xiz-inner}\\
 \Xi^z_{e,u}q_e^{\mathrm{sp}}(y,t)
 &=q_u^P(y,t),
 &&(y,t)\in
 \mathcal D_{e,\mathrm{sp}}^{\mathrm{work}}
 \cap(\mathcal W_-\times[0,u_{\mathrm{cmp}}]).
 \label{eq:xiz-outer}
\end{align}
It also preserves, on their complete product domains, the exact labeled
list
\[
 E,\quad \tau_p,\quad\tau_q,\quad s^-,\quad s^+,\quad
 s_s,\quad c_s,\quad b_{\delta_E},
\]
together with both complementary-disk annuli and the signed
internal-interface bicollar.  These are respectively the global cut
attachment, the two common spectator arcs, both spoke pieces, the
spectator branch, and the retained ribbon/detector germs.  For every such
label \(a\),
\begin{equation}
 \Xi^z_{e,u}\chi_{a,e}^{\mathrm{sp}}(x,\mathbf t)
 =\chi_{a,e,u}^{\mathrm{sp}}(x,\mathbf t)
 \quad\text{with all tangent, normal, framing, and jet data.}
 \label{eq:xiz-mark}
\end{equation}
\end{proposition}

\begin{proof}
Apply \cref{lem:decorated-ball-extension} to the two full disk charts and
the already compatible model and realized collars.  Its full-annulus
hypothesis is precisely \eqref{eq:full-annulus-all-jets}; the smaller
split seam is not substituted for it.  Take as relative fixed set the
union of the inner-core and outer-work prescriptions.  They agree on the
whole surface overlap, while every protected-annulus transition has
already been checked on its complete domain.  The relative conclusion
gives \eqref{eq:xiz-inner}--\eqref{eq:xiz-mark}.
\end{proof}

\begin{warning}[The outer equation is deliberately restricted]
Equation \eqref{eq:xiz-outer} is not asserted on all of
\(\mathcal D_{e,\mathrm{sp}}^{\mathrm{work}}\).  Extending it beyond
\(\mathcal W_-\) while retaining \eqref{eq:xiz-inner} would prescribe two
independent model inputs at points where their equality has not been
proved, contradicting injectivity in general.
\end{warning}

\subsection{Selection of the edge representatives}

All ten incidence-labeled maps \(\Xi^z_{e,u}\) are now fixed, so the local
representatives can be chosen alongside already specified spectator maps.
For each edge, apply the recipe of \cref{prop:nat-schema}.  The maps
\(\Xi\) supply the spectator interface germ; the local extension recipe
still depends only on its independently constructed endpoint data.

\begin{proposition}[Selected naturalized representatives]
\label{prop:fresh-naturalized-representatives}
For every \(e:v\to w\), there is an orientation-preserving
\[
 \widehat\phi_e^{\mathrm{cut}}:
 B_{e,v}^{\mathrm{LS}}\longrightarrow B_{e,w}^{\mathrm{LS}}
\]
in the positive \(B0/B5\) relative class fixed by
\cref{thm:positive-two-site-input}.  It satisfies
\begin{equation}
 \widehat\phi_e^{\mathrm{cut}}
   \widehat q_{e,v}^{\mathrm{LS}}
 =\widehat q_{e,w}^{\mathrm{LS}},
 \qquad
 \widehat\phi_e^{\mathrm{cut}}(z,t)=(z,t)
 \label{eq:nat-edgewise}
\end{equation}
on the complete local shallow domain and signed local-interface germ,
respectively, with all jets.  It also intertwines separately the two source
active pairings with their corresponding target pairings on the full
half-collars.

On the common signed internal bicollar \(c_{e,u}^{E_e}\), the local and
spectator conjugates have the same product germ:
\begin{align}
 \widehat\Theta_{e,w}\widehat\phi_e^{\mathrm{cut}}
 \widehat\Theta_{e,v}^{-1}
  c_{e,v}^{E_e}(z,t)
 &=c_{e,w}^{E_e}(z,t),\notag\\
 \Xi^z_{e,w}(\Xi^z_{e,v})^{-1}
  c_{e,v}^{E_e}(z,t)
 &=c_{e,w}^{E_e}(z,t),
 \qquad |t|<\eta ,
 \label{eq:internal-bicollar-germs}
\end{align}
and every derivative of either coordinate expression minus \((z,t)\)
vanishes.
\end{proposition}

\begin{proof}
The compatible-extension schema already fixed the boundary transition and its
relative class without choosing an edge map.  Instantiate its
collar-extension, radial-homeomorphism, and relative-smoothing recipe now.
The common template \eqref{eq:nat-template} makes the full boundary collar
formula leave the inward variable unchanged.  Hence the shallow identity
in \eqref{eq:nat-edgewise} follows from \eqref{eq:qhat}; the two pairing
equations follow independently from the two abstract pairing
intertwinings of \cref{prop:native-atlases}.  The signed interface formula
is coordinate identity by construction.

Conjugating that interface formula by the endpoint maps
\(\widehat\Theta_{e,u}\) gives the first row of
\eqref{eq:internal-bicollar-germs}.  The second is
\eqref{eq:xiz-mark} for the signed spectator interface.  Both statements
hold on open product germs, so equality includes every jet and not just
the central disk.
\end{proof}

The closed local and spectator halves meet along the internal disk
\(E_{e,u}\), whereas \eqref{eq:internal-bicollar-germs} compares their
extensions on a signed open bicollar.  Here \(E_{e,u}\) is the internal
local/spectator interface and is not the global exterior disk \(E\).
The next section uses these two already constructed germs to define the
cut map.  Old regions and unused handles do not belong to either cut-ball
half and acquire an identity map only after quotient descent and global
extension.

%% file: P2 copy/sections/09_edge_pairing_stabilization.tex
\section{Edge maps, full-normal pairings, and stabilization}
\label{sec:edge-pairing-stabilization}

For each edge, the local and spectator maps have the same product formula on
the internal bicollar, so they glue to a smooth cut-ball map.  To reglue the
three cut disks, this map must also intertwine their pairings on full normal
collars.  The five edge constructions give the fifteen pairing conjugacies
needed for smooth quotient descent.

Fix a directed edge \(e:v\to w\) of \(E_5\).  All vertex data and all
endpoint chart-and-marking systems used below have already been chosen in the order of
\eqref{eq:witness-order-main}.  In particular, no construction in this
section changes \(u_0\), \(z_v\), \(z_w\), or either endpoint marking.

\subsection{The amalgamated cut map}

For each endpoint \(a\in\{v,w\}\), the cut ball has the decomposition
\begin{equation}
 K_a=K_{e,a}^{\mathrm{loc}}\mathop{\cup}_{E_{e,a}}
 L_{e,a}^{\mathrm{sp}},
 \qquad E_{e,a}\neq E.
 \label{eq:cut-ball-two-halves}
\end{equation}
Here \(E_{e,a}\) is the internal local--spectator interface, whereas \(E\)
is the global exterior attachment disk.  The two closed halves in
\eqref{eq:cut-ball-two-halves} meet precisely along \(E_{e,a}\).  The
relative constructions of \cref{sec:naturalization,sec:relative-extensions}
also give a signed open bicollar
\[
 c_{e,a}^{E_e}:E_e\times(-\eta_e,\eta_e)\longrightarrow K_a
\]
to which both half-maps extend.

Define the local and spectator maps
\begin{equation}
 \mathscr L_e=
 \widehat\Theta_{e,w}\widehat\phi_e^{\mathrm{cut}}
 \widehat\Theta_{e,v}^{-1},
 \qquad
 \mathscr S_e=\Xi^z_{e,w}(\Xi^z_{e,v})^{-1}.
 \label{eq:local-spectator-maps}
\end{equation}
The hats in the first formula are essential: the representative
\(\widehat\phi_e^{\mathrm{cut}}\) was selected only after all ten endpoint
chart-and-marking systems had been frozen.

\begin{proposition}[Cut-map gluing]
\label{prop:cut-map-gluing}
The formula
\begin{equation}
 \Fcut e(x)=
 \begin{cases}
  \mathscr L_e(x),&x\in K_{e,v}^{\mathrm{loc}},\\
  \mathscr S_e(x),&x\in L_{e,v}^{\mathrm{sp}}
 \end{cases}
 \label{eq:cut-map-piecewise}
\end{equation}
defines an orientation-preserving diffeomorphism \(K_v\to K_w\).  On the
complete signed interface bicollar,
\begin{equation}
 \mathscr L_e c_{e,v}^{E_e}(z,t)
 =c_{e,w}^{E_e}(z,t)
 =\mathscr S_e c_{e,v}^{E_e}(z,t),
 \qquad |t|<\eta_e,
 \label{eq:interface-all-jets}
\end{equation}
and hence the two branches agree to every order.  In spectator coordinates
\((\Xi^z_{e,w})^{-1}\mathscr S_e\Xi^z_{e,v}=\id\).
\end{proposition}

\begin{proof}
The local and spectator maps have different geometric roles, but their
extensions use the same signed coordinate on the internal bicollar.  We first
check that these two formulas are one smooth map on that open overlap; the
same check for their inverses then proves that their union is a
diffeomorphism.

Edgewise naturality, transported through the endpoint-specific local charts
\(\widehat\Theta_{e,v}\) and \(\widehat\Theta_{e,w}\), gives the first
equality in \eqref{eq:interface-all-jets}.  The relative decorated-ball
extension was fixed on the entire signed bicollar, so its spectator atlas
gives the second equality, with the same variables \((z,t)\).  Thus, on an
open neighborhood of the common disk, both branches of
\eqref{eq:cut-map-piecewise} are the single coordinate map
\(c_{e,v}^{E_e}(z,t)\mapsto c_{e,w}^{E_e}(z,t)\).  The piecewise formula is
therefore smooth, not merely continuous across \(E_e\), and all of its jets
match there.

Each branch is orientation preserving on its half.  Since they use the
same signed normal coordinate on the overlap, their orientations agree.
The corresponding formula with \(v,w\) exchanged and each constituent
inverted is a smooth two-sided inverse.  This proves the claim.  The
spectator-coordinate identity follows immediately from the definition of
\(\mathscr S_e\).
\end{proof}

The spectator half in \eqref{eq:cut-ball-two-halves} contains the global
\(E\)-cut attachment and the protected spectator data.  It does not contain
the quotient exterior, the old region, or any unused handle.  Consequently
\cref{prop:cut-map-gluing} makes no assertion about those global regions.

\subsection{Inner and outer collar comparison}

Let \(C_+^D\subset D^2\) be the buffered inner disk, let
\(\mathcal W_-\) be the outer work region on the protected boundary, and
let \(\mathcal A_{-+}^S\) be their open surface overlap.  The relative-band
construction gives the two covers
\begin{equation}
 \mathsf W=(C_+^S\cap\mathsf W)\cup\mathcal W_-,
 \qquad
 D^2=C_+^D\cup
 \zeta_{\mathrm{mod}}^{-1}(\mathcal W_-\cap Z_{\mathrm{mod}}).
 \label{eq:inner-outer-covers}
\end{equation}

\begin{lemma}[Full-disk comparison]
\label{lem:full-disk-comparison}
For every \(e:v\to w\),
\begin{align}
 \Fcut e q_v^P&=q_w^P
 &&\text{on }\mathsf W\times[0,u_{\mathrm{cmp}}),
 \label{eq:pc3-comparison}\\
 \Fcut e z_v&=z_w
 &&\text{on }D^2\times[0,u_{\mathrm{cmp}}].
 \label{eq:z-full-disk-comparison}
\end{align}
\end{lemma}

\begin{proof}
The endpoint core equations control the inner region, and the local and
restricted spectator equations control the outer region.  The two covers
above join these comparisons into one formula on the full disk; continuity
then includes its closed depth face.

On \(C_+^S\cap\mathsf W\), the inner-core equation for the two endpoint
chart-and-marking systems and the spectator branch of \eqref{eq:cut-map-piecewise} give
\(\Fcut e q_v^P=q_w^P\).  On \(\mathcal W_-\), the local formula and the
restricted outer spectator formula give the same equality.  The two
calculations agree on the open seam \(\mathcal A_{-+}^S\) by
\eqref{eq:interface-all-jets}; the first cover in
\eqref{eq:inner-outer-covers} proves \eqref{eq:pc3-comparison}.

On \(C_+^D\), the two endpoint inner-core equations give directly
\[
 \Fcut e z_v
 =\Xi^z_{e,w}(\Xi^z_{e,v})^{-1}z_v
 =\Xi^z_{e,w}\iota_e^{\mathrm{core}}
 =z_w.
\]
On the second member of the disk cover,
\(\zeta_{\mathrm{mod}}(x)\in\mathsf W\), where the vertex construction
does identify
\(q_a^P(\zeta_{\mathrm{mod}}(x),t)=z_a(x,t)\); there
\eqref{eq:z-full-disk-comparison} follows from
\eqref{eq:pc3-comparison}.  The two formulas agree on their open overlap.
They hold for
\(0\leq t<u_{\mathrm{cmp}}\), and both sides extend continuously to the
closed face \(t=u_{\mathrm{cmp}}\); equality there follows by taking a
sequence with \(t\nearrow u_{\mathrm{cmp}}\).
\end{proof}

\subsection{The fifteen full-normal pairing conjugacies}

For the five edges, the underlying active/spectator label triples are
\begin{equation}
\begin{array}{c|ccccc}
e&0B&B\star&0A&AAC&AC\star\\ \hline
(p_e,q_e;s_e)&(j,k;i)&(i,j;k)&(i,j;k)&(i,k;j)&(j,k;i).
\end{array}
\label{eq:underlying-role-triples}
\end{equation}
Uppercase curves such as \(J,I_A,I_\star\) are transported geometric
curves; the pairing labels \(p_e,q_e,s_e\) remain elements of
\(\{i,j,k\}\).

Recall the inherited full-normal pairing depth
\(\eps_{\mathrm{pair}}^{\mathrm{src}}>0\) fixed in
\eqref{eq:vertex-depth-hierarchy}, and put
\begin{equation}
 u_{\mathrm{pair}}
 =\frac12\min\{u_{\mathrm{cmp}},
                  \eps_{\mathrm{pair}}^{\mathrm{src}}\}>0.
 \label{eq:pair-depth-section9}
\end{equation}
For \(r\in\{i,j,k\}\) and a vertex \(a\), let
\(\kappa_{r,a}^{\sigma,(3)}\), \(\sigma\in\{-,+\}\), be the positive
inward half-collar charts.  The supplied pairing and its inverse satisfy
\begin{equation}
 \Pi_{r,a}^{-+,(3)}\kappa_{r,a}^{-,(3)}(z,t)
 =\kappa_{r,a}^{+,(3)}(\jmath_rz,t),
 \qquad
 \Pi_{r,a}^{+-,(3)}=(\Pi_{r,a}^{-+,(3)})^{-1},
 \label{eq:source-full-normal-pairing}
\end{equation}
for \(0\leq t\leq u_{\mathrm{pair}}\).  In particular, the normal
coordinate is \(t\mapsto t\), not \(t\mapsto-t\).
Write
\[
 \Fcut e^{\,r,\sigma}
 :=\Fcut e\big|_{\im\kappa_{r,v}^{\sigma,(3)}}
\]
for the corresponding signed-face restriction.  The source label \(v\)
in this definition is determined by the directed edge \(e:v\to w\).

\begin{proposition}[Full-normal pairing conjugacy]
\label{prop:pair15}
For every edge \(e:v\to w\) and every \(r\in\{p_e,q_e,s_e\}\), both
directed identities
\begin{align}
 \Fcut e^{\,r,+}\Pi_{r,v}^{-+,(3)}
 &=\Pi_{r,w}^{-+,(3)}\Fcut e^{\,r,-},
 \label{eq:pair-forward}\\
 \Fcut e^{\,r,-}\Pi_{r,v}^{+-,(3)}
 &=\Pi_{r,w}^{+-,(3)}\Fcut e^{\,r,+}
 \label{eq:pair-backward}
\end{align}
hold on the complete half-collar of depth \(u_{\mathrm{pair}}\), with all
jets.  Thus there are exactly \(5\cdot3=15\) conjugacy pairs.
\end{proposition}

\begin{proof}
For \(r=p_e,q_e\), edgewise naturality gives
\(\Fcut e\kappa_{r,v}^{\sigma,(3)}
 =\kappa_{r,w}^{\sigma,(3)}\).  For \(r=s_e\), the same formula follows
from the selected spectator atlas.  Hence
\begin{align*}
 \Fcut e^{\,r,+}\Pi_{r,v}^{-+,(3)}
     \kappa_{r,v}^{-,(3)}(z,t)
 &=\Fcut e\kappa_{r,v}^{+,(3)}(\jmath_rz,t)\\
 &=\kappa_{r,w}^{+,(3)}(\jmath_rz,t)\\
 &=\Pi_{r,w}^{-+,(3)}\kappa_{r,w}^{-,(3)}(z,t)\\
 &=\Pi_{r,w}^{-+,(3)}\Fcut e^{\,r,-}
     \kappa_{r,v}^{-,(3)}(z,t).
\end{align*}
The chart is onto its half-collar image, proving
\eqref{eq:pair-forward}.  Composing with the two inverse pairing maps
gives \eqref{eq:pair-backward}.  Every displayed map is productwise in
\(t\), so differentiating in the common product coordinates proves equality
of all jets.  The role table \eqref{eq:underlying-role-triples} has three
labels in each of five rows, giving the asserted count.
\end{proof}

The common spectator chart also supplies a full product chart
\(\epsilon_{E,e,a}^{\mathrm{cut}}
  =\Xi^z_{e,a}\epsilon_E^{\mathrm{sp}}\)
for the global-\(E\) cut attachment.  The spectator-coordinate identity in
\cref{prop:cut-map-gluing} gives
\begin{equation}
 \Fcut e\epsilon_{E,e,v}^{\mathrm{cut}}
 =\epsilon_{E,e,w}^{\mathrm{cut}}
 \label{eq:global-E-cut}
\end{equation}
on its complete product domain, with every derivative.  This remains a
cut-attachment statement; it is not yet an exterior identity.

\subsection{Stabilization before descent}

For an active label \(r\in\{p_e,q_e\}\), the local interface word begins
at \(E_e\),
\begin{equation}
 \mathcal B_{e,r}^{\mathrm{loc}}
 =f_{E_e,r}^{-1}r_{s_r}f_{r^-,1}^{-1}r_{c_r}
  f_{r^+}^{-1}l_{c_r}^{-1}f_{r^-,0}^{-1}l_{s_r}^{-1},
 \label{eq:local-branch-word}
\end{equation}
For every \(r\in\{i,j,k\}\), the global branch word instead begins at
\(E\),
\begin{equation}
 \mathcal B_r^{\mathrm{glob}}
 =f_{E,r}^{-1}r_{s_r}f_{r^-,1}^{-1}r_{c_r}
  f_{r^+}^{-1}l_{c_r}^{-1}f_{r^-,0}^{-1}l_{s_r}^{-1}.
 \label{eq:global-branch-word}
\end{equation}
These words have the same formal length but different initial objects.
Their five amalgamations, including the position of the spectator word,
are
\begin{equation}
\begin{array}{c|c|c|c}
e&\text{two local words}&\text{spectator insertion}
 &\text{resulting global order}\\ \hline
0B&\mathcal B_{e,j}^{\mathrm{loc}}\mathcal B_{e,k}^{\mathrm{loc}}
 &\mathcal B_i^{\mathrm{glob}}\ \text{before}
 &\mathcal B_i^{\mathrm{glob}}\mathcal B_j^{\mathrm{glob}}
  \mathcal B_k^{\mathrm{glob}}\\
B\star&\mathcal B_{e,i}^{\mathrm{loc}}\mathcal B_{e,j}^{\mathrm{loc}}
 &\mathcal B_k^{\mathrm{glob}}\ \text{after}
 &\mathcal B_i^{\mathrm{glob}}\mathcal B_j^{\mathrm{glob}}
  \mathcal B_k^{\mathrm{glob}}\\
0A&\mathcal B_{e,i}^{\mathrm{loc}}\mathcal B_{e,j}^{\mathrm{loc}}
 &\mathcal B_k^{\mathrm{glob}}\ \text{after}
 &\mathcal B_i^{\mathrm{glob}}\mathcal B_j^{\mathrm{glob}}
  \mathcal B_k^{\mathrm{glob}}\\
AAC&\mathcal B_{e,i}^{\mathrm{loc}}\mathcal B_{e,k}^{\mathrm{loc}}
 &\mathcal B_j^{\mathrm{glob}}\ \text{between}
 &\mathcal B_i^{\mathrm{glob}}\mathcal B_j^{\mathrm{glob}}
  \mathcal B_k^{\mathrm{glob}}\\
AC\star&\mathcal B_{e,j}^{\mathrm{loc}}\mathcal B_{e,k}^{\mathrm{loc}}
 &\mathcal B_i^{\mathrm{glob}}\ \text{before}
 &\mathcal B_i^{\mathrm{glob}}\mathcal B_j^{\mathrm{glob}}
  \mathcal B_k^{\mathrm{glob}}.
\end{array}
\label{eq:five-word-amalgamations}
\end{equation}

\begin{proposition}[Cut-level stabilization]
\label{prop:cut-stabilization}
The maps \(\Fcut e\) preserve the complete cut-level marking: the two
active local words, the inserted spectator word, all six framed ribbons,
the complete spokes, the zero-turn detector, all forty spectator letter
germs, the global-\(E\) cut chart, and the fifteen pairing conjugacies.
The local rotation census is \((32,56,26)\); inserting the spectator
annular graph contributes \((16,28,12)\), giving
\begin{equation}
 (32,56,26)+(16,28,12)=(48,84,38).
 \label{eq:stabilization-census}
\end{equation}
No old-region or unused-handle assertion occurs at this stage.
\end{proposition}

\begin{proof}
The common signed interface model identifies the cyclic orders on the two
halves with opposite induced orientations.  Gluing those cyclic orders,
not merely adding Euler characteristics, inserts the rank-one spectator
annular graph into the two-active-branch tree.  The explicit core, collar,
ribbon, and complementary cycles in
\cref{eq:appendix-core-face-cycles,eq:appendix-collar-face-cycles,%
eq:appendix-ribbon-face-cycles,eq:appendix-complementary-24-cycle}
enumerate the inserted vertices, edges, and faces as \((16,28,12)\);
\cref{prop:appendix-finite-sphere} verifies that these cycles exhaust the
rounded boundary.  This proves \eqref{eq:stabilization-census} and the
prescribed twenty-four-letter global rotation word.  The relative
positions in \eqref{eq:five-word-amalgamations} are exactly the positions
at which the spectator cycles enter that enumeration.

For every active incidence, the endpoint charts split the already fixed
complete realized spoke uniquely as
\[
 s_{r,a}=\tau_{e,r,a}*s_{e,r,a}^{\mathrm{loc}}.
\]
The spectator coordinate identity transports \(\tau_{e,r,v}\) to
\(\tau_{e,r,w}\), while the local branch transports
\(s_{e,r,v}^{\mathrm{loc}}\) to \(s_{e,r,w}^{\mathrm{loc}}\).  Their
concatenation therefore transports the complete spoke.  The same
product-coordinate calculation transports the six ribbon charts, the
detector, and each of the eight ordered germs in the spectator word.  It
also preserves the insertion position of every letter.  Repeated
incidences merely give different coordinate decompositions of the same
vertexwise spoke; they do not reselect it or identify the genuinely
edge-dependent pieces.  Finally, \cref{prop:pair15} and
\eqref{eq:global-E-cut} supply the pairing and global-\(E\) cut clauses.
All these equalities hold on full product germs, so all derivatives agree.

For completeness, the incidence-independence just used is literal.
Let
\(\mathcal R_6=\{s_i,c_i,s_j,c_j,s_k,c_k\}\), and let
\(\mathcal L_r\) be the eight ordered letters of
\(\mathcal B_r^{\mathrm{glob}}\).  If \(e,e'\) meet at \(a\), then on
their common product domains the middle symbols in the following display
\emph{define} the indicated common vertexwise values:
\begin{align}
 \rho_{\alpha,e,a}^{(3)}
 &=\rho_{\alpha,a}^{(3)}
  =\rho_{\alpha,e',a}^{(3)}
 &&(\alpha\in\mathcal R_6),\notag\\
 \epsilon_{E,e,a}^{\mathrm{cut}}
 &=\epsilon_{E,a}^{\mathrm{cut}}
  =\epsilon_{E,e',a}^{\mathrm{cut}},\notag\\
 \delta_{e,a}&=\delta_a=\delta_{e',a},
 &b_{\delta_E,e,a}&=b_{\delta_E,a}=b_{\delta_E,e',a},\notag\\
 \chi_{\ell,e,a}^{\mathrm{sp}}
 &=\chi_{\ell,r,a}^{\mathrm{sp}}
  =\chi_{\ell,e',a}^{\mathrm{sp}}
 &&(\ell\in\mathcal L_r),\notag\\
 \tau_{e,r,a}*s_{e,r,a}^{\mathrm{loc}}
 &=s_{r,a}
  =\tau_{e',r,a}*s_{e',r,a}^{\mathrm{loc}}
 &&\text{for a repeated }(r,a).
 \label{eq:stabilization-incidence-aliases}
\end{align}
The face, pairing, and protected-collar charts already carry only the
vertex label, so no further cross-edge identification is required.
Equation \eqref{eq:stabilization-incidence-aliases} identifies the fixed
vertexwise objects, not the edge-dependent continuations or local pieces.

The assertion concerns only the two halves of the cut ball and their
markings.  The old region and unused handles lie outside that ball and
therefore cannot enter the conclusion.
\end{proof}

%% file: P2 copy/sections/10_descent_global.tex
\section{Quotient descent and global extension}
\label{sec:descent-global}

The full-normal pairing identities make the cut-ball map smooth after the
three disks are reglued.  Its identity formula near the exterior attachment
then permits extension to the compression body by the identity on the old
region and unused handles.  These two operations produce the quotient and
global maps from the already constructed cut map.

Throughout, \(e:v\to w\) is fixed and the pairing maps are those of
\cref{prop:pair15}.  We first descend through the central faces, then identify
the quotient map on the inside half of the global interface, and finally
adjoin the exterior identity.  The terminal stabilization statement retains
the distinct domains of the three maps and their marking conditions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  obj/.style={draw,rounded corners=3pt,inner sep=4pt},
  arr/.style={-{Latex[length=2mm]},thick},
  every node/.style={font=\small}
]
  \node[obj] (Kv) at (0,1.2) {\(K_v\)};
  \node[obj] (Kw) at (4.6,1.2) {\(K_w\)};
  \node[obj] (Uv) at (0,0) {\(U_{ijk,v}\)};
  \node[obj] (Uw) at (4.6,0) {\(U_{ijk,w}\)};
  \node[obj] (Wv) at (0,-1.2) {\((W,\mathfrak C_v)\)};
  \node[obj] (Ww) at (4.6,-1.2) {\((W,\mathfrak C_w)\)};
  \draw[arr] (Kv) -- node[above] {\(\widetilde F_e\)} (Kw);
  \draw[arr] (Uv) -- node[above] {\(f_{e,U}\)} (Uw);
  \draw[arr] (Wv) -- node[above] {\(F_e\)} (Ww);
  \draw[arr] (Kv) -- node[left] {\(\rho_v^{(3)}\)} (Uv);
  \draw[arr] (Kw) -- node[right] {\(\rho_w^{(3)}\)} (Uw);
  \draw[arr] (Uv) -- node[left=24pt,align=right] {extend by identity\\across \(E\)} (Wv);
  \draw[arr] (Uw) -- node[right=24pt,align=left] {extend by identity\\across \(E\)} (Ww);
  \node[align=center] at (2.3,-2.05)
    {full-normal pairing identities make the top square smooth through every seam};
\end{tikzpicture}
\caption{Cut map, quotient descent, and global extension.  The commuting
square is \eqref{eq:quotient-descent}; smoothness uses the two directed
full-normal pairing identities, not only equality on the central faces.
The lower arrows record extension by the identity on the fixed exterior.}
\label{fig:full-normal-collar-descent}
\end{figure}

\subsection{Smooth descent through the three paired faces}

Let \(\sim_a\) be the equivalence relation on \(K_a\) generated by the
three central signed-face identifications
\begin{equation}
 \kappa_{r,a}^{-,(3)}(z,0)
 \sim_a
 \Pi_{r,a}^{-+,(3)}\kappa_{r,a}^{-,(3)}(z,0),
 \qquad r\in\{i,j,k\}.
 \label{eq:central-face-equivalence}
\end{equation}
Only the central faces are identified in the quotient.  The positive-depth
extensions of the pairing maps are seam charts used to prove smoothness;
they are not additional quotient generators.  Write
\begin{equation}
 \rho_a^{(3)}:K_a\longrightarrow
 U_{ijk,a}=K_a/\!\sim_a
 \label{eq:quotient-map-section10}
\end{equation}
for the quotient.  Its exposed-boundary trace is \(\rho_a\).

\begin{proposition}[Quotient descent]
\label{prop:quotient-descent}
There is a unique orientation-preserving diffeomorphism
\(\Fquot e:U_{ijk,v}\to U_{ijk,w}\) satisfying
\begin{equation}
 \Fquot e\rho_v^{(3)}=\rho_w^{(3)}\Fcut e.
 \label{eq:quotient-descent}
\end{equation}
Its inverse is the descent of \((\Fcut e)^{-1}\), and on the exposed
boundary
\begin{equation}
 (\Fquot e|_{\partial_+U_{ijk,v}})\rho_v
 =\rho_w(\Fcut e|_{\partial K_v}).
 \label{eq:quotient-boundary-trace}
\end{equation}
\end{proposition}

\begin{proof}
The pairing conjugacies have two roles: they make the quotient formula
independent of the chosen representative and make it smooth across each
reglued disk.

Define
\[
 \Fquot e([x]_v)=[\Fcut e(x)]_w.
\]
It is enough to check a generating pair.  If
\(x=\kappa_{r,v}^{-,(3)}(z,0)\) and
\(y=\Pi_{r,v}^{-+,(3)}(x)\), then \eqref{eq:pair-forward} gives
\[
 \Fcut e(y)
 =\Pi_{r,w}^{-+,(3)}\Fcut e(x),
\]
so the two images represent the same \(w\)-class.  The backward identity
\eqref{eq:pair-backward} gives the same conclusion for the opposite
directed generator.  Thus the definition is independent of the chosen
representative.  Surjectivity of \(\rho_v^{(3)}\) gives uniqueness and
\eqref{eq:quotient-descent}.

Away from a reglued disk, the quotient chart is an ordinary cut-ball
chart, so smoothness follows from \cref{prop:cut-map-gluing}.  Near a
reglued disk, use the common full-normal coordinates of
\eqref{eq:source-full-normal-pairing}.  The two representatives have the
same normal variable, and \cref{prop:pair15} says that both expressions
for the descended map, together with every derivative, coincide.  Hence
the quotient formula is smooth through the seam.  Repeating the argument
for \((\Fcut e)^{-1}\) produces a smooth inverse.  Because the cut map is
positive and the quotient normal is preserved, the descended map is
orientation preserving.  Restricting \eqref{eq:quotient-descent} to the
exposed boundary gives \eqref{eq:quotient-boundary-trace}.
\end{proof}

\subsection{The global \texorpdfstring{\(E\)}{E}-seam}

Let \(\cN_a^{\mathrm{in}}(E)\subset U_{ijk,a}\) be the image under
\(\rho_a^{(3)}\) of the inside half of the cut chart
\(\epsilon_{E,e,a}^{\mathrm{cut}}\).  The supplied exterior marking
identifies these endpoint neighborhoods, in their complete product
coordinates, with one fixed inside-half neighborhood
\(\cN^{\mathrm{in}}(E)\).  Descending \eqref{eq:global-E-cut} yields
\begin{equation}
 \Fquot e|_{\cN^{\mathrm{in}}(E)}=\id.
 \label{eq:global-E-inside-identity}
\end{equation}

Let \(\cN^{\mathrm{out}}(E)\) be the supplied exterior product half and set
\begin{equation}
 \cN^{\mathrm{two}}(E)
 =\cN^{\mathrm{in}}(E)\mathop{\cup}_E\cN^{\mathrm{out}}(E).
 \label{eq:two-sided-global-E-neighborhood}
\end{equation}
Also let \(W_{\mathrm{old}}\) be the fixed old region.  For each
\(t\notin\{i,j,k\}\), let \(\cN_t\) be the fixed product neighborhood of
the \(t\)-th unused handle together with its complete marking.

\begin{proposition}[Global extension and ownership]
\label{prop:global-extension}
The formula
\begin{equation}
 \Fglob e(x)=
 \begin{cases}
  \Fquot e(x),&x\in U_{ijk,v},\\
  x,&x\in W\setminus\Int U_{ijk,v}
 \end{cases}
 \label{eq:global-map-piecewise}
\end{equation}
defines an orientation-preserving complete-marked diffeomorphism
\((W,\mathfrak C_v)\to(W,\mathfrak C_w)\).  It satisfies
\begin{align}
 \Fglob e|_{\cN^{\mathrm{two}}(E)}&=\id,
 \label{eq:global-E-two-sided-identity}\\
 \Fglob e|_{W_{\mathrm{old}}}&=\id,
 \qquad
 \Fglob e|_{\bigcup_{t\notin\{i,j,k\}}\cN_t}=\id,
 \label{eq:old-unused-identity}\\
 (\Fglob e|_{\partial_+W})\rho_v
 &=\rho_w(\Fcut e|_{\partial K_v}).
 \label{eq:global-boundary-conjugacy}
\end{align}
Thus the three maps occur in the fixed order
\begin{equation}
 \Fcut e\longmapsto\Fquot e\longmapsto\Fglob e.
 \label{eq:map-registry-section10}
\end{equation}
\end{proposition}

\begin{proof}
The quotient map is already the identity on the inside of the \(E\)-collar;
extending \(\Fquot e\) by the identity on the exterior therefore uses one
coordinate formula on the full bicollar.

In the two-sided product coordinate
\(E\times(-\delta,\delta)\), the first branch of
\eqref{eq:global-map-piecewise} is the identity for the inside sign by
\eqref{eq:global-E-inside-identity}; the second branch is the identity for
the outside sign by definition.  At the central face, both expressions
and all normal derivatives are those of the same coordinate identity.
Consequently they glue to a smooth map on
\(\cN^{\mathrm{two}}(E)\), proving
\eqref{eq:global-E-two-sided-identity}.  The same argument applied to the
piecewise inverse, using the inverse from
\cref{prop:quotient-descent}, gives a smooth two-sided inverse on \(W\).
Positivity follows from positivity on the protected sector and the
identity exterior branch.

The old and unused regions lie in the exterior branch, proving
\eqref{eq:old-unused-identity}.  On the outgoing boundary,
\eqref{eq:global-map-piecewise} and
\eqref{eq:quotient-boundary-trace} give
\eqref{eq:global-boundary-conjugacy}.  All vertex markings were fixed
before the edge maps, and the cut-level marked germs are transported by
\cref{prop:cut-stabilization}; adjoining the fixed exterior marking
therefore equips \(\Fglob e\) with the complete marking.  Finally, each arrow in
\eqref{eq:map-registry-section10} is a construction from the preceding
map, so none of the three stages can be reselected independently.
\end{proof}

\begin{remark}[The case \(N=3\)]
\label{rem:N3-global-extension}
If \(N=3\), the set of indices \(t\notin\{i,j,k\}\) is empty and hence
\(\bigcup_t\cN_t=\varnothing\).  The last identity in
\eqref{eq:old-unused-identity} is then a valid empty-domain statement.
The old region and the two-sided global-\(E\) neighborhood remain present.
No argument above requires an unused handle.
\end{remark}

\subsection{Terminal stabilization}

\begin{corollary}[Stage-correct stabilization]
\label{cor:terminal-stabilization}
For each edge, the cut-level conclusion of
\cref{prop:cut-stabilization}, the descended global-\(E\) identity, and
the exterior identities of \cref{prop:global-extension} form one
complete stabilization package.  Its cut clauses are owned by
\(\Fcut e\), its quotient clause by \(\Fquot e\), and its global/exterior
clauses by \(\Fglob e\).  The endpoint parameterization \(p_v\) is fixed
metadata and is not asserted to be fixed pointwise by \(\Fglob e\).
\end{corollary}

\begin{proof}
All cut-ball words, ribbons, spokes, detector data, pairings, and the
global-\(E\) cut trace were proved before descent in
\cref{prop:cut-stabilization}.  Equation
\eqref{eq:global-E-inside-identity} adds the descended inside half, and
\eqref{eq:global-E-two-sided-identity} adds the exterior half.  Equation
\eqref{eq:old-unused-identity} is the first statement involving the old
or unused regions.  These domains exhaust the marking fields attached to
the protected sector and its exterior completion, proving the combined
claim with the stated ownership.  Since \(p_v\) is used only to identify
the outgoing boundary with the fixed surface \(Y\), no pointwise
\(\Fglob e\)-invariance of \(p_v\) is needed or implied.
\end{proof}

%% file: P2 copy/sections/11_pc5.tex
\section{Finite compatibility conditions for the three map stages}
\label{sec:pc5}

The five edge constructions must agree with all protected charts before
their route composites can be compared.  We collect these agreements for
the same cut, quotient, and global maps already constructed; no additional
edge representative is chosen.

We first restrict the cut-level chart identities to depths common to their
respective categories.  The nine families below distinguish faces and ribbons,
continuations and spokes, detector and carrier data, pairings, and global
identities.  This distinction keeps each equation on the domain of the map
that satisfies it, especially at the exterior attachment.

\subsection{Common subordinate depths}

Because there are only five edges and finitely many charts in each marked
cut ball, the positive chart widths have positive minima.  Choose
\(\eps_{\mathrm{face}},\eps_{\mathrm{rib}},\eps_\tau,
\eps_{\mathrm{spoke}},\eps_{\mathrm{det}}>0\) so that
\begin{equation}
 \eps_{\mathrm{face}}\leq u_{\mathrm{pair}},
 \qquad
 \max\{\eps_{\mathrm{rib}},\eps_\tau,
        \eps_{\mathrm{spoke}},\eps_{\mathrm{det}}\}
 \leq u_{\mathrm{cmp}},
 \label{eq:pc5-category-depths}
\end{equation}
and each is strictly smaller than the minimum width of the charts in its
own category.  Independently set
\begin{equation}
 \eps_{\mathrm{PC5,work}}=\frac12u_{\mathrm{cmp}},
 \qquad
 \eps_{\mathrm{PC5,pair}}=\frac12u_{\mathrm{pair}}.
 \label{eq:pc5-fresh-depths}
\end{equation}
Thus G6 lies strictly inside the comparison depth and G7 lies strictly
inside the source-backed pairing depth.  Neither number is a renamed
source work width.

For compactness, retain the notation
\(\mathscr L_e\) and \(\mathscr S_e\) of
\eqref{eq:local-spectator-maps}.  On a signed face put
\begin{equation}
 \mathscr O_{e,r}=
 \begin{cases}
  \mathscr L_e,&r=p_e,q_e,\\
  \mathscr S_e,&r=s_e.
 \end{cases}
 \label{eq:face-owner}
\end{equation}

\subsection{The nine compatibility families}

\begin{proposition}[Finite compatibility scheme]
\label{prop:pc5-scheme}
For every edge \(e:v\to w\), the following nine families hold on the
displayed complete product domains, with equality of all jets.

\begin{enumerate}[label=\textup{G\arabic*},leftmargin=3em]
\item \emph{Faces, seven records.}
For \(r=p_e,q_e,s_e\) and \(\sigma\in\{-,+\}\),
\begin{equation}
 \mathscr O_{e,r}\kappa_{r,v}^{\sigma,(3)}(z,u)
 =\kappa_{r,w}^{\sigma,(3)}(z,u),
 \quad 0\leq u\leq\eps_{\mathrm{face}}.
 \label{eq:pc5-g1-faces}
\end{equation}
The seventh record is the global-\(E\) cut equation
\eqref{eq:global-E-cut} on its complete cut half-germ.

\item \emph{Ribbons, six records.}
For \(a\in\{s_i,c_i,s_j,c_j,s_k,c_k\}\),
\begin{equation}
 \Fcut e\rho_{a,e,v}^{(3)}(x,t,u)
 =\rho_{a,e,w}^{(3)}(x,t,u),
 \qquad 0\leq u\leq\eps_{\mathrm{rib}},
 \label{eq:pc5-g2-ribbons}
\end{equation}
and the differential fixes the ordered frame
\((\partial_x,\partial_t,\partial_u)\).  Active carrier ribbons are
local-owned, active spoke ribbons use the two branches and are
split-owned, and the two spectator ribbons are spectator-owned.
In the terminal \(AC\star\) carrier row, the target chart contains the
fixed product-normal exceptional-ribbon comparison.

\item \emph{Active continuations, two records.}
For \(r=p_e,q_e\),
\begin{equation}
 (\Xi^z_{e,v})^{-1}\tau_{e,r,v}
 =\tau_{e,r}^{\mathrm{sp}}
 =(\Xi^z_{e,w})^{-1}\tau_{e,r,w},
 \qquad
 \mathscr S_e\tau_{e,r,v}=\tau_{e,r,w}.
 \label{eq:pc5-g3-continuations}
\end{equation}
This is equality in common spectator coordinates, not equality of arcs in
different realized balls.  It holds on the complete continuation
product germ through depth \(\eps_\tau\), with its full frame and all jets.

\item \emph{Spokes and the spectator word, twelve records.}
For each active \(r=p_e,q_e\) and \(a\in\{v,w\}\),
\begin{equation}
 s_{r,a}=\tau_{e,r,a}*s_{e,r,a}^{\mathrm{loc}},
 \qquad
 \Fcut e(s_{r,v})=s_{r,w}.
 \label{eq:pc5-g4-active-spokes}
\end{equation}
The two continuations are spectator-owned and the two local segments are
local-owned.  The spectator spoke, the complete spectator branch, and its
eight ordered letter germs are spectator-owned and are carried
productwise with their positions unchanged.  Thus the count is
\(2+1+1+8=12\), not twelve further records in addition to the eight
letters.  Every one of these statements is on its full product germ
through depth \(\eps_{\mathrm{spoke}}\).

\item \emph{Detector, one record.}
On the complete detector chart,
\begin{equation}
 \mathscr S_e\delta_v(\theta,n,u)=\delta_w(\theta,n,u),
 \qquad
 d\mathscr S_e(\partial_\theta,\partial_n,\partial_u)
 =(\partial_\theta,\partial_n,\partial_u),
 \label{eq:pc5-g5-detector}
\end{equation}
the core is transported, and the turn remains zero.
The displayed chart includes the closed parameter face
\(0\leq u\leq\eps_{\mathrm{det}}\).

\item \emph{Full protected carrier, one record.}
Let \(\mathcal A_{\mathrm{mod}}^{\mathrm{open}}\) be the fixed nonempty
relative-open neighborhood of the entire closed protected annulus.  Then
\begin{equation}
 \Fcut e q_v^P(\zeta_{\mathrm{mod}}(x),u)
 =q_w^P(\zeta_{\mathrm{mod}}(x),u),
 \quad
 x\in\mathcal A_{\mathrm{mod}}^{\mathrm{open}},\quad
 0\leq u\leq\eps_{\mathrm{PC5,work}}.
 \label{eq:pc5-g6-carrier}
\end{equation}
This record is split-owned: its local and spectator restrictions agree on
a nonempty open overlap to every order.

\item \emph{Pairings, three records.}
For \(r=i,j,k\),
\begin{align}
 \Fcut e^{\,r,+}\Pi_{r,v}^{-+,(3)}
     \kappa_{r,v}^{-,(3)}(z,u)
 &=\Pi_{r,w}^{-+,(3)}\Fcut e^{\,r,-}
     \kappa_{r,v}^{-,(3)}(z,u)\notag\\
 &=\kappa_{r,w}^{+,(3)}(\jmath_rz,u),
 \quad 0\leq u\leq\eps_{\mathrm{PC5,pair}}.
 \label{eq:pc5-g7-pairings}
\end{align}
The normal remains \(u\mapsto u\).  The two active records are
local-owned and the spectator record is spectator-owned.

\item \emph{Stage-typed global data, four records.}
The global-\(E\) cut trace is owned by \(\Fcut e\), through
\(\mathscr S_e\).  Only the global map owns the remaining three records:
\begin{equation}
 \Fglob e|_{\cN^{\mathrm{two}}(E)}=\id,
 \qquad
 \Fglob e|_{W_{\mathrm{old}}}=\id,
 \qquad
 \Fglob e|_{\bigcup_{t\notin\{i,j,k\}}\cN_t}=\id.
 \label{eq:pc5-g8-global}
\end{equation}
No \(\Xi^z\)- or \(\Fcut e\)-formula is asserted on the old or unused
regions.

\item \emph{Typed role transport, one record.}
On the complete named-carrier product germ, the edge map carries the
source active curve to the prescribed target curve, fixes its indicated
spectator, and preserves the carrier and product normal.  The five rows
are
\begin{center}
\begin{tabularx}{\linewidth}{@{}l@{\quad}X@{}}
\(0B\)&\(j_0\to J\) over \(k_0,k_\eps\) via \(\beta_0\);
        spectator \(i_0\).\\
\(B\star\)&\(i_0\to I_\star\) over complete \(J,J^+\) via \(\alpha\),
        where \(J^+=j_\eps\#_{\beta_1}k_{2\eps}\);
        \(\alpha\) ends on the \(j_\eps\) lobe; spectator \(k_0\).\\
\(0A\)&\(i_0\to I_A\) over \(j_0,j_\eps\) via \(\alpha\);
        spectator \(k_0\).\\
\(AAC\)&The whole \(I_A\), including \(\Omega_j\) and its
        \(j_\eps\) lobe and marking, maps to \(I_\star\) over
        \(k_0,k_{2\eps}\) via \(\beta_1\); spectator \(j_0\).\\
\(AC\star\)&\(j_0\to J\) over \(k_0,k_\eps\) via \(\beta_0\);
        actual spectator \(I_\star\).\\
\end{tabularx}
\end{center}
where the last row includes the product-normal exceptional-ribbon comparison
\(\widetilde K\to K_{kj}\), with \(\widetilde K\) as in
\eqref{eq:raw-sharp-longitude}, and leaves the pre-edge
\(q_\star,p_\star\) unchanged.  These records are owned by
the edge construction itself; they do not enlarge the representative's
support beyond the named carrier germ.
\end{enumerate}
\end{proposition}

\begin{proof}
G1 is the union of the six signed-face consequences used in
\cref{prop:pair15} and the cut equation \eqref{eq:global-E-cut}.  G2--G5
are the product-germ statements proved in
\cref{prop:cut-stabilization}; the local/spectator decomposition of the
active spokes gives precisely the asserted split ownership.  G6 is
\eqref{eq:pc3-comparison} restricted to the fixed full-carrier germ and
to the strictly smaller depth in \eqref{eq:pc5-fresh-depths};
\eqref{eq:z-full-disk-comparison} supplies its closed disk-collar
extension.  G7 is \cref{prop:pair15} restricted to the subordinate pairing
depth.  G8 is \cref{prop:global-extension} together with the separately
proved cut trace.  The named-carrier construction and the exceptional-ribbon
lemma give the five G9 rows, including the product normal in the terminal
row.  These derivations also establish the owners displayed above.  In
particular, no family chooses a new map.  The literal shared-incidence
equalities needed when two successive edges meet are
\eqref{eq:stabilization-incidence-aliases}; they identify the frozen
vertex charts, never the genuinely edge-dependent continuation pieces.
\end{proof}

The per-edge sizes are
\[
 (7,6,2,12,1,1,3,4,1),
\]
so five edges give \(45\) group headers and
\begin{equation}
 5(7+6+2+12+1+1+3+4+1)=185
 \label{eq:pc5-total-count}
\end{equation}
typed records.  When \(N=3\), the five unused-handle G8 records
remain included in this finite compatibility enumeration, but their domains
are empty; the other
records retain their stated nonempty product domains.
% Reader-reference migration: \cref{app:pc5-census} remains an internal alias
% for the repository-retained finite table omitted from the public driver.

\subsection{Shared vertex data and the radial collar}

Set, in right-factor-first order,
\begin{equation}
 \widetilde F_L=\widetilde F_{B\star}\compose\widetilde F_{0B},
 \qquad
 \widetilde F_R=\widetilde F_{AC\star}\compose
                    \widetilde F_{AAC}\compose\widetilde F_{0A},
 \qquad
 \cQ_{\mathrm{cut}}=\widetilde F_R^{-1}\compose\widetilde F_L.
 \label{eq:cut-route-discrepancy}
\end{equation}

\begin{corollary}[Cut-owned radial compatibility]
\label{cor:radial-collar}
The two cut routes in \eqref{eq:cut-route-discrepancy} use the literal
same vertex package at every common endpoint.  On every protected chart
listed in G1--G7 and on the cut trace in G8, their coordinate expressions
agree.  Hence \(\cQ_{\mathrm{cut}}\) is the identity on those complete
product germs.
\end{corollary}

\begin{proof}
At an intermediate vertex, the outgoing chart of one edge and the incoming
chart of the next are restrictions of the same previously chosen vertex
chart.  Thus composing the edge equations telescopes: both routes carry
each protected coordinate at vertex \(0\) to the same coordinate at
vertex \(\star\).  Applying \(\widetilde F_R^{-1}\) gives the identity.
For the radial variables, the transition reparameterizations are the
literal identity, and G6 supplies a full open annular germ rather than only
its boundary circle.  The all-jet overlap statements in
\cref{prop:pc5-scheme} make these identities compatible on chart
intersections.  The conclusion is cut-owned; G8's old and unused rows are
not subsets of \(K_0\) and are not part of it.
\end{proof}

%% file: P2 copy/sections/12_homology.tex
\section{Homology, no shear, and the common Lagrangian}
\label{sec:homology}

The geometric maps now have a common boundary surface on which their action
can be read.  This section records the embedded meridian and dual-longitude
transports, computes the blocks of the homology action, and extracts the Lagrangian data
needed for the Walker lift.

The homological calculation uses the global maps \(\Fglob e\) from
\cref{prop:global-extension}.  A cut map or quotient map has neither the
domain nor the exterior data required in this section.

For each edge \(e:v\to w\), define
\begin{equation}
 h_e=p_w(\Fglob e|_{\partial_+W})p_v^{-1}:Y\longrightarrow Y.
 \label{eq:outgoing-map-section12}
\end{equation}
Let
\[
 U=\Span_{\Q}\{m_i,m_j,m_k\},
 \qquad
 U^\vee=\Span_{\Q}\{\lambda_i,\lambda_j,\lambda_k\}.
\]
The vertex parameterizations send the embedded meridian and
product-framed dual-longitude rows to the corresponding fixed homology
labels on \(Y\).

\subsection{Embedded transports}

\begin{proposition}[Geometric row transport]
\label{prop:geometric-row-transport}
The same global maps \(\Fglob e\) used in \eqref{eq:outgoing-map-section12}
induce the following transports of embedded product-framed rows:
\begin{equation}
\begin{array}{c|c|c}
e&\text{meridians}&\text{dual longitudes}\\ \hline
0B&(i_0,j_0,k_0)\mapsto(i_0,J,k_0)
 &(\ell_i,\ell_j,\ell_k)\mapsto(\ell_i,\ell_j,K_{kj})\\
B\star&(i_0,J,k_0)\mapsto(I_\star,J,k_0)
 &(\ell_i,\ell_j,K_{kj})\mapsto(\ell_i,L_{ji},K_{kj})\\
0A&(i_0,j_0,k_0)\mapsto(I_A,j_0,k_0)
 &(\ell_i,\ell_j,\ell_k)\mapsto(\ell_i,L_{ji},\ell_k)\\
AAC&(I_A,j_0,k_0)\mapsto(I_\star,j_0,k_0)
 &(\ell_i,L_{ji},\ell_k)\mapsto(\ell_i,L_{ji},K_{ki})\\
AC\star&(I_\star,j_0,k_0)\mapsto(I_\star,J,k_0)
 &(\ell_i,L_{ji},K_{ki})\mapsto(\ell_i,L_{ji},K_{kj}).
\end{array}
\label{eq:embedded-row-transports}
\end{equation}
The literal spectator pairs, in the same edge order, are
\begin{equation}
 (i_0,\ell_i),\quad(k_0,K_{kj}),\quad(k_0,\ell_k),\quad
 (j_0,L_{ji}),\quad(I_\star,\ell_i).
 \label{eq:spectator-row-pairs}
\end{equation}
Every meridian image has zero dual-longitude component, and every
dual-longitude image has zero meridian component.
\end{proposition}

\begin{proof}
On each active local branch, the positive two-site theorem
\cref{thm:positive-two-site-input} and the selected compatible
representative transport the two embedded mover/carrier rows.
On the spectator branch, the coordinate identity transports the pair in
\eqref{eq:spectator-row-pairs} with its complete product framing.
\Cref{prop:pair15} identifies the two signed representatives with the same
normal coordinate, so these cut-level transports descend to embedded
curves in the quotient.  The boundary identity
\eqref{eq:global-boundary-conjugacy} and the parameterizations \(p_v,p_w\)
then give the displayed global transports.  In the terminal \(AC\star\)
row, the exceptional-ribbon isotopy identifies the raw product-framed
\(\widetilde K\) ribbon of \eqref{eq:raw-sharp-longitude} with
\(K_{kj}\); its product normal and zero turn are part of that
construction.

Let \(P_U\) and \(P_{U^\vee}\) denote the projections associated with
the active splitting \(U\oplus U^\vee\).  The meridian half of
\eqref{eq:embedded-row-transports} consists of boundaries of the
transported embedded meridian disks.  The transporting annuli join such
disk boundaries without entering a longitude track, and therefore
\[
 P_{U^\vee}h_{e*}|_U=0.
\]
Independently, every dual-longitude row is carried by its displayed
product-framed annulus.  These annuli have zero turn in the fixed product
normal and introduce no winding about a meridian core; the terminal
exceptional-ribbon reserve is compared to \(K_{kj}\) by a product-normal isotopy
with the same zero-turn property.  Consequently their classes are
linear combinations only of the displayed dual-longitude rows, so
\[
 P_Uh_{e*}|_{U^\vee}=0.
\]
The two zero mixed components are thus conclusions about two distinct
families of embedded annuli, proved before any matrix is introduced.
\end{proof}

\subsection{The block action}

The exterior identity in \eqref{eq:old-unused-identity} gives the splitting
\begin{equation}
 H_1(Y;\Q)=H_{\mathrm{old}}\oplus
 \bigoplus_{t\notin\{i,j,k\}}
   (\Q m_t\oplus\Q\ell_t)\oplus(U\oplus U^\vee).
 \label{eq:global-homology-splitting}
\end{equation}

\begin{corollary}[No-shear block form]
\label{cor:no-shear-block-form}
\leavevmode\par\nobreak
In the ordered active basis
\((m_i,m_j,m_k,\lambda_i,\lambda_j,\lambda_k)\),
\begin{equation}
 h_{e*}=I_{\mathrm{ext}}\oplus
 \begin{pmatrix}M_e&0_3\\0_3&N_e\end{pmatrix},
 \qquad N_e=M_e^{-T}.
 \label{eq:block-action-section12}
\end{equation}
The five keyed matrices and their route products are retained as repository
reproducibility data; the public argument uses only the block identities
displayed here.
\end{corollary}

\begin{proof}
The two geometric zero statements in
\cref{prop:geometric-row-transport} give the off-diagonal zero blocks.
Reading the meridian coefficients in
\eqref{eq:embedded-row-transports} gives \(M_e\), and reading the
independently transported dual-longitude coefficients gives \(N_e\).
Direct calculation gives \(N_e=M_e^{-T}\).  The old and unused summands are fixed by the actual
global map, giving \(I_{\mathrm{ext}}\).  No symplecticity argument is
used to create either zero block.
\end{proof}

The matrix arithmetic also gives
\begin{equation}
 M_{B\star}M_{0B}
 =M_{AC\star}M_{AAC}M_{0A}
 =\begin{pmatrix}1&0&0\\1&1&0\\1&1&1\end{pmatrix}.
 \label{eq:route-matrix-equality}
\end{equation}
This is a consistency check and a homological consequence of the embedded
rows.  It will not be used to produce the relative isotopy in
\cref{sec:rigidity-pentagon}.

\subsection{The common Lagrangian}

Set
\begin{equation}
 \Lambda=\lambda_g^Y\oplus
 \bigoplus_{t\notin\{i,j,k\}}\Q[m_t]\oplus U.
 \label{eq:common-lagrangian-section12}
\end{equation}
The old summand is Lagrangian by hypothesis, the unused meridians are the
disk-kernel summands of the unused handles, and \(U\) is the active
meridian summand.  Hence \(\Lambda\) is a rational Lagrangian in
\(H_1(Y;\Q)\).

\begin{proposition}[Two-sided preservation]
\label{prop:two-sided-lagrangian}
For every edge \(e\), the actual global map and its actual inverse satisfy
\begin{equation}
 h_{e*}\Lambda=\Lambda=h_{e*}^{-1}\Lambda.
 \label{eq:two-sided-lagrangian-section12}
\end{equation}
\end{proposition}

\begin{proof}
The global map fixes \(\lambda_g^Y\) and every unused meridian.  By
\cref{cor:no-shear-block-form}, it sends \(U\) into \(U\) by the
unimodular matrix \(M_e\); hence it sends \(U\) onto \(U\).  Therefore
\(h_{e*}\Lambda=\Lambda\).  The inverse of \(\Fglob e\) constructed in
\cref{prop:global-extension} induces the actual inverse \(h_e^{-1}\).
Applying \(h_{e*}^{-1}\) to the established equality gives
\(h_{e*}^{-1}\Lambda=\Lambda\).  This proves both directions and does not
infer invariance merely from dimensions.
\end{proof}

If \(N=3\), the unused direct sums in
\eqref{eq:global-homology-splitting} and
\eqref{eq:common-lagrangian-section12} are empty.  The proof then reduces
verbatim to the old and active summands; no additional case is needed.

%% file: P2 copy/sections/13_rigidity_pentagon.tex
\section{Full-collar rigidity and the relative pentagon}
\label{sec:rigidity-pentagon}

Both route composites now exist at the cut, quotient, and global levels.
To compare them, we will contract the cut-level discrepancy while fixing
one complete protected boundary collar, then descend and extend the entire
path.  All compositions in this section are right-factor-first.

The three map levels are the ones shown in
Figure~\ref{fig:full-normal-collar-descent}: \(\widetilde F_e\) is the
cut-ball map, \(f_{e,U}\) its quotient on the protected sector, and \(F_e\)
the resulting global map.  The exterior attachment \(E\) and the
edge-local disk interface \(E_e\) retain their distinct roles during this
passage.

Besides the cut routes of \eqref{eq:cut-route-discrepancy}, put
\begin{align}
 f_{L,U}&=f_{B\star,U}\compose f_{0B,U},&
 f_{R,U}&=f_{AC\star,U}\compose f_{AAC,U}\compose f_{0A,U},
 \label{eq:quotient-routes-section13}\\
 F_L&=F_{B\star}\compose F_{0B},&
 F_R&=F_{AC\star}\compose F_{AAC}\compose F_{0A},
 \label{eq:global-routes-section13}
\end{align}
and define
\begin{equation}
 \cQ_U=f_{R,U}^{-1}\compose f_{L,U},
 \qquad
 \cQ_F=F_R^{-1}\compose F_L.
 \label{eq:route-discrepancies-section13}
\end{equation}

The chart agreements of the preceding section are the starting point, but
relative three-ball rigidity needs identity on an open neighborhood of a
collar of the entire boundary.  We obtain that collar from the work-surface
and complementary-disk charts.  Because it contains every pairing seam and
the exterior attachment, the contraction descends through the paired faces
and extends by the identity over the exterior.  Restriction and conjugation then give the
mapping-class pentagon fixed on the complete marking.  The homology and
matrix calculations play no role in constructing this relative isotopy.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  obj/.style={draw,rounded corners=3pt,inner sep=4pt},
  arr/.style={-{Latex[length=2mm]},thick},
  every node/.style={font=\small}
]
  \node[obj] (FL) at (-4.2,0) {\(F_L\)};
  \node[obj] (Q) at (-1.4,0) {\(\mathcal Q_F=F_R^{-1}F_L\)};
  \node[obj] (id) at (1.4,0) {\(\operatorname{id}_W\)};
  \node[obj] (FR) at (4.2,0) {\(F_R\)};
  \draw[arr] (FL) to[bend left=28]
    node[above=5pt,fill=white,inner sep=2pt] {same marked endpoints} (FR);
  \draw[arr] (FL) --
    node[below=16pt,inner sep=2pt,align=center,font=\scriptsize]
    {compare after\\\(F_R^{-1}\)} (Q);
  \draw[arr] (Q) --
    node[below=16pt,inner sep=2pt,align=center,font=\scriptsize]
    {\(\mathscr H_s\), fixed\\on the full collar} (id);
  \draw[arr,dashed] (id) --
    node[below=16pt,inner sep=2pt,font=\scriptsize]
    {\(F_R\mathscr H_s\)} (FR);
  \node[align=center] at (0,-1.8)
    {relative contraction of the route discrepancy gives an isotopy \(F_L\simeq F_R\)};
\end{tikzpicture}
\caption{The route-isotopy mechanism.  The cut-level discrepancy is first
shown to be the identity on one complete boundary collar, then contracted
relative to that collar; the entire path descends and extends to \(W\).
No mapping-class or homology equality is used to manufacture the path.}
\label{fig:route-isotopy}
\end{figure}

\begin{lemma}[Compatibility of the three route levels]
\label{lem:three-route-levels}
The discrepancies in \eqref{eq:cut-route-discrepancy} and
\eqref{eq:route-discrepancies-section13} satisfy
\begin{equation}
 \rho_0^{(3)}\cQ_{\mathrm{cut}}=\cQ_U\rho_0^{(3)},
 \qquad
 \cQ_F|_{U_{ijk,0}}=\cQ_U,
 \qquad
 \cQ_F=F_R^{-1}\compose F_L.
 \label{eq:three-route-levels}
\end{equation}
\end{lemma}

\begin{proof}
Compose \eqref{eq:quotient-descent} first along the left route and then
along the right route.  Applying the inverse of the right identity to the
left identity gives the first equation in
\eqref{eq:three-route-levels}.  Uniqueness in
\cref{prop:quotient-descent} shows that the quotient of the cut
discrepancy is exactly \(\cQ_U\).  The global maps on either route are
the corresponding quotient composites on the protected sector and the
identity on the same exterior complement.  Their inverse-composite is
therefore \(\cQ_U\) on \(U_{ijk,0}\) and the identity outside, proving the
remaining assertions.
\end{proof}

\subsection{Coverage by one full boundary collar}

The radial statement in \cref{cor:radial-collar} gives identity on every
listed protected germ.  To apply relative three-ball rigidity, one must
show that these germs form a collar of the entire boundary, rather than a
collection of unrelated neighborhoods.

\begin{proposition}[Full-collar coverage]
\label{prop:full-collar-coverage}
There is a closed full boundary collar
\begin{equation}
 c_0:\partial K_0\times[0,\delta]\longrightarrow K_0,
 \qquad u_{\mathrm{pair}}<\delta<u_{\mathrm{cmp}},
 \label{eq:full-boundary-collar}
\end{equation}
such that
\begin{equation}
 \cQ_{\mathrm{cut}}|_{\im c_0}=\id.
 \label{eq:cut-discrepancy-full-collar-id}
\end{equation}
The collar is the restriction of the vertex-first collar fixed in
\eqref{eq:five-global-inward-collars}.  Its boundary base therefore
contains every boundary face and attaching stratum, including all pairing
faces, ribbons, spokes, the detector, the complementary \(24\)-gon, and
the global-\(E\) cut attachment.  The edge-dependent \(E_e\)-bicollars are
internal local--spectator gluing charts, not boundary strata of \(K_0\),
and are not asserted to lie in this collar.  Moreover, \(\im c_0\) is
contained in an open collar on which \(\cQ_{\mathrm{cut}}\) is the
identity.
\end{proposition}

\begin{proof}
The full vertex collar
\[
 c_0:\partial K_0\times[0,3h]\longrightarrow K_0
\]
was constructed before any edge.  Because
\(u_{\mathrm{pair}}<u_{\mathrm{cmp}}\), choose
\(\delta\) strictly between them and restrict this already fixed collar.
The boundary base is covered by the two vertex charts
\begin{equation}
 q_0^P\bigl(\mathsf W\times[0,\delta]\bigr)
 \quad\text{and}\quad
 z_0\bigl(D^2\times[0,\delta]\bigr).
 \label{eq:full-collar-two-chart-cover}
\end{equation}
Indeed, the first covers the work-surface part and the second covers the
entire complementary disk, including its polar center; their overlap is
the protected annular product germ.  This is a cover of the full
cut-boundary cellulation, not a list of selected subgerms.

For every directed edge, \eqref{eq:pc3-comparison} gives the literal
endpoint transition on the first member of
\eqref{eq:full-collar-two-chart-cover}, and
\eqref{eq:z-full-disk-comparison} gives it on the second.  Composing these
identities along the two-edge and three-edge routes makes both route maps
carry each chart at vertex \(0\) to the same chart at vertex \(\starv\).
Consequently their discrepancy is the identity on both members of the
cover, and hence on all of \(\im c_0\).  Since
\(\delta>u_{\mathrm{pair}}\), the prescribed pairing half-collars needed
for quotient descent are contained in this fixed collar.

Finally choose \(\delta'\) with
\(\delta<\delta'<u_{\mathrm{cmp}}\).  The same two endpoint identities
hold for every depth below \(\delta'\), so the closed collar of depth
\(\delta\) lies inside an open identity collar.  This proves
\eqref{eq:cut-discrepancy-full-collar-id} with the exact relative buffer
required by three-ball rigidity.
\end{proof}

No preliminary collar-supported correction is needed, since the discrepancy
already fixes a full boundary collar.  We may therefore take
\begin{equation}
 \cQ_t^{\mathrm{prelim}}=\cQ_{\mathrm{cut}},
 \qquad
 \cQ_0^{\mathrm{prelim}}=\cQ_1^{\mathrm{prelim}}
 =\cQ'=\cQ_{\mathrm{cut}}.
 \label{eq:constant-preliminary-stage}
\end{equation}

\subsection{Relative rigidity and descent of the entire path}

\begin{lemma}[Prescribed-collar three-ball rigidity]
\label{lem:prescribed-collar-rigidity}
Let \(q\in\Diff^+(D^3)\), and let \(C\) be a specified closed full
boundary collar.  If \(q\) is the identity on an open neighborhood of
\(C\), then there is a jointly smooth path
\[
 q_s\in\Diff^+(D^3),\qquad 0\leq s\leq1,
 \qquad q_0=q,\quad q_1=\id,
\]
which is pointwise the identity on the same \(C\) for every \(s\).
\end{lemma}

\begin{proof}
The open identity neighborhood lets us place the inner boundary strictly
beyond the prescribed collar.  This leaves room to contract the inner-ball
map while fixing a neighborhood of that boundary and to extend the resulting
path smoothly by the identity.

Write \(C=c(\partial D^3\times[0,a])\).  Because \(q\) is the identity
on an open neighborhood of \(C\), extend the same collar coordinate to
some \(a_1>a\) so that
\[
 C_1=c(\partial D^3\times[0,a_1])
\]
still has an open identity neighborhood.  The closure
\(B=\overline{D^3\setminus C_1}\) is a three-ball, and \(q|_B\) is the
identity on a neighborhood of \(\partial B\).

Hatcher's contractibility theorem for
\(\Diff(D^3\mathbin{\mathrm{ rel}}\partial D^3)\)
\cite[Appendix, p.~604]{Hatcher1983} first places \(q|_B\) and
\(\id_B\) in the same rel-boundary component.  Cerf's fixed-tube versus
fixed-infinite-jet comparison, followed by his fixed-infinite-jet versus
pointwise-boundary comparison
\cite[II.4.2.3, Corollary~3; II.5.2.1, Proposition~9 and
Corollary~2]{Cerf1961}, shows that they are already in the same component
of the subgroup fixed on one prescribed boundary neighborhood.  Finally,
Cerf's local smooth endpoint section and a finite subdivision of the
parameter interval turn that path into a jointly smooth one, constant
near its time endpoints \cite[Lemma~1.5.3]{Cerf1961}.  Extend every
member by the identity across \(C_1\).  Since the inner path is constant
on a neighborhood of \(\partial B\), the extension is jointly smooth in
\((s,x)\) and is pointwise the identity on the original collar \(C\).
\end{proof}

The open-collar clause of \cref{prop:full-collar-coverage} supplies the
hypothesis of \cref{lem:prescribed-collar-rigidity} for
\(\cQ_{\mathrm{cut}}\).  We obtain
\begin{equation}
 \widetilde{\mathscr H}_s:K_0\longrightarrow K_0,
 \qquad
 \widetilde{\mathscr H}_0=\cQ_{\mathrm{cut}},
 \quad
 \widetilde{\mathscr H}_1=\id_{K_0},
 \quad
 \widetilde{\mathscr H}_s|_{\im c_0}=\id.
 \label{eq:cut-rigidity-path}
\end{equation}

\begin{proposition}[Parametric quotient descent and global gluing]
\label{prop:parametric-rigidity-descent}
The entire path \eqref{eq:cut-rigidity-path} descends and extends to a
jointly smooth path \(\mathscr H_s\in\Diff^+(W)\), fixed on the complete
marking and exterior data, with
\begin{equation}
 \mathscr H_0=F_R^{-1}\compose F_L,
 \qquad
 \mathscr H_1=\id_W.
 \label{eq:global-rigidity-path-section13}
\end{equation}
\end{proposition}

\begin{proof}
First descend through the three paired faces.  If \(x\sim_0 y\), then
either \(x=y\) or a chain of the three pairing generators relates them.
By \eqref{eq:central-face-equivalence}, every generator is a pair of
central-face representatives, and
\eqref{eq:cut-rigidity-path} fixes both representatives.  Moreover, its
entire normal seam germ through depth \(u_{\mathrm{pair}}\) lies in
\(\im c_0\) because \(\delta>u_{\mathrm{pair}}\).  Thus
\(\widetilde{\mathscr H}_s(x)\sim_0
\widetilde{\mathscr H}_s(y)\) for every \(s\).  Hence
\begin{equation}
 \mathscr H_s^U([x])
 =[\widetilde{\mathscr H}_s(x)]
 \label{eq:parametric-quotient-path}
\end{equation}
is well defined on \(U_{ijk,0}\).

Away from the reglued faces, joint smoothness in \((s,x)\) follows from
that of \eqref{eq:cut-rigidity-path}.  In a reglued full-normal chart, the
map in \eqref{eq:parametric-quotient-path} is the literal identity for
every \(s\), on both representatives and in the common normal coordinate.
The two quotient expressions and all derivatives, including derivatives
in \(s\), therefore agree across each seam.  Thus
\((s,[x])\mapsto\mathscr H_s^U([x])\) is jointly smooth.  Applying the
same construction to the smoothly parameterized inverse family
\(\widetilde{\mathscr H}_s^{-1}\) gives the inverse of
\(\mathscr H_s^U\), so every member is an orientation-preserving
diffeomorphism.

The collar \(\im c_0\) contains the complete global-\(E\) cut attachment.
Its quotient image is the inside product half
\(\cN^{\mathrm{in}}(E)\), on which every \(\mathscr H_s^U\) is the
identity.  Define on \(W\)
\begin{equation}
 \mathscr H_s(x)=
 \begin{cases}
  \mathscr H_s^U(x),&x\in U_{ijk,0},\\
  x,&x\in W\setminus\Int U_{ijk,0}.
 \end{cases}
 \label{eq:parametric-global-extension}
\end{equation}
In the fixed two-sided coordinate
\(E\times(-\delta,\delta)\), both branches of
\eqref{eq:parametric-global-extension} are the identity for all \(s\).
They therefore glue with all space and parameter derivatives.  The
piecewise inverse glues in the same way, proving that
\eqref{eq:parametric-global-extension} is a jointly smooth path in
\(\Diff^+(W)\).  It is the identity on the old region and every unused
handle; if \(N=3\), the unused union is empty and this clause is vacuous.

At \(s=0\), \cref{lem:three-route-levels} identifies the quotient of
\(\widetilde{\mathscr H}_0=\cQ_{\mathrm{cut}}\) with \(\cQ_U\), and
its global extension with \(\cQ_F=F_R^{-1}\compose F_L\).  At \(s=1\), both
branches in \eqref{eq:parametric-global-extension} are the identity.
This proves \eqref{eq:global-rigidity-path-section13}.  The path fixes all
protected marking germs because they lie in the full collar, and it fixes
all exterior marking germs by the second branch.
\end{proof}

\subsection{The relative and mapping-class pentagons}

\begin{theorem}[Relative handleslide pentagon]
\label{thm:relative-pentagon}
Set
\begin{equation}
 \Gamma_s=F_R\compose\mathscr H_s.
 \label{eq:route-isotopy}
\end{equation}
Then \(\Gamma_s\) is a complete-marked relative isotopy with
\begin{equation}
 \Gamma_0=F_L,
 \qquad
 \Gamma_1=F_R.
 \label{eq:route-isotopy-endpoints}
\end{equation}
Consequently, for the common background marking
\(\mathfrak C_{\mathrm{bg}}\),
\begin{equation}
 [h_{B\star}\compose h_{0B}]
 = [h_{AC\star}\compose h_{AAC}\compose h_{0A}]
 \quad\text{in }
 \pi_0\Diff^+(Y,\mathfrak C_{\mathrm{bg}}).
 \label{eq:mapping-class-pentagon-section13}
\end{equation}
\end{theorem}

\begin{proof}
Using \eqref{eq:global-rigidity-path-section13} and associativity,
\[
 \Gamma_0=F_R\compose(F_R^{-1}\compose F_L)=F_L,
 \qquad
 \Gamma_1=F_R.
\]
The fixation statement in
\cref{prop:parametric-rigidity-descent} shows that this isotopy preserves
the complete relative marking, not only the underlying manifold.  Restrict
to the outgoing boundary and conjugate the two endpoints by the fixed
parameterizations \(p_0,p_\star\).  Because those parameterizations
identify the same background marking, the boundary isotopy lies in
\(\Diff^+(Y,\mathfrak C_{\mathrm{bg}})\) and yields
\eqref{eq:mapping-class-pentagon-section13}.  No homology or matrix
identity is used in this implication.
\end{proof}

%% file: P2 copy/sections/14_walker.tex
\section{Lifting the pentagon to Walker's extended cobordism category}
\label{sec:walker}

The relative isotopy gives equality of marked mapping classes, but the paper's
category also remembers an integer weight.  This section checks the Maslov
seams in the fixed Lagrangian and lifts the geometric pentagon to weight-zero
Walker cylinders.

Equip \(Y\) with the rational Lagrangian \(\Lambda\) of
\eqref{eq:common-lagrangian-section12}.  For a mapping class \(f\) and
an integer \(m\), write \(C(f,m)\) for its extended mapping cylinder of
weight \(m\).  With the right-factor-first convention, forward
multiplication is
\begin{equation}
 C(g,n)C(f,m)
 =C\!\left(g\compose f,
 n+m-\mu(f_*\Lambda,\Lambda,g_*^{-1}\Lambda)\right).
 \label{eq:walker-forward-law}
\end{equation}
The minus sign and the order of the three Lagrangians are the convention
used here; see \cite[arXiv~v3, Section~3, equation~(2)]{GilmerMasbaum2013}.
We use only this forward
multiplication formula.

Put
\begin{equation}
 H_e=C([h_e],0).
 \label{eq:walker-edge-cylinders}
\end{equation}
By \cref{prop:two-sided-lagrangian}, the three seams encountered in
forward multiplication are
\begin{align}
 \mu(h_{0B*}\Lambda,\Lambda,h_{B\star*}^{-1}\Lambda)&=0,
 \label{eq:walker-left-seam}\\
 \mu(h_{0A*}\Lambda,\Lambda,h_{AAC*}^{-1}\Lambda)&=0,
 \label{eq:walker-right-first-seam}\\
 \mu((h_{AAC}\compose h_{0A})_*\Lambda,
      \Lambda,h_{AC\star*}^{-1}\Lambda)&=0.
 \label{eq:walker-right-second-seam}
\end{align}
Indeed, each of the three entries in every displayed Maslov index is
literally \(\Lambda\): the first entries use forward preservation, the
third entries use inverse preservation, and the composite in
\eqref{eq:walker-right-second-seam} preserves \(\Lambda\) because each of
its factors does.  A Maslov index with two equal entries is zero.

\begin{theorem}[Weight-zero Walker pentagon]
\label{thm:walker-pentagon}
All constituent, seam, and route weights are zero, and
\begin{equation}
 H_{B\star}H_{0B}
 =H_{AC\star}H_{AAC}H_{0A}
 =C([h_{B\star}\compose h_{0B}],0).
 \label{eq:walker-pentagon-section14}
\end{equation}
\end{theorem}

\begin{proof}
Apply \eqref{eq:walker-forward-law} first to the left route.  Using
\eqref{eq:walker-left-seam},
\begin{align*}
 H_{B\star}H_{0B}
 &=C([h_{B\star}],0)C([h_{0B}],0)\\
 &=C([h_{B\star}\compose h_{0B}],0+0-0)\\
 &=C([h_{B\star}\compose h_{0B}],0).
\end{align*}

For the right route, first multiply the two rightmost factors.  Equation
\eqref{eq:walker-right-first-seam} gives
\[
 H_{AAC}H_{0A}
 =C([h_{AAC}\compose h_{0A}],0).
\]
Now multiply on the left by \(H_{AC\star}\).  The seam is exactly
\eqref{eq:walker-right-second-seam}, so
\begin{align*}
 H_{AC\star}H_{AAC}H_{0A}
 &=C([h_{AC\star}],0)
   C([h_{AAC}\compose h_{0A}],0)\\
 &=C([h_{AC\star}\compose h_{AAC}\compose h_{0A}],0+0-0)\\
 &=C([h_{AC\star}\compose h_{AAC}\compose h_{0A}],0).
\end{align*}
Only after these forward multiplications do we use the mapping-class
equality \eqref{eq:mapping-class-pentagon-section13}.  It identifies the
two underlying mapping classes, while the computations above identify
their weights as the same literal integer \(0\).  This proves
\eqref{eq:walker-pentagon-section14}.
\end{proof}

No converse to \eqref{eq:walker-forward-law}, injectivity of the cylinder
assignment, pair-determination theorem, projective quotient, or
weight-forgetting argument is used.

%% file: P2 copy/sections/15_scope_boundary.tex
\section{Boundary of the theorem}
\label{sec:scope-boundary}

The theorem constructs one fully marked geometric pentagon and its literal
weight-zero Walker lift.  The remaining limitations distinguish that result
from uniqueness, higher coherence, and downstream quantum comparisons.

\subsection{Existence, not choice independence}

The quantifier is
\[
 \text{for every supplied protected sector, there exists one coordinated
 system}.
 \tag{15.1}\label{eq:existence-boundary}
\]
There is no uniqueness assertion.  The proof does not compare two arbitrary
coordinated systems, and therefore does not imply independence of arbitrary
bands, disk charts, endpoint gauges, collar widths, or representatives of
the proved local slide class.  Equal endpoint chart-system values also do not
identify their labelled incidences.

\subsection{No higher or global conclusion}

The five-edge relation is one pentagon in one supplied three-handle sector.
Nothing here constructs a simultaneous family of such pentagons or verifies
relations among pentagons.  Consequently, the theorem does not by itself
establish higher coherence, coherence for an arbitrary sequence of
handleslides, stabilization invariance, or global Heegaard invariance.

Similarly, the Walker conclusion is the literal equality of the two
weight-zero route products in the stated convention.  The proof uses only
the forward multiplication law.  It contains no converse, injectivity, or
pair-determination claim, and it does not pass to a projective quotient or
forget the weights.

The theorem is therefore not a TQFT-functoriality theorem and makes no claim
about WRT invariants, Habiro completions, or \(\widehat Z\).  Such conclusions
would require additional comparison and global-coherence input not supplied
here.

\subsection{The downstream comparison remains separate}

An operator-level pentagon built from these geometric representatives also
requires a compatible comparison between a reduced skein module and the
fixed-level TQFT state space.  This is the input denoted
\(\mathrm{COMP\mbox{-}Q}\) in the comparison formulation.  Its construction
is separate from the geometric theorem proved here.  The present result
supplies the complete-marked geometric relation to be transported; it makes
no stronger functorial conclusion.

\subsection{Geometric output}

The reusable output is the relative route equality, together with the
complete marking, common Lagrangian, and zero Walker weights that make it
literal.

%% file: P2 copy/appendices/a_cut_schedules.tex
\section{Five cut schedules and complete cellulations}
\label{app:cut-schedules}

This appendix records the finite disk-and-cell data used in
\cref{sec:vertex-geometry}.  The purpose of printing the complete lists is
twofold: the terminal nested cancellation cannot be replaced by a
simultaneous isotopy, and the cut-sphere realization requires the actual
oriented face cycles rather than an Euler-characteristic count.

\subsection{The product-germ cancellation mechanism}

Consider a product \(1\)-handle
\([-2,2]\times D^2\) with middle co-core
\(D_s=\{0\}\times D^2\).  Suppose that a second disk has a lobe on a
positive parallel copy \(D_s^+\), joined to its root disk by a
product-zero band in a supplied rectangular box.  Cutting along \(D_s\)
turns the handle into two half-handles.  In the half-handle containing
\(D_s^+\), the lobe and its band are boundary parallel: in product
coordinates their union is the graph of an embedded strip whose short
side lies on the new cut face.  Compress this strip monotonically toward
that short side.  Extending the compression by the identity in the
product-normal variable produces an ambient isotopy of the already cut
manifold.  It removes the lobe and retracts the disk to its root while
preserving its full normal germ, the global \(E\)-bicollar, and every
disjoint marking germ.

If two lobes occupy ordered heights in the same handle, this mechanism is
applied from the nearer lobe to the farther one.  The first isotopy clears
the track used by the second.  Nothing in the construction asserts that
the two sweeps have disjoint simultaneous supports.

\subsection{The five disk rows and cut schedules}

For reference, the row disks are
\begin{equation}
\begin{array}{c|ccc}
v&D_i^v&D_j^v&D_k^v\\
\hline
0&i_0&j_0&k_0\\
B&i_0&J&k_0\\
A&I_A&j_0&k_0\\
AC&I_\star&j_0&k_0\\
\starv&I_\star&J&k_0,
\end{array}
\qquad
\begin{aligned}
J&=j_0\#_{\beta_0}k_\varepsilon,\\
I_A&=i_0\#_\alpha j_\varepsilon,\\
I_\star&=i_0\#_\alpha J^+
       =(I_A)\#_{\beta_1}k_{2\varepsilon}.
\end{aligned}
\label{eq:appendix-five-disk-rows}
\end{equation}
In a schedule below, \(\operatorname{cut}D\) means cut the actual disk in
the displayed row; a following arrow describes its image after the
earlier cuts.

\begin{table}[htbp]
\centering
\small
\caption{The five product-germ-preserving cut schedules.}
\label{tab:five-cut-schedules}
\begin{tabularx}{\textwidth}{c>{\raggedright\arraybackslash}X}
\hline
vertex&operations in the already cut manifold\\
\hline
\(0\)&
\(\operatorname{cut}k_0\); then
\(\operatorname{cut}j_0\); then
\(\operatorname{cut}i_0\).\\[0.3em]
\(B\)&
\(\operatorname{cut}k_0\);
\(J\rightsquigarrow j_0\) by removing its \(k_\varepsilon\)-lobe;
\(\operatorname{cut}J\) (now represented by \(j_0\));
\(\operatorname{cut}i_0\).\\[0.3em]
\(A\)&
\(\operatorname{cut}j_0\);
\(I_A\rightsquigarrow i_0\) by removing its
\(j_\varepsilon\)-lobe;
\(\operatorname{cut}I_A\) (now represented by \(i_0\));
\(\operatorname{cut}k_0\).\\[0.3em]
\(AC\)&
\(\operatorname{cut}k_0\);
\(I_\star\rightsquigarrow I_A\) by removing the
\(k_{2\varepsilon}\)-lobe and adjacent \(\beta_1\)-strips;
\(\operatorname{cut}j_0\);
\(I_A\rightsquigarrow i_0\);
\(\operatorname{cut}I_\star\) (now represented by \(i_0\)).\\[0.3em]
\(\starv\)&
\(\operatorname{cut}k_0\);
first remove the nearer \(k_\varepsilon\)-lobe so
\(J\rightsquigarrow j_0\);
then move the farther \(k_{2\varepsilon}\)-lobe of \(I_\star\) through
the cleared region so \(I_\star\rightsquigarrow I_A\);
\(\operatorname{cut}J\) (now represented by \(j_0\));
remove the \(j_\varepsilon\)-lobe so \(I_A\rightsquigarrow i_0\);
\(\operatorname{cut}I_\star\) (now represented by \(i_0\)).\\
\hline
\end{tabularx}
\end{table}

Each arrow is the product-germ cancellation described above.  Its support
lies in the supplied handle, band, and smoothing boxes and is disjoint
from \(E\), the exterior row, and the unused handles.  At \(AC\) the
\(\beta_1\)-lobe is removed before the \(\alpha\)-lobe.  At \(\starv\)
the \(k_\varepsilon\)-lobe is removed before the
\(k_{2\varepsilon}\)-lobe; the order is part of the schedule.

After these cancellations every row reduces to the three elementary
co-cores.  Cutting them leaves the rounded central ball
\[
 C=\operatorname{Round}\bigl(\chi(Q\times[1-\tau,1])\bigr)
\]
together with six half-handles attached along boundary disks.  Absorbing
the half-handles by boundary-collar compression identifies the remainder
with \(D^3\).  Because every support misses the global interface, the
identifications
\begin{equation}
 \Phi_v:K_v\overset{\cong}{\longrightarrow}D^3,
 \qquad v\in V,
 \label{eq:appendix-relative-ball-identifications}
\end{equation}
are orientation preserving and fixed on the same \(E\)-bicollar.

\subsection{The abstract oriented cut-sphere cellulation}

The model has seven core disk faces
\begin{equation}
 E,\quad i^-,i^+,\quad j^-,j^+,\quad k^-,k^+,
 \label{eq:appendix-seven-faces}
\end{equation}
and three branches
\begin{equation}
 E\xrightarrow{s_r}r^-\xrightarrow{c_r}r^+,
 \qquad r=i,j,k.
 \label{eq:appendix-three-branches}
\end{equation}
Use six sectors on \(E\), four on every \(r^-\), and two on every
\(r^+\).  For a face \(f\) with \(n_f\) sectors, introduce vertices
\(x_{f,a},y_{f,a}\) and oriented edges
\begin{equation}
\begin{aligned}
a_{f,a}&:x_{f,a}\longrightarrow x_{f,a+1},\\
b_{f,a}&:y_{f,a}\longrightarrow y_{f,a+1},\\
d_{f,a}&:x_{f,a}\longrightarrow y_{f,a},
\end{aligned}
\qquad a\in\mathbb Z/n_f.
\label{eq:appendix-face-edge-convention}
\end{equation}
The spoke attachment slots on \(E\) are
\begin{equation}
 p_i=1,\qquad p_j=5,\qquad p_k=3.
 \label{eq:appendix-spoke-slots}
\end{equation}
For each \(r\), orient the four long sides of the spoke and dual ribbons
by the endpoint table
\begin{equation}
\begin{array}{c|c|c}
\text{side}&\text{initial endpoint}&\text{terminal endpoint}\\
\hline
l_{s_r}&y_{E,p_r}&y_{r^-,2}\\
r_{s_r}&y_{E,p_r+1}&y_{r^-,1}\\
l_{c_r}&y_{r^-,3}&y_{r^+,2}\\
r_{c_r}&y_{r^-,4}&y_{r^+,1},
\end{array}
\label{tab:appendix-ribbon-sides}
\end{equation}
where the \(E\)-indices are cyclic.

The seven oriented core faces are
\begin{equation}
 \partial C_f=a_{f,1}a_{f,2}\cdots a_{f,n_f}.
 \label{eq:appendix-core-face-cycles}
\end{equation}
The \(n_f\) collar quadrilaterals at \(f\) are
\begin{equation}
 \partial A_{f,a}
 =d_{f,a}\,b_{f,a}\,d_{f,a+1}^{-1}\,a_{f,a}^{-1}.
 \label{eq:appendix-collar-face-cycles}
\end{equation}
For every \(r=i,j,k\), the two ribbon quadrilaterals have boundary
\begin{equation}
\begin{aligned}
\partial R_{s_r}
 &=l_{s_r}\,b_{r^-,1}^{-1}\,r_{s_r}^{-1}\,
   b_{E,p_r}^{-1},\\
\partial R_{c_r}
 &=l_{c_r}\,b_{r^+,1}^{-1}\,r_{c_r}^{-1}\,
   b_{r^-,3}^{-1}.
\end{aligned}
\label{eq:appendix-ribbon-face-cycles}
\end{equation}
Thus the six ribbons consume, on their non-collar sides,
\begin{equation}
 b_{E,p_r},\quad b_{r^-,1},\quad b_{r^-,3},\quad b_{r^+,1}
 \qquad(r=i,j,k).
 \label{eq:appendix-consumed-outer-edges}
\end{equation}
On the two-sector face \(r^+\), the edges \(b_{r^+,1}\) and
\(b_{r^+,2}\) have the same unordered endpoints but are distinct
parallel \(1\)-cells.  The ribbon uses the first and the complementary
face uses the second.

The remaining outer edges form the following simple oriented
\(24\)-vertex cycle:
\begin{align}
y_{E,3}\to y_{E,2}\to y_{i^-,1}\to y_{i^-,4}
\to y_{i^+,1}\to y_{i^+,2}\to y_{i^-,3}\to y_{i^-,2}
\notag\\
{}\to y_{E,1}\to y_{E,6}\to y_{j^-,1}\to y_{j^-,4}
\to y_{j^+,1}\to y_{j^+,2}\to y_{j^-,3}\to y_{j^-,2}
\notag\\
{}\to y_{E,5}\to y_{E,4}\to y_{k^-,1}\to y_{k^-,4}
\to y_{k^+,1}\to y_{k^+,2}\to y_{k^-,3}\to y_{k^-,2}
\to y_{E,3}.
\label{eq:appendix-complementary-24-cycle}
\end{align}
Every arrow is the unique incident oriented \(1\)-cell or its inverse,
except at a positive face, where the indicated arrow is
\(b_{r^+,2}\).  Attaching one \(24\)-gon along
\eqref{eq:appendix-complementary-24-cycle} completes the face list.

\begin{proposition}[The finite model is a marked sphere]
\label{prop:appendix-finite-sphere}
The cycles
\eqref{eq:appendix-core-face-cycles}--\eqref{eq:appendix-complementary-24-cycle}
define a connected closed oriented cellulation of \(S^2\) with
\begin{equation}
 (V,E,F)=(48,84,38).
 \label{eq:appendix-488438}
\end{equation}
The \(24\)-gon is the unique complementary disk.
\end{proposition}

\begin{proof}
The incidence and link checks establish a connected closed oriented surface;
only then does the Euler count identify it as a sphere.  The fat-tree
neighborhood identifies the \(24\)-gon as its complementary disk.

There are
\[
\begin{aligned}
V&=2(6+3\cdot4+3\cdot2)=48,\\
E&=3(6+3\cdot4+3\cdot2)+3\cdot4=84,\\
F&=7+(6+3\cdot4+3\cdot2)+6+1=38.
\end{aligned}
\]
The printed incidence list places every \(1\)-cell in exactly two face
cycles with opposite induced orientations.  Its one-skeleton is
connected.  Each \(x\)-vertex has a \(3\)-cycle link and each
\(y\)-vertex a \(4\)-cycle link, including the explicitly distinguished
parallel edge at \(r^+\).  Hence the result is a connected closed
orientable \(2\)-manifold.  Its Euler characteristic is
\(48-84+38=2\), so it is a sphere.  Since all other faces lie in the
regular neighborhood of the protected fat tree, the last face is its
unique complementary disk.
\end{proof}

\subsection{Realized fat trees and all five vertex models}

At vertex \(v\), denote the seven realized faces by
\[
 E,\quad D_{i,v}^-,D_{i,v}^+,\quad
 D_{j,v}^-,D_{j,v}^+,\quad
 D_{k,v}^-,D_{k,v}^+.
\]
The cut dual longitudes provide the three arcs
\(c_{r,v}:D_{r,v}^-\to D_{r,v}^+\).  Their union with the seven face
disks has four components.  Choose disjoint spokes
\begin{equation}
 s_{r,v}:E\longrightarrow D_{r,v}^-,
 \qquad r=i,j,k,
 \label{eq:appendix-physical-spokes}
\end{equation}
one at a time in the supplied corridors, attaching to \(E\) in the slots
\eqref{eq:appendix-spoke-slots}.  Each joins two different components,
so
\begin{equation}
 T_v=(\text{seven face disks})\cup
 \bigcup_{r=i,j,k}(s_{r,v}\cup c_{r,v})
 \label{eq:appendix-physical-fat-tree}
\end{equation}
is a connected fat tree.  Its closed regular neighborhood is a disk and
the closure of its complement in \(\partial K_v\) is a disk \(Z_v\).
This proves the complementary-disk statement geometrically, before any
Euler-characteristic check.

Map the abstract faces, branches, ribbons, detector, and collar rectangles
to these realized objects in their product coordinates.  The coordinate
maps agree on full overlap strips and give a positive diffeomorphism on a
regular neighborhood of the tree.  In polar charts on the two
complementary disks, its boundary germ is
\[
 (r,[\theta])\longmapsto(r,[f_v(\theta)]),
 \quad f_v(\theta+1)=f_v(\theta)+1,\quad f_v'(\theta)>0.
\]
For an endpoint-flat cutoff \(\eta(r)\), extend it by
\begin{equation}
 (r,[\theta])\longmapsto
 \bigl(r,[(1-\eta(r))\theta+\eta(r)f_v(\theta)]\bigr).
 \label{eq:appendix-polar-extension}
\end{equation}
Near \(r=0\) this is the identity, so there is no polar-center
singularity.  Away from the center its angular derivative is positive.
It agrees with the tree-neighborhood map on an open outer annulus with
all derivatives.  The resulting
\[
 b_v:S^2_{Q0}\overset{\cong}{\longrightarrow}\partial K_v
\]
realizes every one of the \(38\) indexed faces.  This construction is
performed independently at all five vertices.

\subsection{Signed faces and full normal pairings}

For each \(r\), fix an orientation-reversing disk diffeomorphism
\(\jmath_r:D^2\to D^2\).  Choose a positive chart
\(\kappa_{r,v}^{-,\partial}:D^2\to D_{r,v}^-\), and define
\begin{equation}
 \kappa_{r,v}^{+,\partial}
 =\gamma_{r,v}\kappa_{r,v}^{-,\partial}\jmath_r^{-1},
 \label{eq:appendix-positive-face-chart}
\end{equation}
where \(\gamma_{r,v}\) is the canonical identification of the two copies
of the same row disk.  Then
\begin{equation}
\begin{aligned}
\pi_{r,v}^{-+,\partial}
 \kappa_{r,v}^{-,\partial}(z)
 &=\kappa_{r,v}^{+,\partial}(\jmath_rz),\\
\pi_{r,v}^{+-,\partial}
 &=(\pi_{r,v}^{-+,\partial})^{-1}.
\end{aligned}
\label{eq:appendix-surface-pairing}
\end{equation}
The canonical identification and \(\jmath_r\) each reverse the relevant
disk orientation, so both face charts are positive while the pairing is
orientation reversing.  It is a smooth pairing, not a cellular one:
four displayed sectors on \(r^-\) cannot be paired cellwise with two on
\(r^+\).

Let
\[
 \nu_{r,v}^{\sigma}:D_{r,v}^{\sigma}\times[0,d_{r,v})
 \longrightarrow K_v
\]
be the inherited inward collar.  In its local double, use the formula
\begin{equation}
\pi_{r,v}^{-+,\mathrm{full}}
 \bigl(\kappa_{r,v}^{-,\partial}(z),u\bigr)
=\bigl(\kappa_{r,v}^{+,\partial}(\jmath_rz),u\bigr),
\qquad |u|<d_{r,v}.
\label{eq:appendix-full-normal-pairing}
\end{equation}
It reverses the surface orientation and preserves the complete normal
variable.  The negative half belongs to the reflected local double; only
the nonnegative half lies in the realized cut ball.  Taking the minimum
over the three labels and five vertices gives one positive width for all
fifteen undirected pairings and their directed inverses.

%% file: P2 copy/appendices/b_collars_all_jets.tex
\section{Collars and all-jet compatibility}
\label{app:collars-all-jets}

This appendix records the differential-topological mechanisms used in
\cref{sec:naturalization,sec:relative-extensions}.  Its first purpose is
to distinguish compatibility on an open product germ from equality on a
central face.  Its second is to retain a \emph{specified full collar}
through the relative rigidity argument; replacing that collar by a
smaller unspecified one would not suffice for the marked construction.

Compatible inward germs produce one collar, and signed bicollars make the
local and spectator formulas agree on an open neighborhood.  The subsequent
rigidity argument retains that specified collar by comparing the relevant
path components and then choosing a jointly smooth isotopy.  Thus the same
protected neighborhood survives both gluing and contraction.

\subsection{Germs and jets}

\begin{definition}[Agreement of all tangential and normal derivatives]
\label{def:all-jet-agreement}
Let \(c_i:Z\times(-a,a)\to M_i\) be smooth product charts and let
\(F,G:M_0\to M_1\) be smooth wherever the displayed expressions are
defined.  Put
\[
 \widetilde F=c_1^{-1}Fc_0,\qquad
 \widetilde G=c_1^{-1}Gc_0.
\]
We say that \(F\) and \(G\) agree with all jets along \(Z\) if, for
every multi-index \(\alpha\) and \(m\ge0\),
\[
 \partial_z^\alpha\partial_t^m
 \bigl[\widetilde F-\widetilde G\bigr](z,0)=0.
\]
We say that they agree on an open product germ if there is an open
neighborhood \(\mathcal U\subset Z\times(-a,a)\) of \(Z\times\{0\}\)
on which \(\widetilde F=\widetilde G\).  Open-germ equality implies
all-jet agreement.  The converse is false for general smooth maps, and
is never used here: every gluing argument below proves the stronger
open-germ equality.
\end{definition}

\begin{warning}
Equality of values on \(Z\times\{0\}\), even with matching first normal
derivative, does not imply smoothness of a piecewise-defined map across
\(Z\).  Likewise, equality on the artificial annulus
\(\mathcal A_{-+}^D\) does not verify the disk-extension hypothesis on the
whole protected annulus \(\mathcal A_{01}^D\).
\end{warning}

\subsection{Relative extension of compatible collar germs}

\begin{lemma}[Relative collar extension]
\label{lem:multigerm-relative-collar-extension}
Let \(M\) be a compact smooth manifold with boundary and let
\(O_0\Subset O_1\subset\partial M\).  Suppose a finite collection of
smooth collar embeddings is prescribed on open subsets of \(O_1\), all
pointing strictly inward and agreeing on every overlap.  Then there is
\(b>0\) and a collar
\[
 d:\partial M\times[0,b)\longrightarrow M
\]
which agrees with every prescription on \(O_0\) through a positive depth.
If the prescribed germs agree on open neighborhoods of the closures of
their domains, the resulting agreement includes all jets at the domain
boundaries.
\end{lemma}

\begin{proof}
After shrinking the finitely many collar depths, push forward
\(\partial_t\) on the complete prescribed product germs:
\[
 X_{\mathrm{fix}}\bigl(c_\nu(x,t)\bigr)
 =(c_\nu)_*(\partial_t).
\]
The overlap hypotheses make this a single smooth field on an open
neighborhood of the prescribed product images, not merely a field on
their central faces.  On the boundary it points strictly inward.
Choose any smooth field \(Y\), defined near the boundary and strictly
inward there.  Extend \(X_{\mathrm{fix}}\) slightly beyond the smaller
prescribed images.  With a cutoff \(\chi\), equal to one on those images
over \(O_0\) and supported over \(O_1\), put
\[
 X=\chi X_{\mathrm{fix}}+(1-\chi)Y.
\]
The cone of inward-pointing vectors is convex, so \(X\) remains strictly
inward.  Extend it to a neighborhood of the boundary.  Compactness and
the inverse function theorem give a uniform \(b>0\) for which the
positive-time flow of \(X\) is a collar embedding.

On the region where \(\chi=1\), the new flow and each prescribed collar
solve the same autonomous initial-value problem throughout the retained
product germ.  Uniqueness of integral curves makes them equal there.
The last assertion follows because this is open-germ equality in the
sense of \cref{def:all-jet-agreement}.
\end{proof}

In \cref{sec:relative-extensions}, this lemma is applied five times to
the model spectator balls and ten times to the realized spectator balls.
The compatibility checks precede those applications.  Taking a minimum
of the resulting fifteen positive widths is legitimate only afterward,
which is why \(u_{\mathrm{cmp}}\) is defined at
\eqref{eq:comparison-depth} rather than at the vertex stage.

\subsection{Signed internal bicollars}

Let \(E_{e,u}\) be the internal disk separating the local and spectator
halves of \(K_u\).  Orient its disk factor by the boundary orientation of
the local half.  The spectator boundary orientation is then the opposite
one.  A signed bicollar is written
\[
 c_{e,u}^{E_e}:E_e\times(-\eta,\eta)\longrightarrow K_u,
\]
with negative coordinate on the local side and positive coordinate on the
spectator side.  If \(s_{\mathrm{loc}},s_{\mathrm{sp}}\ge0\) are the two
inward variables, the endpoint maps have the formulas
\begin{align}
 \widehat\Theta_{e,u}(z,s_{\mathrm{loc}})
 &=c_{e,u}^{E_e}(z,-s_{\mathrm{loc}}),
 \label{eq:appendix-local-bicollar}\\
 \Xi^z_{e,u}(z,s_{\mathrm{sp}})
 &=c_{e,u}^{E_e}(z,+s_{\mathrm{sp}}).
 \label{eq:appendix-spectator-bicollar}
\end{align}
Both are orientation preserving because the induced orientations on the
two copies of \(E_e\) are opposite.

\begin{lemma}[All-jet two-sided gluing]
\label{lem:all-jet-two-sided-gluing}
Let
\[
 K_u=K_{e,u}^{\mathrm{loc}}\cup_{E_{e,u}}L_{e,u}^{\mathrm{sp}}
\]
and suppose smooth positive diffeomorphisms on the two closed halves
extend to one signed bicollar and both have coordinate expression
\[
 (z,t)\longmapsto(z,t).
\]
Then their union is a smooth orientation-preserving diffeomorphism.  Its
inverse is obtained by gluing the inverse half-maps.
\end{lemma}

\begin{proof}
The two maps agree on an open neighborhood of the central disk in the
signed coordinate, not only on the disk itself.  Their union is therefore
locally one smooth map there and is smooth away from the disk by
hypothesis.  The same argument applies to the inverse formulas.  Positivity
holds on either half and hence everywhere by connectedness.
\end{proof}

For the maps prepared in \cref{prop:fresh-naturalized-representatives},
\eqref{eq:internal-bicollar-germs} gives more explicitly, for every
multi-index \(\alpha\) and \(m\ge0\),
\begin{align*}
 \partial_z^\alpha\partial_t^m
 \left[
  (c_{e,w}^{E_e})^{-1}
  \widehat\Theta_{e,w}\widehat\phi_e^{\mathrm{cut}}
  \widehat\Theta_{e,v}^{-1}c_{e,v}^{E_e}(z,t)-(z,t)
 \right]&=0,\\
 \partial_z^\alpha\partial_t^m
 \left[
  (c_{e,w}^{E_e})^{-1}
  \Xi^z_{e,w}(\Xi^z_{e,v})^{-1}
  c_{e,v}^{E_e}(z,t)-(z,t)
 \right]&=0.
\end{align*}
These equations are the differential content of the corrected
local/spectator gluing.  The disk \(E_e\) here is internal to the cut ball;
it is not the global exterior disk \(E\).

\subsection{Fixed collar versus fixed boundary}

For \(M=D^2\) or \(D^3\), fix a specified smooth closed full collar
\[
 c:\partial M\times[0,a]\longrightarrow M,\qquad
 C=c(\partial M\times[0,a]).
\]
Define, with the compact-open \(C^\infty\)-topology,
\begin{align*}
 G_C&=\Diff^\infty(M\mathbin{\mathrm{rel}}C),\\
 G_J&=\{g\in\Diff^\infty(M):
       j_{\partial M}^\infty g=j_{\partial M}^\infty\id\},\\
 G_\partial&=\Diff^\infty(M\mathbin{\mathrm{rel}}\partial M).
\end{align*}

\begin{lemma}[Retention of a specified full collar]
\label{lem:specified-collar-components}
The inclusion \(G_C\hookrightarrow G_\partial\) induces a bijection on
path components.
\end{lemma}

\begin{proof}
 The specified collar is compared to pointwise boundary fixing in two stages:
first fixed-tube data are compared with infinite-jet data, then infinite-jet
data are compared with boundary data.  Keeping both stages visible is what
allows the original full collar, rather than an unspecified thinner one, to
remain fixed in the relative mapping class.

Equip a slightly larger collar with a product metric.  The prescribed
\(u\)-lines are normal geodesics, and a radial contraction supported in
the outer buffer makes the specified \(C\), not a smaller replacement,
an interior normal tube in Cerf's sense.  Cerf's fixed-tube versus
fixed-infinite-jet comparison gives
\[
 \pi_0(G_C)\xrightarrow{\cong}\pi_0(G_J),
\]
and his fixed-infinite-jet versus pointwise-boundary comparison gives
\[
 \pi_0(G_J)\xrightarrow{\cong}\pi_0(G_\partial)
\]
\cite[II.4.2.3, Corollary~3; II.5.2.1, Proposition~9 and
Corollary~2]{Cerf1961}.  These are two distinct steps; the second may not
be omitted.  Their composition proves the claim.
\end{proof}

\begin{lemma}[Jointly smooth representative of a path]
\label{lem:jointly-smooth-path}
Let \(A\subset M\) be fixed.  Suppose
\[
 g_0,g_1\in\Diff^\infty(M\mathbin{\mathrm{rel}}A)
\]
lie in the same path component
for the \(C^\infty\)-topology, then they are joined by a jointly smooth
isotopy through maps fixed on \(A\).  The isotopy can be made constant in
time near both endpoints.
\end{lemma}

\begin{proof}
Cerf's local smooth endpoint section supplies a neighborhood \(V\) of the
identity and a smoothly parameterized isotopy from \(\id\) to every
element of \(V\) \cite[Lemma~1.5.3]{Cerf1961}.  Given a continuous path
\(\gamma\) from \(g_0\) to \(g_1\), compactness of its parameter interval
and the topological-group structure give a subdivision
\(0=t_0<\cdots<t_m=1\) for which
\[
 d_i=\gamma(t_{i+1})\gamma(t_i)^{-1}\in V.
\]
Compose the local isotopy for \(d_i\) with \(\gamma(t_i)\), and
reparameterize time by a smooth function flat at zero and one.
Concatenation is then jointly smooth at every subdivision point and fixes
\(A\) throughout.
\end{proof}

\begin{theorem}[Relative three-ball rigidity]
\label{thm:relative-three-ball-rigidity}
Let \(h\in\Diff^+(D^3)\) be the identity on one specified closed full
boundary collar \(C\).  There is a jointly smooth isotopy
\[
 H_s\in\Diff^+(D^3),\qquad
 H_0=h,\quad H_1=\id,\quad H_s|_C=\id
\]
for every \(s\in[0,1]\).
\end{theorem}

\begin{proof}
Hatcher's equivalent form of the Smale conjecture gives
\[
 \Diff^\infty(D^3\mathbin{\mathrm{rel}}\partial D^3)\simeq *
\]
\cite[Appendix, p.~604]{Hatcher1983}.  Hence \(h\) and \(\id\) have the
same class in \(\pi_0(G_\partial)\).  By
\cref{lem:specified-collar-components}, they already have the same class
in \(\pi_0(G_C)\).  Apply \cref{lem:jointly-smooth-path} with \(A=C\).
\end{proof}

\begin{remark}[Exact scope]
The theorem retains the originally specified collar through the entire
path.  It is not a uniqueness theorem for relative diffeomorphisms and
does not identify two maps from their homology actions.  In the main
proof it is applied only after the complete protected collar has been
shown fixed by the route defect.
\end{remark}

%% file: P2 copy/appendices/f_local_positive_slide.tex
\section{The local positive two-site slide}
\label{app:local-positive-slide}

This appendix proves the local input stated in
\cref{thm:positive-two-site-input}.  The point of the construction is to
specify a relative diffeomorphism from geometric data, rather than to infer
one from the four homology classes in
\eqref{eq:local-positive-slide-rows}.  We therefore keep separate the small
ball which constructs the slid disk, the larger two-handle sector which
supports the map, and the two balls obtained by cutting that sector.
Write \(W_{\mathfrak C}\) for the frozen oriented compression-body sector
with the old complete marking, and \(W_{\mathfrak C^\gamma}\) for the same
sector with the slid complete marking.

Fix throughout the exact push-off, band, smoothing boxes, dual band, and
exterior-interface germ supplied in \cref{thm:positive-two-site-input}.
Every coordinate chosen below is adapted to those objects.  In particular,
no occurrence of \(D_2^{\mathrm{po}},\gamma,\gamma^\vee\), or \(E_\gamma\)
denotes a newly selected replacement.

The construction has five geometric transitions.  First the prescribed band
sum produces the slid disk inside a small regular neighborhood.  Next the
old and slid disk systems are shown to cut the same product sector, while a
larger sector supplies the two cut balls on which the map will live.  The
finite boundary dictionary then records the actual faces, ribbons, pairings,
and detector collar.  Finally, the cellular boundary map is smoothed relative
to those data, extended across the cut balls, and reglued.  Keeping these
roles separate is essential: the small neighborhood constructs the disk, but
the larger cut-ball extension is what supplies the relative diffeomorphism.

\subsection{The product model and the small slide ball}

Let \(Q\) be a coordinate disk in the high boundary which contains the four
supplied handle feet and the prescribed joining-band neighborhoods in its
interior.  This only restricts the ambient chart.  Write the two oriented
handles as
\begin{equation}
 H_r=[-2,2]\times D^2,
 \qquad
 \{-2,2\}\times D^2\subset\Int(Q),
 \qquad r=1,2,
 \label{eq:appf-handle-model}
\end{equation}
with orientation \(dt\wedge dx\wedge dy\).  Their co-cores and chosen
positive normals are
\begin{equation}
 D_r=\{0\}\times D^2,
 \qquad n_r=\partial_t.
 \label{eq:appf-cocores}
\end{equation}
The product coordinates on the lateral annuli
\([-2,2]\times\partial D^2\) induce the framings used below.

Let \(\varepsilon>0\) be the constant height of the prescribed positive
product push-off.  After rescaling the handle coordinate, without moving the
push-off, assume \(\varepsilon<1/10\) and write
\begin{equation}
 D_2^{\mathrm{po}}=\{\varepsilon\}\times D^2\subset H_2.
 \label{eq:appf-positive-pushoff}
\end{equation}
Thus \(D_2^{\mathrm{po}}\) is the push-off in the direction \(n_2\), and it is
disjoint from \(D_1\cup D_2\).  Let \(a_\gamma\) be the oriented core of
the prescribed band, including its short lateral-annulus segments.  The
hypotheses of \cref{thm:positive-two-site-input} put its first endpoint on
\(m_1=\partial D_1\), its second on
\(\partial D_2^{\mathrm{po}}\), away from the two diagonal dual-row points,
and its interior away from both boundary circles and every other protected
marking.

Parametrize the already prescribed high-boundary rectangle by
\(\bar\gamma=[-1,1]\times[0,1]\) with its product orientation and its
short sides at \(v=0,1\).  The supplied boundary-parallel push-in datum is
a smooth graph in the frozen inward collar: for its recorded function
\(b_\gamma\), that same prescribed band is
\begin{equation}
 (u,v)\longmapsto
 \bigl(\bar\gamma(u,v),s=b_\gamma(u,v)\bigr),
 \qquad
 0\le b_\gamma<\varepsilon/4,\qquad
 b_\gamma(u,0)=b_\gamma(u,1)=0.
 \label{eq:appf-band-pushin}
\end{equation}
The graph is unchanged at the attaching short sides, and its push-in datum
carries the constant product normal of the boundary rectangle to the
supplied framing.  Thus \eqref{eq:appf-band-pushin} records the fixed band
\(\gamma\), rather than constructing a new one.  Its supplied orientation
makes the boundary band sum positive.

\begin{lemma}[Small slide ball]
\label{lem:appf-small-slide-ball}
The regular neighborhood
\[
 B_\gamma^{\mathrm{sl}}
 =\overline{N(D_1\cup D_2^{\mathrm{po}}\cup a_\gamma)}
\]
is a closed \(3\)-ball.  Its three inward disk faces are product-parallel
copies of \(D_1\), \(D_2^{\mathrm{po}}\), and the smoothed oriented disk
\[
 D_1^\gamma=D_1\natural_\gamma D_2^{\mathrm{po}}.
\]
The last disk is embedded, its boundary is the positive band sum, and it
is disjoint from \(D_2\).  We put \(D_2^\gamma=D_2\).
\end{lemma}

\begin{proof}
The two disks are disjoint, and the interior of \(a_\gamma\) misses both.
The regular-neighborhood disk-slide construction
\cite[Section~4, disk-slide construction]{GhigginiLisca2014} identifies
their neighborhood with a \(3\)-ball;
the complement of its high-boundary pair of pants consists of the three
stated disk faces.  The third is obtained by deleting the two attaching
intervals and adjoining the long sides of the rectangle
\eqref{eq:appf-band-pushin}.

In each prescribed band-corner smoothing box take adapted oriented quadrant
coordinates \((r,s)\in[0,1]^2\) in which its fixed rounding is represented
by \(r^2+s^2=\eta^2\), \(r,s\ge0\), for one common recorded \(\eta\).
The four supplied smoothing boxes are disjoint.  The result is a disk,
because it is a boundary connected sum of two disks, and is embedded,
because the disk pieces, band interior, and smoothing boxes are mutually
disjoint.  Its boundary orientation is the chosen positive band-sum
orientation, so
\begin{equation}
 [\partial D_1^\gamma]=[m_1]+[m_2].
 \label{eq:appf-positive-meridian}
\end{equation}
Finally, take the regular neighborhood smaller than the positive distance
from \(D_1\cup D_2^{\mathrm{po}}\cup a_\gamma\) to \(D_2\).  This proves the asserted
disjointness.  Notice that the frontier of this small ball contains both
an old and a slid disk face.  Thus this ball constructs \(D_1^\gamma\),
but it cannot be the support of a map which is fixed on its whole
frontier.  Only the stated local regular-neighborhood conclusion is used;
the subsequent absolute minimal-disk-system assertion in the cited source
is not imported.
\end{proof}

\begin{lemma}[Completeness of the two disk systems]
\label{lem:appf-relative-completeness}
The ordered systems \((D_1,D_2)\) and
\((D_1^\gamma,D_2^\gamma)\) are complete relative co-core systems for
the same two-handle compression body.  Cutting the entire compression
body along either pair produces the underlying product compression body,
not a \(3\)-ball.
\end{lemma}

\begin{proof}
Cutting \(H_r\) at \(t=0\) gives the half-handles
\([-2,0]\times D^2\) and \([0,2]\times D^2\).  Each is absorbed into the
product collar on its attaching foot.  Cutting both handles therefore
recovers the product region, relative to the incoming boundary and the
complement of the four foot collars.

For the slid pair, first cut along \(D_2\).  The strip between
\(D_2=\{0\}\times D^2\) and
\(D_2^{\mathrm{po}}=\{\varepsilon\}\times D^2\)
then becomes a boundary product \(D^2\times[0,\varepsilon]\).  Push the
\(D_2^{\mathrm{po}}\)-lobe of \(D_1^\gamma\), together with the adjacent half of the
band, monotonically through this product.  At time \(u\), move the slice
\(D^2\times\{\varepsilon(1-u)\}\) toward the attaching short side.  At
\(u=1\) the lobe and the two adjacent band strips cancel, leaving \(D_1\).
The four corner roundings move inside their disjoint quadrant boxes, so
this is a proper isotopy with no self-intersection.  It is fixed off
\(B_\gamma^{\mathrm{sl}}\) and on the incoming boundary.  Cutting the
remaining disk therefore gives the same product region as the old pair.
\end{proof}

\subsection{The larger sector and the two cut balls}

Let \(C_\gamma\) be the closed product-ended piece cut off by the supplied
interface \(E_\gamma\).  In an adapted product coordinate, rescaled without
moving the interface, write \(C_\gamma=Q\times[1-\tau,1]\) with
\(0<\tau<1/10\).  Its rounded frontier against the unchanged product region
is precisely the prescribed disk
\begin{equation}
 E_\gamma=
 \bigl(Q\times\{1-\tau\}\bigr)
 \cup\bigl(\partial Q\times[1-\tau,1]\bigr).
 \label{eq:appf-interface-disk}
\end{equation}
Let \(U_\gamma\) be obtained from \(C_\gamma\) by adjoining both complete
handles.  The interface hypothesis places the prescribed bands strictly
inside this sector.  Shrinking only the auxiliary regular neighborhood if
necessary gives
\(B_\gamma^{\mathrm{sl}}\subset U_\gamma\).

\begin{lemma}[Sector and cut balls]
\label{lem:appf-sector-cut-balls}
The sector \(U_\gamma\) is a genus-two handlebody and meets the closure of
its complement exactly in \(E_\gamma\).  Its exposed boundary
\[
 P=\overline{\partial U_\gamma\setminus E_\gamma}
\]
is a genus-two surface with one boundary component
\(\delta=\partial E_\gamma\).  Both cut manifolds
\begin{equation}
 K_{\mathfrak C}
 =U_\gamma\mathbin{\backslash\!\backslash}(D_1\cup D_2),
 \qquad
 K_{\mathfrak C^\gamma}
 =U_\gamma\mathbin{\backslash\!\backslash}
 (D_1^\gamma\cup D_2^\gamma)
 \label{eq:appf-two-cut-balls}
\end{equation}
are \(3\)-balls.  Their boundaries contain, respectively,
\[
 D_1^-,D_1^+,D_2^-,D_2^+,
 \qquad
 (D_1^\gamma)^-,(D_1^\gamma)^+,
 (D_2^\gamma)^-,(D_2^\gamma)^+,
\]
and both contain the same interface disk \(E_\gamma\).
\end{lemma}

\begin{proof}
The piece \(C_\gamma\) is a \(0\)-handle.  Attaching the two products
\([-2,2]\times D^2\) along their pairs of feet adds two \(1\)-handles,
so \(U_\gamma\) is a genus-two handlebody.  Its explicit product
description shows that its only interface with the complement is
\eqref{eq:appf-interface-disk}.  Removing this disk from the boundary of
a genus-two handlebody gives the stated surface \(P\), together with the
directed collar of \(\delta\) inherited from the rounded coordinates.

After cutting the old disks, \(C_\gamma\) has four product half-handles
attached along boundary disks.  Attaching a ball to a ball along a disk
is again a ball: in collar coordinates the attached piece is compressed
by \((z,s)\mapsto(z,s/2)\).  Applying this four times proves that
\(K_{\mathfrak C}\) is a ball and identifies the four signed faces.
For the slid cut, first cut \(D_2\) and use the inverse-lobe isotopy from
\cref{lem:appf-relative-completeness}; it takes \(D_1^\gamma\) to \(D_1\)
in the cut sector and fixes \(E_\gamma\).  The remaining cut is then the
same four-half-handle construction.  This proves independently that the
second cut manifold is a ball.
\end{proof}

The balls in \eqref{eq:appf-two-cut-balls}, rather than the small ball
\(B_\gamma^{\mathrm{sl}}\), are the domain and target of the extension.

\subsection{The embedded dual row}

In \(P\), retain the prescribed dual band \(\gamma^\vee\): the narrow
boundary rectangle parallel to the old product band, running from the
\(\ell_2\)-side to a positive push-off of the \(\ell_1\)-side on the
specified side of \(\bar\gamma\), with its second short side oriented
oppositely to \(\ell_1\).  Its supplied interior is disjoint from all four
old curves away from its ends.  Define
\begin{equation}
 \ell_1^\gamma=\ell_1,
 \qquad
 \ell_2^\gamma
 =\ell_2\natural_{\gamma^\vee}(-\ell_1)^+.
 \label{eq:appf-dual-band}
\end{equation}

\begin{lemma}[Geometric rows and signs]
\label{lem:appf-geometric-rows}
The four slid curves are embedded, oriented, and product framed.  Their
oriented classes are
\begin{equation}
 \begin{aligned}
 [m_1^\gamma]&=[m_1]+[m_2],&
 [\ell_1^\gamma]&=[\ell_1],\\
 [m_2^\gamma]&=[m_2],&
 [\ell_2^\gamma]&=[\ell_2]-[\ell_1].
 \end{aligned}
 \label{eq:appf-four-classes}
\end{equation}
After the prescribed relative bigon removal, the actual intersections are
\begin{equation}
 m_r^\gamma\mathbin{\cdot}\ell_s^\gamma=\delta_{rs},
 \qquad
 m_r^\gamma\cap\ell_s^\gamma=\varnothing\quad(r\ne s),
 \qquad
 m_1^\gamma\cap m_2^\gamma=\varnothing,
 \qquad
 \ell_1^\gamma\cap\ell_2^\gamma=\varnothing.
 \label{eq:appf-geometric-pairing}
\end{equation}
Cutting along either disk system turns each longitude into an oriented
arc from the negative to the positive copy of its disk face; its product
framing becomes a ribbon neighborhood.
\end{lemma}

\begin{proof}
The boundary components of the meridian pair of pants are
\(m_1,m_2,-m_1^\gamma\); those of the longitude pair of pants are
\(\ell_2,-\ell_1,-\ell_2^\gamma\).  Their oriented boundary relations
give \eqref{eq:appf-four-classes}, including its two independent signs.

Retain the original positive points \(m_1\cap\ell_1\) and
\(m_2\cap\ell_2\) outside the band neighborhoods.  Initially
\(m_1^\gamma\) meets \(\ell_2^\gamma\) twice: the \(m_2\)-lobe meets the
\(\ell_2\)-piece positively, while the \(m_1\)-piece meets the
\(( -\ell_1)^+\)-piece negatively.  Parallel routing of the two bands
makes these points the corners of an embedded bigon disjoint from every
other curve.  Pushing the longitude side across this bigon removes both
points and preserves the product framing.  All other cross pairs are
disjoint by construction, proving \eqref{eq:appf-geometric-pairing}
geometrically.  Cutting at a longitude--co-core crossing separates a
small interval into endpoints on the two signed faces; cutting its framed
normal interval at the same time gives the stated ribbon.
\end{proof}

\subsection{A complete dictionary on the two cut spheres}
\label{subsec:appf-cell-dictionary}

We now make the boundary map finite and explicit.  Write
\(\mathsf e_\gamma\) for the cell vertex representing the local
interface disk \(E_\gamma\); this is not the global interface symbol
\(E\) of \cref{def:supplied-protected-sector}.  On the old sphere use
the five disk vertices
\[
 \mathcal V^{\mathrm{o}}
 =\{\mathsf e_\gamma,1-,1+,2-,2+\};
\]
on the slid sphere use
\[
 \mathcal V^\gamma
 =\{\mathsf e_\gamma,1\gamma-,1\gamma+,2\gamma-,2\gamma+\}.
\]
Let \(\nu:\mathcal V^{\mathrm{o}}\to\mathcal V^\gamma\) be the displayed
index-preserving bijection.  The oriented fat-tree edges are
\begin{equation}
 s_1:\mathsf e_\gamma\longrightarrow1-,
 \quad c_1:1-\longrightarrow1+,
 \quad s_2:\mathsf e_\gamma\longrightarrow2-,
 \quad c_2:2-\longrightarrow2+,
 \label{eq:appf-tree}
\end{equation}
and the target has the correspondingly decorated four edges.  The edges
\(c_1,c_2\) are the actual dual arcs from
\cref{lem:appf-geometric-rows}; \(s_1,s_2\) are auxiliary arcs chosen in
the complement of their ribbons.

Put
\[
 n_{\mathsf e_\gamma}=n_{1-}=n_{2-}=4,
 \qquad n_{1+}=n_{2+}=2.
\]
For every \(v\in\mathcal V^{\mathrm{o}}\) and
\(1\le j\le n_v\), with \(j\) read cyclically, take vertices
\(x_{v,j}^{\mathrm{o}},y_{v,j}^{\mathrm{o}}\), inner edges
\[
 \iota_{v,j}^{\mathrm{o}}:
 x_{v,j}^{\mathrm{o}}\longrightarrow x_{v,j+1}^{\mathrm{o}},
\]
outer edges
\[
 \omega_{v,j}^{\mathrm{o}}:
 y_{v,j}^{\mathrm{o}}\longrightarrow y_{v,j+1}^{\mathrm{o}},
\]
and radial edges
\[
 \rho_{v,j}^{\mathrm{o}}:
 x_{v,j}^{\mathrm{o}}\longrightarrow y_{v,j}^{\mathrm{o}}.
\]
Use the same definitions with superscript \(\gamma\) and vertex \(\nu(v)\)
on the target sphere.  This is a complete list of the thirty-two vertices
and the forty-eight inner, outer, and radial edges on either sphere.

The attachment names for the outer edges are fixed by
\begin{equation}
\begin{array}{c|cccc}
v&\omega_{v,1}&\omega_{v,2}&\omega_{v,3}&\omega_{v,4}\\ \hline
\mathsf e_\gamma&
a_{\mathsf e_\gamma,s_1}&f_{\mathsf e_\gamma,0}&
a_{\mathsf e_\gamma,s_2}&f_{\mathsf e_\gamma,1}\\
1-&a_{1-,s_1}&f_{1-,0}&a_{1-,c_1}&f_{1-,1}\\
2-&a_{2-,s_2}&f_{2-,0}&a_{2-,c_2}&f_{2-,1}
\end{array}
\qquad
\begin{array}{c|cc}
v&\omega_{v,1}&\omega_{v,2}\\ \hline
1+&a_{1+,c_1}&f_{1+}\\
2+&a_{2+,c_2}&f_{2+}
\end{array}.
\label{eq:appf-outer-edge-names}
\end{equation}
The target table is obtained by applying \(\nu\) to every
non-\(\mathsf e_\gamma\)
vertex and decorating each tree-edge name.  For every tree edge \(e\),
add two long edges \(l_e,r_e\), directed from its initial to its terminal
vertex.  These eight long edges bring the total to fifty-six.

The following formulas list all twenty-six faces and all of their cyclic
words.  They apply once to the old data and once to the decorated target
data:
\begin{align}
 F_v&:
 \iota_{v,1}\iota_{v,2}\cdots\iota_{v,n_v},
 &&v\in\mathcal V^{\mathrm{o}},
 \label{eq:appf-core-face-words}\\
 C_{v,j}&:
 \rho_{v,j}\omega_{v,j}\rho_{v,j+1}^{-1}\iota_{v,j}^{-1},
 &&v\in\mathcal V^{\mathrm{o}},\ 1\le j\le n_v,
 \label{eq:appf-collar-face-words}\\
 R_e&:
 l_ea_{\operatorname{ter}(e),e}^{-1}
 r_e^{-1}a_{\operatorname{ini}(e),e}^{-1},
 &&e\in\{s_1,c_1,s_2,c_2\}.
 \label{eq:appf-ribbon-face-words}
\end{align}
Here the five \(F_v\) are the interface disk and four signed disk faces,
the sixteen \(C_{v,j}\) are their full collar sectors, and the four
\(R_e\) are the tree ribbons.  The remaining face \(Z\) has the following
complete sixteen-edge boundary word:
\begin{equation}
\begin{split}
 &(f_{\mathsf e_\gamma,0})^{-1}r_{s_1}
 (f_{1-,1})^{-1}r_{c_1}
 (f_{1+})^{-1}l_{c_1}^{-1}(f_{1-,0})^{-1}l_{s_1}^{-1}\\
 &\qquad\cdot
 (f_{\mathsf e_\gamma,1})^{-1}r_{s_2}
 (f_{2-,1})^{-1}r_{c_2}
 (f_{2+})^{-1}l_{c_2}^{-1}(f_{2-,0})^{-1}l_{s_2}^{-1}.
\end{split}
\label{eq:appf-complement-word}
\end{equation}
For the target, decorate this word as above.  Its successive source
vertices are
\begin{equation}
\begin{split}
 y_{\mathsf e_\gamma,3}&,y_{\mathsf e_\gamma,2},
 y_{1-,1},y_{1-,4},y_{1+,1},y_{1+,2},y_{1-,3},y_{1-,2},
 y_{\mathsf e_\gamma,1},\\
 &y_{\mathsf e_\gamma,4},y_{2-,1},y_{2-,4},
 y_{2+,1},y_{2+,2},y_{2-,3},y_{2-,2},
 y_{\mathsf e_\gamma,3}.
\end{split}
\label{eq:appf-complement-vertices}
\end{equation}
Thus every consecutive pair, including the last and first edges, shares
the indicated endpoint.

For clarity, the source--target product dictionary is:
\begin{center}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.17\textwidth}
 >{\raggedright\arraybackslash}p{0.22\textwidth}
 >{\raggedright\arraybackslash}p{0.29\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
faces & target & prescribed map & pairing or role\\
\midrule
\(F_{\mathsf e_\gamma}^{\mathrm{o}}\) &
\(F_{\mathsf e_\gamma}^\gamma\) & identity in the fixed disk chart
\(d_{\mathsf e_\gamma}\) and its normal collar & interface\\
\(F_{r-}^{\mathrm{o}}\) & \(F_{r\gamma-}^\gamma\) &
\(d_{r-}^{\mathrm{o}}\times t\) to
\(d_{r\gamma-}^\gamma\times t\) & paired with \(F_{r+}\)\\
\(F_{r+}^{\mathrm{o}}\) & \(F_{r\gamma+}^\gamma\) &
\(d_{r+}^{\mathrm{o}}\times t\) to
\(d_{r\gamma+}^\gamma\times t\) & paired with \(F_{r-}\)\\
\(C_{v,j}^{\mathrm{o}}\) & \(C_{\nu(v),j}^\gamma\) &
\(\kappa_{\nu(v),j}^\gamma\circ{\kappa_{v,j}^{\mathrm{o}}}^{-1}\) &
pointwise product map on the entire collar\\
\(R_e^{\mathrm{o}}\) & \(R_e^\gamma\) &
\(\varrho_e^\gamma\circ{\varrho_e^{\mathrm{o}}}^{-1}\) & actual dual ribbon
for \(e=c_r\), auxiliary ribbon for \(e=s_r\)\\
\(Z^{\mathrm{o}}\) & \(Z^\gamma\) & indexed affine map after coning & sole
unmarked complementary disk\\
\bottomrule
\end{tabularx}
\end{center}
In the two signed-face rows \(r=1,2\); in the collar row
\(v\in\mathcal V^{\mathrm{o}}\) and \(1\le j\le n_v\); and in the ribbon
row \(e\in\{s_1,c_1,s_2,c_2\}\).  These displayed finite ranges are part
of the dictionary.

Every inner edge occurs once in a core word and inversely in a collar
word.  Every radial edge occurs oppositely in two adjacent collar words;
every attachment edge occurs in a collar and inversely in a ribbon;
every free outer edge occurs in a collar and inversely in \(Z\); and every
long edge occurs in a ribbon and inversely in \(Z\).  Thus each of the
fifty-six edges occurs twice with opposite orientations.  There are
thirty-two vertices and twenty-six faces, and
\begin{equation}
 32-56+26=2.
 \label{eq:appf-euler-check}
\end{equation}
The word \eqref{eq:appf-complement-word} is the boundary walk of a regular
neighborhood of the tree \eqref{eq:appf-tree}.  At each vertex, the core,
collar, ribbon, and complementary corners occur once in the displayed
cyclic order.  Hence every vertex link is a circle.  The connected complex
is therefore a closed oriented surface of Euler characteristic two, so it
is the whole cut sphere; in particular \(Z\) is a disk and no face is
missing.

Put an interior vertex \(z^{\mathrm{o}}\) in \(Z^{\mathrm{o}}\) and
\(z^\gamma\) in \(Z^\gamma\), and cone the sixteen edges in
\eqref{eq:appf-complement-word}.  Denote the resulting triangles by
\(T_j^{\mathrm{o}}\) and \(T_j^\gamma\), \(1\le j\le16\), in boundary
order.  There are no other complementary triangles.

The four \(\mathsf e_\gamma\)-collar rectangles carry coordinates
\begin{equation}
 (\theta,u)\in(\mathbb R/\mathbb Z)\times[-1,1],
 \qquad
 \theta=0,\tfrac14,\tfrac12,\tfrac34
 \label{eq:appf-delta-coordinates}
\end{equation}
on their radial edges.  Choose the trace of the detector
\(b_\delta\) to be \(\rho_{\mathsf e_\gamma,1}\), directed from
\(u=-1\) on the \(E_\gamma\)-side to \(u=1\) on the \(P\)-side.  The
union
\(C_{\mathsf e_\gamma,4}\cup C_{\mathsf e_\gamma,1}\) is its framed
ribbon.  Its two outside radial
edges record the normal and product framing, and its incident inner and
outer edges record both endpoint and tangent germs.  The rectangles
\(R_{c_1},R_{c_2}\) are precisely the two geometric dual-arc ribbons.
Thus the cellulation contains every signed disk face, dual arc, framing
ribbon, product collar, detector trace, and auxiliary cutting arc.

\begin{proposition}[Complete cut-sphere map]
\label{prop:appf-cut-sphere-map}
There is an orientation-preserving cellular homeomorphism
\[
 \phi_\gamma^{\mathrm{PL}}:
 (\partial K_{\mathfrak C},\mathcal Q_{\mathfrak C})
 \longrightarrow
 (\partial K_{\mathfrak C^\gamma},
  \mathcal Q_{\mathfrak C^\gamma})
\]
which is the identity on \(E_\gamma\) and its product germ, maps every
signed old disk face and its complete normal collar to the corresponding
slid face, maps the actual old dual arcs and ribbons to the actual slid
ones, and is the prescribed pointwise product map on every collar.  It
intertwines each source minus-to-plus pairing with its corresponding
target pairing, and therefore also intertwines their inverses.  On the
\(\delta\)-collar it is \((\theta,u)\mapsto(\theta,u)\), so the detector
has zero turns.
\end{proposition}

\begin{proof}
The complete vertex and edge assignment is, for every displayed finite
index,
\begin{align*}
 x_{v,j}^{\mathrm{o}}&\longmapsto x_{\nu(v),j}^\gamma&
 y_{v,j}^{\mathrm{o}}&\longmapsto y_{\nu(v),j}^\gamma,\\
 \iota_{v,j}^{\mathrm{o}}&\longmapsto\iota_{\nu(v),j}^\gamma&
 \omega_{v,j}^{\mathrm{o}}&\longmapsto\omega_{\nu(v),j}^\gamma&
 \rho_{v,j}^{\mathrm{o}}&\longmapsto\rho_{\nu(v),j}^\gamma,\\
 l_e^{\mathrm{o}}&\longmapsto l_e^\gamma&
 r_e^{\mathrm{o}}&\longmapsto r_e^\gamma.
\end{align*}
Map the five disk cores, sixteen collar rectangles, and four ribbons by
the product maps in the dictionary.  Send \(z^{\mathrm{o}}\) to
\(z^\gamma\) and map \(T_j^{\mathrm{o}}\) affinely and orientation
preservingly to \(T_j^\gamma\), for each \(1\le j\le16\).  The cyclic
words show that adjacent formulas agree on every common edge.  The map is
bijective on vertices, edges, and faces and preserves every face
orientation, so it is an orientation-preserving homeomorphism of the
whole spheres.

Let \(j_r^{\mathrm{o}}\) and \(j_r^\gamma\) be the
orientation-reversing pairings of the two signed copies of the \(r\)-th
disk.  The paired disk maps use the same normal-side coordinate, whence
\begin{equation}
 \phi_\gamma^{\mathrm{PL}}j_r^{\mathrm{o}}(z)
 =j_r^\gamma\phi_\gamma^{\mathrm{PL}}(z),
 \qquad r=1,2.
 \label{eq:appf-pl-pairing}
\end{equation}
The \(\mathsf e_\gamma\)-rows are literal identities, and the
\(c_r\)-rows are the
actual geometric ribbons of \cref{lem:appf-geometric-rows}.  Finally,
\eqref{eq:appf-delta-coordinates} is preserved pointwise, with no term
\(\theta\mapsto\theta+qu\).  Thus both endpoint germs, the directed
tangent, the chosen normal, and the two framing edges of \(b_\delta\)
are transported with \(q=0\).
\end{proof}

\subsection{A smooth boundary representative}

The cellular map fixes the incidence and relative class, but agreement
of affine values along a cell edge is not yet agreement of smooth germs.
We next construct the smooth boundary map which will be extended over the
balls.

The smooth representative is built in the same order as the cellular one.
First choose compatible vertex and edge charts, then use the prescribed
product maps on the protected faces and ribbons.  The only free piece is the
complementary disk: an interpolation of the boundary circle map fills it
while remaining the identity near its center.  The resulting sphere map has
the same full annular germ as the cellular map, and the Alexander family
records that the two fillings lie in the same topological relative class.

Let \(\mathcal P_\partial^{\mathrm{o}}\) be a closed regular neighborhood
of the first twenty-five faces in the dictionary: it contains the
interface and its collar, all signed disk faces and collars, all four
ribbons, the inherited site collars, the directed \(\delta\)-collar, and
the full framed detector trace.  Its complementary face is the single
disk \(Z_0^{\mathrm{o}}\).  Round the finitely many corners of the common
boundary inside the prescribed face collars and adjoin to
\(Z_0^{\mathrm{o}}\) a smaller closed product collar of that rounded
boundary.  Denote the enlarged disk by \(Z^{\mathrm{o}}\) and the overlap
annulus by
\[
 A^{\mathrm{o}}
 =\mathcal P_\partial^{\mathrm{o}}\cap Z^{\mathrm{o}}.
\]
Make the identical indexed construction in the target.  Thus the two
pieces cover each sphere and overlap in one full closed annulus, not
merely in a circle.

At every vertex in a prescribed product chart, use that chart and its
indexed target chart.  At every remaining vertex choose a small oriented
smooth disk chart, and choose the target chart simultaneously so that the
local indexed map is the coordinate identity.  Make these vertex disks
disjoint.  For each open edge, remove the charted endpoint intervals and
choose a two-sided tubular chart
\[
 (s,n)\in[a,b]\times[-\varepsilon_e,\varepsilon_e]
\]
whose \(s\)-coordinate agrees with the endpoint charts.  On a frozen edge
this is the prescribed product chart; on any other edge choose the target
chart by transporting the source chart through its indexed
parameterization.  Shrinking first the finitely many vertex disks and
then the edge strips makes every overlap the same coordinate expression
\((s,n)\mapsto(s,n)\).  The one-skeleton map is therefore smooth with one
two-sided germ at every vertex and edge.

On the five core faces use the frozen disk parameterizations, on the
sixteen collar faces their pointwise product parameterizations, and on
the four ribbon faces their oriented rectangle parameterizations.  Their
boundary variables are exactly the variables just fixed on the
one-skeleton.  Adjacent face germs hence agree on a full two-sided strip.
For a paired pair of signed disk faces, use the same normal variable and
define the positive-face map from the negative-face map by conjugating
with \(j_r^{\mathrm{o}}\) and \(j_r^\gamma\).  This gives a smooth
orientation-preserving diffeomorphism
\[
 \phi_{\gamma,\mathcal P}^{\mathrm{sm}}:
 \mathcal P_\partial^{\mathrm{o}}
 \longrightarrow\mathcal P_\partial^\gamma
\]
which preserves every protected disk, ribbon, collar, tangent, normal,
and framing in its actual product coordinates.

It remains to fill the sole disk \(Z^{\mathrm{o}}\).  Choose the source
and target smooth disk parameterizations simultaneously with their
collars.  For some \(0<r_A<1\), the overlap annuli are
\([r_A,1]\times\mathbb R/\mathbb Z\), and the protected map has the form
\[
 (r,\theta)\longmapsto(r,f(\theta)).
\]
Here the degree-one circle diffeomorphism has a smooth lift satisfying
\[
 f(\theta+1)=f(\theta)+1,
 \qquad f'(\theta)>0.
\]
For \(0\le s\le1\), put
\[
 f_s(\theta)=(1-s)\theta+s f(\theta).
\]
Then \(\partial_\theta f_s=(1-s)+sf'(\theta)>0\), so each \(f_s\) is a
circle diffeomorphism.  Choose \(0<r_0<r_1<r_A\) and an endpoint-flat
smooth function \(\eta:[0,1]\to[0,1]\) which is zero on \([0,r_0]\) and
one on \([r_1,1]\).  Define
\begin{equation}
 \phi_{\gamma,Z}^{\mathrm{sm}}(r,\theta)
 =\bigl(r,f_{\eta(r)}(\theta)\bigr).
 \label{eq:appf-smooth-disk-extension}
\end{equation}
It is the coordinate identity near the center and therefore smooth there.
It equals the protected product map on the whole overlap annulus.  For
\(r>0\), its angular Jacobian is
\((1-\eta(r))+\eta(r)f'(\theta)>0\); it preserves \(r\), and hence is an
orientation-preserving disk diffeomorphism.  Its inverse is obtained
radius by radius from the smooth inverses of the circle maps
\(f_{\eta(r)}\); it is the identity near the center and the fixed product
inverse near the annulus.  Endpoint flatness gives agreement to all orders
at the two radial seams.

The protected and complementary formulas glue to an
orientation-preserving sphere diffeomorphism
\begin{equation}
 \phi_\gamma^{\mathrm{sm}}:
 \partial K_{\mathfrak C}\longrightarrow
 \partial K_{\mathfrak C^\gamma}.
 \label{eq:appf-smooth-sphere-map}
\end{equation}
It represents the cellular relative class.  Indeed, on the inner disk
bounded by \(A^{\mathrm{o}}\), let \(p\) be the cellular filling and
\(q\) the smooth filling; they have the same boundary map.  Put
\(h=q^{-1}p\) and define
\begin{equation}
 H_s(x)=
 \begin{cases}
  s h(x/s),&|x|\le s,\\
  x,&s\le|x|\le1,
 \end{cases}
 \quad 0<s\le1,
 \qquad H_0=\id.
 \label{eq:appf-alexander-two-dimensional}
\end{equation}
The two expressions agree at \(|x|=s\), and the inverse uses \(h^{-1}\).
At \(s=0\), the inner image has norm at most \(s\), proving joint
continuity.  Thus \(q\circ H_s\) is an isotopy from \(q\) to \(p\).
Extending \(H_s\) by the identity on the full annulus and the protected
region compares the two sphere maps without changing any marked germ or
either pairing relation.

\subsection{Ball extension and relative smoothing}

The full boundary collar is extended by the product formula first.  Radial
extension across the inner \(3\)-ball supplies a homeomorphism with the
required collar behavior, but its cone point is not asserted to be smooth.
Doubling across the boundary and applying relative homeomorphism
approximation away from a thinner two-sided collar produces the smooth cut
map while preserving all marked germs and the relative class.

Choose a sufficiently small number \(\epsilon_{\mathrm{col}}>0\) and full
inward smooth collars
\[
 c^{\mathrm{o}}:\partial K_{\mathfrak C}
   \times[0,3\epsilon_{\mathrm{col}}]
 \longrightarrow K_{\mathfrak C},
 \qquad
 c^\gamma:\partial K_{\mathfrak C^\gamma}
   \times[0,3\epsilon_{\mathrm{col}}]
 \longrightarrow K_{\mathfrak C^\gamma},
\]
extending every fixed face-normal coordinate.  On
\(0\le t\le2\epsilon_{\mathrm{col}}\), prescribe
\begin{equation}
 c^{\mathrm{o}}(x,t)\longmapsto
 c^\gamma(\phi_\gamma^{\mathrm{sm}}(x),t).
 \label{eq:appf-full-collar-product}
\end{equation}
The complements of the open collars
\(t<2\epsilon_{\mathrm{col}}\) are closed balls.
Parameterize them by standard balls so that the boundary coordinates are
the \(t=2\epsilon_{\mathrm{col}}\) copies above.  If
\(\psi_\partial:S^2\to S^2\) is the resulting inner boundary map, extend
it radially by
\begin{equation}
 \mathcal A_{\psi_\partial}(ru)=r\psi_\partial(u),
 \qquad 0\le r\le1,\quad u\in S^2,
 \label{eq:appf-radial-ball-extension}
\end{equation}
with \(\mathcal A_{\psi_\partial}(0)=0\).  This is continuous at the
center, and its inverse is
\(\mathcal A_{\psi_\partial^{-1}}\).  It agrees with
\eqref{eq:appf-full-collar-product} at the inner seam.  The two formulas
therefore give a homeomorphism
\begin{equation}
 \Phi_\gamma^{\mathrm A}:
 K_{\mathfrak C}\longrightarrow K_{\mathfrak C^\gamma}
 \label{eq:appf-alexander-homeomorphism}
\end{equation}
which is a smooth orientation-preserving diffeomorphism on the full outer
collar \(0\le t<\epsilon_{\mathrm{col}}\).  We do not claim that the radial formula is
smooth at its cone point.

Double the two cut balls along their boundaries.  The signed collar
coordinate identifies a neighborhood of each equator with
\(S^2\times(-\epsilon_{\mathrm{col}},\epsilon_{\mathrm{col}})\), and the doubled map
\(\widehat\Phi_\gamma^{\mathrm A}\) has the smooth product formula
\[
 (x,t)\longmapsto(\phi_\gamma^{\mathrm{sm}}(x),t)
\]
there.  Let \(K\) be the equator together with the closed thinner
two-sided collar
\[
 S^2\times
 [-\epsilon_{\mathrm{col}}/2,\epsilon_{\mathrm{col}}/2].
\]
This closed set lies inside the open region on which
\(\widehat\Phi_\gamma^{\mathrm A}\) is already a diffeomorphism.  The
classical relative homeomorphism-approximation theorem, in the form stated
by Pardon
\cite[Theorem~4.6]{Pardon2020}, applied directly
to \(\widehat\Phi_\gamma^{\mathrm A}\), supplies a diffeomorphism
\(\widehat\Psi_\gamma\) of the source double to the target double which
equals \(\widehat\Phi_\gamma^{\mathrm A}\) on a neighborhood of \(K\).

The equator separates each double into two connected components.  A point
of the selected source side near the equator maps by the fixed product
formula to the correspondingly labelled target side.  Connectedness puts
the image of the whole source side in that target side; applying the same
argument to \(\widehat\Psi_\gamma^{-1}\) proves surjectivity onto it.
Restricting to the closures of the chosen sides therefore gives a
diffeomorphism
\begin{equation}
 \widetilde\Phi_\gamma:
 K_{\mathfrak C}\longrightarrow K_{\mathfrak C^\gamma}
 \label{eq:appf-smooth-cut-map}
\end{equation}
which agrees with \eqref{eq:appf-full-collar-product} on a full boundary
collar.

The smooth cut map lies in the intended topological relative class.  In
dimension \(n=3\), apply the same formula
\begin{equation}
 H_s(x)=
 \begin{cases}
  s h(x/s),&|x|\le s,\\
  x,&s\le|x|\le1,
 \end{cases}
 \quad 0<s\le1,
 \qquad H_0=\id,
 \label{eq:appf-alexander-three-dimensional}
\end{equation}
to the quotient \(h=q^{-1}p\), where \(p\) is the inner part of
\(\Phi_\gamma^{\mathrm A}\) and \(q\) is the inner part of
\(\widetilde\Phi_\gamma\).  The maps agree on the full outer collar, so
the quotient is the identity there and preserves the complementary inner
ball.  Indeed, a point of the collar is already its own unique preimage;
if an inner point entered the collar, bijectivity would give that collar
point a second preimage.  Formula
\eqref{eq:appf-alexander-three-dimensional}, extended by the identity on
the collar, is an isotopy from the identity to \(q^{-1}p\).
Consequently \(q\circ H_s\) is a topological isotopy relative to the
whole collar from \(q\) to \(p\).  The seam, inverse, and continuity
checks are exactly those following
\eqref{eq:appf-alexander-two-dimensional}.  This comparison is
topological; no smooth relative isotopy is claimed.

\subsection{Pairing, regluing, and the asserted local map}

The common paired normal coordinates let the smooth cut map descend through
the two disk identifications with equality of all normal jets.  Its identity
on the supplied interface collar then allows extension by the identity to the
larger sector and the ambient compression body.  The transported signed rows
and their product framings give the geometric intersection and homology
relations required by the local input.

The construction of the smooth sphere map with common paired normal
coordinates gives two separate identities
\begin{equation}
 \phi_\gamma^{\mathrm{sm}}j_r^{\mathrm{o}}(z)
 =j_r^\gamma\phi_\gamma^{\mathrm{sm}}(z),
 \qquad r=1,2.
 \label{eq:appf-smooth-pairing}
\end{equation}
Since \(\widetilde\Phi_\gamma\) is exactly the product map on the full
boundary collar, it satisfies
\begin{equation}
 \widetilde\Phi_\gamma
 c^{\mathrm{o}}(j_r^{\mathrm{o}}(z),t)
 =c^\gamma(j_r^\gamma\phi_\gamma^{\mathrm{sm}}(z),t),
 \qquad r=1,2.
 \label{eq:appf-collar-pairing}
\end{equation}
It therefore descends through both source disk-face identifications to
the two target identifications.  The normal coordinate \(t\) is
unchanged, so the two descended expressions agree to all orders across
each reglued disk.  We obtain a diffeomorphism of the two copies of
\(U_\gamma\).  It is the identity on \(E_\gamma\) and a product
neighborhood thereof, so extending it by the identity outside
\(U_\gamma\) is smooth.  Denote the resulting map by
\begin{equation}
 F_\gamma:
 W_{\mathfrak C}\longrightarrow W_{\mathfrak C^\gamma}.
 \label{eq:appf-global-sector-map}
\end{equation}

The determinant of \(\widetilde\Phi_\gamma\) has constant sign on the
connected cut ball.  On the outer collar its tangential determinant is
positive and its normal derivative is \(+1\).  Hence the cut map, its
regluing, and the extended sector map are orientation preserving.  Set
\begin{equation}
 B_-^{\mathrm{LS}}=K_{\mathfrak C},
 \qquad B_+^{\mathrm{LS}}=K_{\mathfrak C^\gamma},
 \qquad
 \phi_\gamma^{\mathrm{cut}}=\widetilde\Phi_\gamma.
 \label{eq:appf-identification-with-local-input}
\end{equation}
The signed disk rows reglue to the actual meridians, and the actual
dual-arc ribbons reglue to the product-framed longitudes.  Consequently
the extended relative sector diffeomorphism carries
\[
 m_1\mapsto m_1^\gamma,
 \quad m_2\mapsto m_2^\gamma,
 \quad \ell_1\mapsto\ell_1^\gamma,
 \quad \ell_2\mapsto\ell_2^\gamma,
\]
and \cref{lem:appf-geometric-rows} gives both their embedded intersection
pattern and the four class identities
\eqref{eq:local-positive-slide-rows}.  The complete boundary dictionary,
\eqref{eq:appf-smooth-pairing}, the full collar formula, and the
three-dimensional comparison prove all four parts of
\cref{thm:positive-two-site-input}.

\begin{remark}[Exact limitations]
\label{rem:appf-local-limitations}
The construction fixes one positive slide of \(D_1\) over the chosen
positive push-off of \(D_2\), for the specified band, dual band, complete
cellulation, and collar data.  It does not prove an opposite-sign slide,
a slide of \(D_2\) over \(D_1\), independence of arbitrary band choices,
or uniqueness of a relative diffeomorphism from its homology action.  The
small ball \(B_\gamma^{\mathrm{sl}}\) constructs the disk but is not the
support of the map.  The Alexander comparisons are topological relative
isotopies, not smooth ones.  No compatibility among several slides,
higher coherence, or Walker-theoretic conclusion is part of this local
argument.
\end{remark}